\documentclass[11pt,a4paper]{article}

\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath}
\usepackage{amssymb}
\providecommand{\fint}{\mathop{\rlap{\,-\,}\int}}
\usepackage{mathrsfs}
\usepackage{stmaryrd}
\usepackage{booktabs}
\usepackage{array}
\usepackage{tabularx}
\usepackage{authblk}
\usepackage{xcolor}
\usepackage{graphicx}
\usepackage[export]{adjustbox}
\usepackage{float}
\usepackage{longtable}
\usepackage{calc}
\usepackage{newunicodechar}
\usepackage{listings}
\usepackage{xurl}
\usepackage[numbers]{natbib}
\usepackage[colorlinks=true,linkcolor=blue!40!black,citecolor=blue!40!black,urlcolor=blue!40!black]{hyperref}

\let\origtextunderscore\_
\renewcommand{\_}{\origtextunderscore\allowbreak}

\usepackage{fancyhdr}
\fancypagestyle{plain}{%
  \fancyhf{}%
  \fancyfoot[C]{\small\textcopyright\ Copyright 2026 Catskills Research Company}%
  \fancyfoot[R]{\thepage}%
}

\usepackage[breakable,skins]{tcolorbox}
\definecolor{LeanGreen}{RGB}{20,120,80}
\newtcolorbox{sourcequote}[1]{%
  breakable,
  enhanced,
  colback=LeanGreen!5,
  colframe=LeanGreen!55!black,
  boxrule=0.45pt,
  arc=1.5pt,
  left=8pt, right=8pt, top=2pt, bottom=5pt,
  before skip=0.2\baselineskip,
  after skip=0.65\baselineskip,
  fontupper=\small,
  before upper={\setlength{\parindent}{1em}\setlength{\parskip}{0.35em}},
  title={#1},
  fonttitle=\sffamily\bfseries\scriptsize,
  colbacktitle=LeanGreen!14,
  coltitle=LeanGreen!80!black,
  toptitle=1.6pt,
  bottomtitle=1.6pt,
}

\definecolor{keywordcolor}{rgb}{0.7, 0.1, 0.1}
\definecolor{tacticcolor}{rgb}{0.0, 0.1, 0.6}
\definecolor{commentcolor}{rgb}{0.4, 0.4, 0.4}
\definecolor{symbolcolor}{rgb}{0.0, 0.1, 0.6}
\definecolor{sortcolor}{rgb}{0.1, 0.5, 0.1}
\definecolor{attributecolor}{rgb}{0.7, 0.1, 0.1}

\lstdefinelanguage{lean} {
mathescape=false,
texcl=false,
morekeywords=[1]{
import, prelude, protected, private, noncomputable, definition, meta, renaming,
hiding, parameter, parameters, begin, constant, constants,
lemma, variable, variables, theory,
print, theorem, example,
open, as, export, override, axiom, axioms, inductive, with,
structure, record, universe, universes,
alias, help, precedence, reserve, declare_trace, add_key_equivalence,
match, infix, infixl, infixr, notation, postfix, prefix, instance,
eval, reduce, check, end, this,
using, using_well_founded, namespace, section,
attribute, local, set_option, extends, include, omit, class,
raw, replacing,
calc, have, show, suffices, by, in, at, let, forall, Pi, fun,
exists, if, dif, then, else, assume, obtain, from, register_simp_ext, unless, break, continue,
mutual, do, def, run_cmd, const,
partial, mut, where, macro, syntax, deriving,
return, try, catch, for, macro_rules, declare_syntax_cat, abbrev},
morekeywords=[2]{Sort, Type, Prop},
morekeywords=[3]{
assumption,
apply, intro, intros, allGoals,
generalize, clear, revert, done, exact,
refine, repeat, cases, rewrite, rw,
simp, simp_all, contradiction,
constructor, injection,
induction,
},
literate=
{α}{{\ensuremath{\mathrm{\alpha}}}}1
{β}{{\ensuremath{\mathrm{\beta}}}}1
{γ}{{\ensuremath{\mathrm{\gamma}}}}1
{δ}{{\ensuremath{\mathrm{\delta}}}}1
{ε}{{\ensuremath{\mathrm{\varepsilon}}}}1
{ζ}{{\ensuremath{\mathrm{\zeta}}}}1
{η}{{\ensuremath{\mathrm{\eta}}}}1
{θ}{{\ensuremath{\mathrm{\theta}}}}1
{ι}{{\ensuremath{\mathrm{\iota}}}}1
{κ}{{\ensuremath{\mathrm{\kappa}}}}1
{μ}{{\ensuremath{\mathrm{\mu}}}}1
{ν}{{\ensuremath{\mathrm{\nu}}}}1
{ξ}{{\ensuremath{\mathrm{\xi}}}}1
{π}{{\ensuremath{\mathrm{\mathnormal{\pi}}}}}1
{ρ}{{\ensuremath{\mathrm{\rho}}}}1
{σ}{{\ensuremath{\mathrm{\sigma}}}}1
{τ}{{\ensuremath{\mathrm{\tau}}}}1
{φ}{{\ensuremath{\mathrm{\varphi}}}}1
{χ}{{\ensuremath{\mathrm{\chi}}}}1
{ψ}{{\ensuremath{\mathrm{\psi}}}}1
{ω}{{\ensuremath{\mathrm{\omega}}}}1
{Γ}{{\ensuremath{\mathrm{\Gamma}}}}1
{Δ}{{\ensuremath{\mathrm{\Delta}}}}1
{Θ}{{\ensuremath{\mathrm{\Theta}}}}1
{Λ}{{\ensuremath{\mathrm{\Lambda}}}}1
{Σ}{{\ensuremath{\mathrm{\Sigma}}}}1
{Φ}{{\ensuremath{\mathrm{\Phi}}}}1
{Ξ}{{\ensuremath{\mathrm{\Xi}}}}1
{Ψ}{{\ensuremath{\mathrm{\Psi}}}}1
{Ω}{{\ensuremath{\mathrm{\Omega}}}}1
{ℵ}{{\ensuremath{\aleph}}}1
{≤}{{\ensuremath{\leq}}}1
{≥}{{\ensuremath{\geq}}}1
{≠}{{\ensuremath{\neq}}}1
{≈}{{\ensuremath{\approx}}}1
{≡}{{\ensuremath{\equiv}}}1
{≃}{{\ensuremath{\simeq}}}1
{≤}{{\ensuremath{\leq}}}1
{≥}{{\ensuremath{\geq}}}1
{∂}{{\ensuremath{\partial}}}1
{∆}{{\ensuremath{\triangle}}}1 
{∫}{{\ensuremath{\int}}}1
{∑}{{\ensuremath{\mathrm{\Sigma}}}}1
{Π}{{\ensuremath{\mathrm{\Pi}}}}1
{⊥}{{\ensuremath{\perp}}}1
{∞}{{\ensuremath{\infty}}}1
{∂}{{\ensuremath{\partial}}}1
{∓}{{\ensuremath{\mp}}}1
{±}{{\ensuremath{\pm}}}1
{×}{{\ensuremath{\times}}}1
{⊕}{{\ensuremath{\oplus}}}1
{⊗}{{\ensuremath{\otimes}}}1
{⊞}{{\ensuremath{\boxplus}}}1
{∇}{{\ensuremath{\nabla}}}1
{√}{{\ensuremath{\sqrt}}}1
{⬝}{{\ensuremath{\cdot}}}1
{•}{{\ensuremath{\cdot}}}1
{∘}{{\ensuremath{\circ}}}1
{⁻}{{\ensuremath{^{-}}}}1
{▸}{{\ensuremath{\blacktriangleright}}}1
{∧}{{\ensuremath{\wedge}}}1
{∨}{{\ensuremath{\vee}}}1
{¬}{{\ensuremath{\neg}}}1
{⊢}{{\ensuremath{\vdash}}}1
{⟨}{{\ensuremath{\langle}}}1
{⟩}{{\ensuremath{\rangle}}}1
{↦}{{\ensuremath{\mapsto}}}1
{←}{{\ensuremath{\leftarrow}}}1
{<-}{{\ensuremath{\leftarrow}}}1
{→}{{\ensuremath{\rightarrow}}}1
{↔}{{\ensuremath{\leftrightarrow}}}1
{⇒}{{\ensuremath{\Rightarrow}}}1
{⟹}{{\ensuremath{\Longrightarrow}}}1
{⇐}{{\ensuremath{\Leftarrow}}}1
{⟸}{{\ensuremath{\Longleftarrow}}}1
{∩}{{\ensuremath{\cap}}}1
{∪}{{\ensuremath{\cup}}}1
{⊂}{{\ensuremath{\subseteq}}}1
{⊆}{{\ensuremath{\subseteq}}}1
{⊄}{{\ensuremath{\nsubseteq}}}1
{⊈}{{\ensuremath{\nsubseteq}}}1
{⊃}{{\ensuremath{\supseteq}}}1
{⊇}{{\ensuremath{\supseteq}}}1
{⊅}{{\ensuremath{\nsupseteq}}}1
{⊉}{{\ensuremath{\nsupseteq}}}1
{∈}{{\ensuremath{\in}}}1
{∉}{{\ensuremath{\notin}}}1
{∋}{{\ensuremath{\ni}}}1
{∌}{{\ensuremath{\notni}}}1
{∅}{{\ensuremath{\emptyset}}}1
{∖}{{\ensuremath{\setminus}}}1
{†}{{\ensuremath{\dag}}}1
{ℕ}{{\ensuremath{\mathbb{N}}}}1
{ℤ}{{\ensuremath{\mathbb{Z}}}}1
{ℝ}{{\ensuremath{\mathbb{R}}}}1
{ℚ}{{\ensuremath{\mathbb{Q}}}}1
{ℂ}{{\ensuremath{\mathbb{C}}}}1
{⌞}{{\ensuremath{\llcorner}}}1
{⌟}{{\ensuremath{\lrcorner}}}1
{⦃}{{\ensuremath{\{\!|}}}1
{⦄}{{\ensuremath{|\!\}}}}1
{‖}{{\ensuremath{\|}}}1
{₁}{{\ensuremath{_1}}}1
{₂}{{\ensuremath{_2}}}1
{₃}{{\ensuremath{_3}}}1
{₄}{{\ensuremath{_4}}}1
{₅}{{\ensuremath{_5}}}1
{₆}{{\ensuremath{_6}}}1
{₇}{{\ensuremath{_7}}}1
{₈}{{\ensuremath{_8}}}1
{₉}{{\ensuremath{_9}}}1
{₀}{{\ensuremath{_0}}}1
{ᵢ}{{\ensuremath{_i}}}1
{ⱼ}{{\ensuremath{_j}}}1
{ₐ}{{\ensuremath{_a}}}1
{¹}{{\ensuremath{^1}}}1
{ₙ}{{\ensuremath{_n}}}1
{ₘ}{{\ensuremath{_m}}}1
{ₚ}{{\ensuremath{_p}}}1
{↑}{{\ensuremath{\uparrow}}}1
{↓}{{\ensuremath{\downarrow}}}1
{...}{{\ensuremath{\ldots}}}1
{·}{{\ensuremath{\cdot}}}1
{▸}{{\ensuremath{\triangleright}}}1
{Σ}{{\color{symbolcolor}\ensuremath{\Sigma}}}1
{Π}{{\color{symbolcolor}\ensuremath{\Pi}}}1
{∀}{{\color{symbolcolor}\ensuremath{\forall}}}1
{∃}{{\color{symbolcolor}\ensuremath{\exists}}}1
{λ}{{\color{symbolcolor}\ensuremath{\mathrm{\lambda}}}}1
{\$}{{\color{symbolcolor}\$}}1
{:=}{{\color{symbolcolor}:=}}1
{=}{{\color{symbolcolor}=}}1
{<|>}{{\color{symbolcolor}<|>}}1
{<\$>}{{\color{symbolcolor}<\$>}}1
{+}{{\color{symbolcolor}+}}1
{*}{{\color{symbolcolor}*}}1,
morecomment=[s][\color{commentcolor}]{/-}{-/},
morecomment=[l][\itshape \color{commentcolor}]{--},
showstringspaces=false,
keepspaces=true,
morestring=[b]",
morestring=[d],
tabsize=3,
extendedchars=false,
sensitive=true,
breaklines=true,
breakatwhitespace=true,
basicstyle=\ttfamily\small,
captionpos=b,
columns=[l]fullflexible,
identifierstyle={\ttfamily\color{black}},
keywordstyle=[1]{\ttfamily\color{keywordcolor}},
keywordstyle=[2]{\ttfamily\color{sortcolor}},
keywordstyle=[3]{\ttfamily\color{tacticcolor}},
keywordstyle=[4]{\ttfamily\color{attributecolor}},
stringstyle=\ttfamily,
commentstyle={\ttfamily\footnotesize },
}

\lstdefinestyle{leanbox}{
  language=lean,
  basicstyle=\footnotesize\ttfamily,
  columns=fullflexible,
  keepspaces=true,
  breaklines=true,
  breakatwhitespace=false,
  showstringspaces=false,
  upquote=true,
  extendedchars=true,
  inputencoding=utf8,
  morekeywords=[1]{opaque, elab, elab_rules, module, public, section},
  morekeywords=[3]{
    rfl, ext, obtain, use, change, convert, congr, ring, linarith, norm_num,
    decide, native_decide, aesop, omega, gcongr, funext, congrArg, exact_mod_cast,
    push_neg, by_cases, by_contra, left, right, rcases, rintro,
    simp_rw, dsimp, unfold, fold, delta, rename_i,
    simpa, positivity, filter_upwards, fun_prop, field_simp, push_cast, norm_cast,
    nlinarith, ring_nf, bound, rwa, linear_combination, split_ifs, subst, trivial,
    choose, all_goals, any_goals, measurability, continuity, abel, lift,
    infer_instance, classical, specialize, exacts, haveI, nth_rw, nth_rewrite,
    interval_cases, exfalso, contrapose
  },
  literate=
    {§}{{\S}}1
    {¬}{{\ensuremath{\neg}}}1
    {·}{{\ensuremath{\cdot}}}1
    {×}{{\ensuremath{\times}}}1
    {Γ}{{\ensuremath{\Gamma}}}1
    {Δ}{{\ensuremath{\Delta}}}1
    {Η}{{\ensuremath{H}}}1
    {Θ}{{\ensuremath{\Theta}}}1
    {Κ}{{\ensuremath{K}}}1
    {Σ}{{\color{symbolcolor}\ensuremath{\Sigma}}}1
    {α}{{\ensuremath{\alpha}}}1
    {β}{{\ensuremath{\beta}}}1
    {λ}{{\color{symbolcolor}\ensuremath{\lambda}}}1
    {σ}{{\ensuremath{\sigma}}}1
    {τ}{{\ensuremath{\tau}}}1
    {φ}{{\ensuremath{\varphi}}}1
    {χ}{{\ensuremath{\chi}}}1
    {ψ}{{\ensuremath{\psi}}}1
    {ᵢ}{{\textsubscript{i}}}1
    {ⱼ}{{\textsubscript{j}}}1
    {—}{{\textemdash}}1
    {–}{{\textendash}}1
    {…}{{\ldots}}1
    {′}{{\ensuremath{^{\prime}}}}1
    {⁺}{{\textsuperscript{+}}}1
    {⁻}{{\textsuperscript{\ensuremath{-}}}}1
    {ⁱ}{{\textsuperscript{i}}}1
    {¹}{{\textsuperscript{1}}}1
    {₀}{{\textsubscript{0}}}1
    {₁}{{\textsubscript{1}}}1
    {₂}{{\textsubscript{2}}}1
    {₃}{{\textsubscript{3}}}1
    {₊}{{\textsubscript{+}}}1
    {ₙ}{{\textsubscript{n}}}1
    {ₚ}{{\textsubscript{p}}}1
    {ₖ}{{\textsubscript{k}}}1
    {ₘ}{{\textsubscript{m}}}1
    {ₜ}{{\textsubscript{t}}}1
    {ι}{{\ensuremath{\iota}}}1
    {ω}{{\ensuremath{\omega}}}1
    {ḡ}{{\={g}}}1
    {ē}{{\={e}}}1
    {ń}{{\'{n}}}1
    {ˢ}{{\textsuperscript{s}}}1
    {⦃}{{\textbraceleft\textbraceleft}}2
    {⦄}{{\textbraceright\textbraceright}}2
    {𝒵}{{\ensuremath{\mathcal{Z}}}}1
    {𝓕}{{\ensuremath{\mathcal{F}}}}1
    {ℕ}{{\ensuremath{\mathbb{N}}}}1
    {←}{{\ensuremath{\leftarrow}}}1
    {↑}{{\ensuremath{\uparrow}}}1
    {→}{{\color{symbolcolor}\ensuremath{\rightarrow}}}1
    {↓}{{\ensuremath{\downarrow}}}1
    {↔}{{\ensuremath{\leftrightarrow}}}1
    {↥}{{\ensuremath{\Uparrow}}}1
    {↦}{{\color{symbolcolor}\ensuremath{\mapsto}}}1
    {↪}{{\ensuremath{\hookrightarrow}}}1
    {↟}{{\ensuremath{\Uparrow}}}1
    {⇄}{{\ensuremath{\rightleftarrows}}}1
    {⇑}{{\ensuremath{\Uparrow}}}1
    {⇒}{{\color{symbolcolor}\ensuremath{\Rightarrow}}}1
    {⨆}{{\ensuremath{\bigcup}}}1
    {𝕆}{{\ensuremath{\mathbb{O}}}}1
    {∀}{{\color{symbolcolor}\ensuremath{\forall}}}1
    {∃}{{\color{symbolcolor}\ensuremath{\exists}}}1
    {∅}{{\ensuremath{\emptyset}}}1
    {∈}{{\ensuremath{\in}}}1
    {∉}{{\ensuremath{\notin}}}1
    {∘}{{\ensuremath{\circ}}}1
    {∋}{{\ensuremath{\ni}}}1
    {∩}{{\ensuremath{\cap}}}1
    {∏}{{\ensuremath{\prod}}}1
    {∞}{{\ensuremath{\infty}}}1
    {⋂}{{\ensuremath{\bigcap}}}1
    {⋃}{{\ensuremath{\bigcup}}}1
    {∧}{{\ensuremath{\wedge}}}1
    {∨}{{\ensuremath{\vee}}}1
    {∪}{{\ensuremath{\cup}}}1
    {∼}{{\ensuremath{\sim}}}1
    {≠}{{\color{symbolcolor}\ensuremath{\neq}}}1
    {≤}{{\ensuremath{\leq}}}1
    {≥}{{\ensuremath{\geq}}}1
    {≪}{{\ensuremath{\ll}}}1
    {≃}{{\ensuremath{\simeq}}}1
    {≅}{{\ensuremath{\cong}}}1
    {⊆}{{\ensuremath{\subseteq}}}1
    {⊑}{{\ensuremath{\sqsubseteq}}}1
    {⊔}{{\ensuremath{\sqcup}}}1
    {⊓}{{\ensuremath{\sqcap}}}1
    {⊢}{{\ensuremath{\vdash}}}1
    {⊣}{{\ensuremath{\dashv}}}1
    {⊤}{{\ensuremath{\top}}}1
    {⊥}{{\ensuremath{\bot}}}1
    {⊨}{{\ensuremath{\vDash}}}1
    {⊬}{{\ensuremath{\nvdash}}}1
    {⊭}{{\ensuremath{\nvDash}}}1
    {⋀}{{\ensuremath{\bigwedge}}}1
    {⋁}{{\ensuremath{\bigvee}}}1
    {─}{{\ensuremath{-}}}1
    {│}{{\ensuremath{|}}}1
    {└}{{+}}1
    {├}{{+}}1
    {□}{{\ensuremath{\square}}}1
    {▸}{{\ensuremath{\blacktriangleright}}}1
    {◇}{{\ensuremath{\lozenge}}}1
    {⟨}{{\ensuremath{\langle}}}1
    {⟩}{{\ensuremath{\rangle}}}1
    {⟶}{{\color{symbolcolor}\ensuremath{\longrightarrow}}}2
    {⟷}{{\ensuremath{\longleftrightarrow}}}2
    {⟹}{{\color{symbolcolor}\ensuremath{\Longrightarrow}}}2
    {}{{\ensuremath{\tilde{t}}}}1
    {}{{\ensuremath{\tilde{\varphi}}}}1
    {}{{\ensuremath{\bar{x}}}}1
    {}{{\ensuremath{\bar{b}}}}1
    {}{{\ensuremath{\bar{a}}}}1
    {}{{\ensuremath{\widehat{\mathfrak{M}}}}}1
    {}{{\ensuremath{\hat{f}}}}1
    {}{{\ensuremath{\bar{B}}}}1
    {}{{\ensuremath{\tilde{f}}}}1
    {}{{\ensuremath{\hat{\varphi}}}}1
    {}{{\ensuremath{\tilde{h}}}}1
    {}{{\ensuremath{\hat{\psi}}}}1
    {}{{\ensuremath{\tilde{F}}}}1
    {}{{\ensuremath{\tilde{\nabla}}}}1
    {}{{\ensuremath{\hat{v}}}}1
    {}{{\ensuremath{\tilde{g}}}}1
    {}{{\ensuremath{\hat{p}}}}1
    {}{{\ensuremath{\tilde{G}}}}1
    {∸}{{\ensuremath{\dot{-}}}}1
    {⨁}{{\ensuremath{\oplus}}}1
    {⊙}{{\ensuremath{\odot}}}1
    {⊖}{{\ensuremath{\ominus}}}1
    {⊛}{{\ensuremath{\circledast}}}1
    {𝓛}{{\ensuremath{\mathcal{L}}}}1
    {ℳ}{{\ensuremath{\mathcal{M}}}}1
    {ℛ}{{\ensuremath{\mathcal{R}}}}1
    {ℱ}{{\ensuremath{\mathcal{F}}}}1
    {𝒢}{{\ensuremath{\mathcal{G}}}}1
    {𝒟}{{\ensuremath{\mathcal{D}}}}1
    {𝔐}{{\ensuremath{\mathfrak{M}}}}1
    {𝔻}{{\ensuremath{\mathbb{D}}}}1
    {Ł}{{\L}}1
    {ï}{{\"{\i}}}1
    {°}{{\ensuremath{^{\circ}}}}1
    {⋯}{{\ensuremath{\cdots}}}1
    {⌜}{{\ensuremath{\ulcorner}}}1
    {⌝}{{\ensuremath{\urcorner}}}1
    {⌊}{{\ensuremath{\lfloor}}}1
    {⌋}{{\ensuremath{\rfloor}}}1
    {ﬁ}{{fi}}2
    {ℝ}{{\ensuremath{\mathbb{R}}}}1
    {ℂ}{{\ensuremath{\mathbb{C}}}}1
    {ℤ}{{\ensuremath{\mathbb{Z}}}}1
    {ℚ}{{\ensuremath{\mathbb{Q}}}}1
    {𝕜}{{\ensuremath{\Bbbk}}}1
    {𝓝}{{\ensuremath{\mathcal{N}}}}1
    {ℜ}{{\ensuremath{\Re}}}1
    {ℑ}{{\ensuremath{\Im}}}1
    {ℓ}{{\ensuremath{\ell}}}1
    {∫}{{\ensuremath{\int}}}1
    {∬}{{\ensuremath{\iint}}}1
    {∂}{{\ensuremath{\partial}}}1
    {√}{{\ensuremath{\surd}}}1
    {∑}{{\ensuremath{\sum}}}1
    {−}{{\ensuremath{-}}}1
    {±}{{\ensuremath{\pm}}}1
    {≡}{{\ensuremath{\equiv}}}1
    {≈}{{\ensuremath{\approx}}}1
    {⊗}{{\ensuremath{\otimes}}}1
    {⌈}{{\ensuremath{\lceil}}}1
    {⌉}{{\ensuremath{\rceil}}}1
    {‖}{{\ensuremath{\Vert}}}1
    {•}{{\ensuremath{\bullet}}}1
    {‹}{{\ensuremath{\langle}}}1
    {›}{{\ensuremath{\rangle}}}1
    {’}{{\textquoteright}}1
    {ν}{{\ensuremath{\nu}}}1
    {Ω}{{\ensuremath{\Omega}}}1
    {π}{{\ensuremath{\pi}}}1
    {θ}{{\ensuremath{\theta}}}1
    {μ}{{\ensuremath{\mu}}}1
    {δ}{{\ensuremath{\delta}}}1
    {ε}{{\ensuremath{\varepsilon}}}1
    {κ}{{\ensuremath{\kappa}}}1
    {Φ}{{\ensuremath{\Phi}}}1
    {ρ}{{\ensuremath{\rho}}}1
    {Ψ}{{\ensuremath{\Psi}}}1
    {γ}{{\ensuremath{\gamma}}}1
    {ϕ}{{\ensuremath{\phi}}}1
    {ζ}{{\ensuremath{\zeta}}}1
    {υ}{{\ensuremath{\upsilon}}}1
    {η}{{\ensuremath{\eta}}}1
    {ξ}{{\ensuremath{\xi}}}1
    {Ι}{{\ensuremath{\mathrm{I}}}}1
    {²}{{\textsuperscript{2}}}1
    {³}{{\textsuperscript{3}}}1
    {⁴}{{\textsuperscript{4}}}1
    {ⁿ}{{\textsuperscript{n}}}1
    {½}{{\ensuremath{\tfrac{1}{2}}}}1
    {ᵐ}{{\textsuperscript{m}}}1
    {ᶠ}{{\textsuperscript{f}}}1
    {ᵗ}{{\textsuperscript{t}}}1
    {ᵏ}{{\textsuperscript{k}}}1
    {ᵈ}{{\textsuperscript{d}}}1
    {ᵖ}{{\textsuperscript{p}}}1
    {ᵀ}{{\textsuperscript{T}}}1
    {ᶻ}{{\textsuperscript{z}}}1
    {ᵇ}{{\textsuperscript{b}}}1
    {ᶜ}{{\textsuperscript{c}}}1
    {ₓ}{{\textsubscript{x}}}1
    {ₐ}{{\textsubscript{a}}}1
    {ᵧ}{{\textsubscript{\ensuremath{\gamma}}}}1
    {ₗ}{{\textsubscript{l}}}1
    {ô}{{\^{o}}}1
    {é}{{\'{e}}}1
    {ö}{{\"{o}}}1
    {⨅}{{\ensuremath{\bigsqcap}}}1
    {≻}{{\ensuremath{\succ}}}1
    {≼}{{\ensuremath{\preccurlyeq}}}1
    {“}{{\textquotedblleft}}1
    {”}{{\textquotedblright}}1
    {∣}{{\ensuremath{\mid}}}1
    {⊕}{{\ensuremath{\oplus}}}1
    {⊇}{{\ensuremath{\supseteq}}}1
    {⊂}{{\ensuremath{\subset}}}1
    {⊃}{{\ensuremath{\supset}}}1
    {⟺}{{\ensuremath{\Longleftrightarrow}}}2
    {⟸}{{\ensuremath{\Longleftarrow}}}2
    {◁}{{\ensuremath{\triangleleft}}}1
    {✓}{{\ensuremath{\checkmark}}}1
    {æ}{{\ae}}1
    {ₑ}{{\textsubscript{e}}}1
    {⟪}{{\ensuremath{\langle\!\langle}}}2
    {⟫}{{\ensuremath{\rangle\!\rangle}}}2
    {⋆}{{\ensuremath{\star}}}1
    {∇}{{\ensuremath{\nabla}}}1
    {ℙ}{{\ensuremath{\mathbb{P}}}}1
    {⨍}{{\ensuremath{\fint}}}1
    {⁰}{{\textsuperscript{0}}}1
    {𝓔}{{\ensuremath{\mathcal{E}}}}1
    {𝔼}{{\ensuremath{\mathbb{E}}}}1
    {Ξ}{{\ensuremath{\Xi}}}1
    {Λ}{{\ensuremath{\Lambda}}}1
    {ĝ}{{\^{g}}}1
    {≲}{{\ensuremath{\lesssim}}}1
    {⇀}{{\ensuremath{\rightharpoonup}}}1
    {𝓗}{{\ensuremath{\mathcal{H}}}}1
    {𝓦}{{\ensuremath{\mathcal{W}}}}1
    {𝒲}{{\ensuremath{\mathcal{W}}}}1
    {ó}{{\'{o}}}1
    {ŵ}{{\^{w}}}1
    {𝓢}{{\ensuremath{\mathcal{S}}}}1
    {ĥ}{{\^{h}}}1
    {∙}{{\ensuremath{\bullet}}}1
    {ᗮ}{{\ensuremath{\perp}}}1
    {û}{{\^{u}}}1
    {𝓑}{{\ensuremath{\mathcal{B}}}}1
    {𝔅}{{\ensuremath{\mathfrak{B}}}}1
    {⇐}{{\ensuremath{\Leftarrow}}}1
    {𝓜}{{\ensuremath{\mathcal{M}}}}1
    {ł}{{\l}}1
    {₄}{{\textsubscript{4}}}1
    {ŷ}{{\^{y}}}1
    {∖}{{\ensuremath{\setminus}}}1
    {∓}{{\ensuremath{\mp}}}1
    {:=}{{\color{symbolcolor}:=}}2
    {=}{{\color{symbolcolor}=}}1
}
\newunicodechar{α}{\ensuremath{\alpha}}
\newunicodechar{β}{\ensuremath{\beta}}
\newunicodechar{σ}{\ensuremath{\sigma}}
\newunicodechar{φ}{\ensuremath{\varphi}}
\newunicodechar{μ}{\ensuremath{\mu}}
\newunicodechar{χ}{\ensuremath{\chi}}
\newunicodechar{ψ}{\ensuremath{\psi}}
\newunicodechar{Γ}{\ensuremath{\Gamma}}
\newunicodechar{Δ}{\ensuremath{\Delta}}
\newunicodechar{ℕ}{\ensuremath{\mathbb{N}}}
\newunicodechar{ℝ}{\ensuremath{\mathbb{R}}}
\newunicodechar{ℤ}{\ensuremath{\mathbb{Z}}}
\newunicodechar{∀}{\ensuremath{\forall}}
\newunicodechar{∃}{\ensuremath{\exists}}
\newunicodechar{¬}{\ensuremath{\neg}}
\newunicodechar{∧}{\ensuremath{\wedge}}
\newunicodechar{□}{\ensuremath{\square}}
\newunicodechar{◇}{\ensuremath{\lozenge}}
\newunicodechar{∼}{\ensuremath{\sim}}
\newunicodechar{∸}{\ensuremath{\dot{-}}}
\newunicodechar{→}{\ensuremath{\rightarrow}}
\newunicodechar{←}{\ensuremath{\leftarrow}}
\newunicodechar{↔}{\ensuremath{\leftrightarrow}}
\newunicodechar{↦}{\ensuremath{\mapsto}}
\newunicodechar{⇒}{\ensuremath{\Rightarrow}}
\newunicodechar{⟶}{\ensuremath{\longrightarrow}}
\newunicodechar{⟷}{\ensuremath{\longleftrightarrow}}
\newunicodechar{⟹}{\ensuremath{\Longrightarrow}}
\newunicodechar{⟺}{\ensuremath{\Longleftrightarrow}}
\newunicodechar{∈}{\ensuremath{\in}}
\newunicodechar{⊢}{\ensuremath{\vdash}}
\newunicodechar{⊨}{\ensuremath{\vDash}}
\newunicodechar{≠}{\ensuremath{\neq}}
\newunicodechar{≈}{\ensuremath{\approx}}
\newunicodechar{≅}{\ensuremath{\cong}}
\newunicodechar{≪}{\ensuremath{\ll}}
\newunicodechar{⊆}{\ensuremath{\subseteq}}
\newunicodechar{⊇}{\ensuremath{\supseteq}}
\newunicodechar{⊋}{\ensuremath{\supsetneq}}
\newunicodechar{⊑}{\ensuremath{\sqsubseteq}}
\newunicodechar{⊔}{\ensuremath{\sqcup}}
\newunicodechar{⊓}{\ensuremath{\sqcap}}
\newunicodechar{⊤}{\ensuremath{\top}}
\newunicodechar{⊥}{\ensuremath{\bot}}
\newunicodechar{⊣}{\ensuremath{\dashv}}
\newunicodechar{↪}{\ensuremath{\hookrightarrow}}
\newunicodechar{↟}{\ensuremath{\Uparrow}}
\newunicodechar{⇄}{\ensuremath{\rightleftarrows}}
\newunicodechar{⇑}{\ensuremath{\Uparrow}}
\newunicodechar{⨆}{\ensuremath{\bigcup}}
\newunicodechar{𝕆}{\ensuremath{\mathbb{O}}}
\newunicodechar{∪}{\ensuremath{\cup}}
\newunicodechar{⊕}{\ensuremath{\oplus}}
\newunicodechar{×}{\ensuremath{\times}}
\newunicodechar{⟨}{\ensuremath{\langle}}
\newunicodechar{⟩}{\ensuremath{\rangle}}
\newunicodechar{₀}{\textsubscript{0}}
\newunicodechar{₁}{\textsubscript{1}}
\newunicodechar{ₙ}{\textsubscript{n}}
\newunicodechar{⁺}{\textsuperscript{+}}
\newunicodechar{′}{\ensuremath{^{\prime}}}
\newunicodechar{¹}{\textsuperscript{1}}
\newunicodechar{ⁱ}{\textsuperscript{i}}
\newunicodechar{⁻}{\textsuperscript{-}}
\newunicodechar{ⁿ}{\textsuperscript{n}}
\newunicodechar{₂}{\textsubscript{2}}
\newunicodechar{₃}{\textsubscript{3}}
\newunicodechar{ₖ}{\textsubscript{k}}
\newunicodechar{ₘ}{\textsubscript{m}}
\newunicodechar{ₚ}{\textsubscript{p}}
\newunicodechar{ₜ}{\textsubscript{t}}
\newunicodechar{ᵢ}{\textsubscript{i}}
\newunicodechar{ⱼ}{\textsubscript{j}}
\newunicodechar{₊}{\textsubscript{+}}
\newunicodechar{Η}{\ensuremath{\mathrm{H}}}
\newunicodechar{Θ}{\ensuremath{\Theta}}
\newunicodechar{Κ}{\ensuremath{\mathrm{K}}}
\newunicodechar{Σ}{\ensuremath{\Sigma}}
\newunicodechar{ι}{\ensuremath{\iota}}
\newunicodechar{λ}{\ensuremath{\lambda}}
\newunicodechar{τ}{\ensuremath{\tau}}
\newunicodechar{ω}{\ensuremath{\omega}}
\newunicodechar{≤}{\ensuremath{\leq}}
\newunicodechar{≥}{\ensuremath{\geq}}
\newunicodechar{≃}{\ensuremath{\simeq}}
\newunicodechar{∉}{\ensuremath{\notin}}
\newunicodechar{∋}{\ensuremath{\ni}}
\newunicodechar{∅}{\ensuremath{\emptyset}}
\newunicodechar{∘}{\ensuremath{\circ}}
\newunicodechar{∞}{\ensuremath{\infty}}
\newunicodechar{∨}{\ensuremath{\vee}}
\newunicodechar{∩}{\ensuremath{\cap}}
\newunicodechar{∏}{\ensuremath{\prod}}
\newunicodechar{⋀}{\ensuremath{\bigwedge}}
\newunicodechar{⋁}{\ensuremath{\bigvee}}
\newunicodechar{⋂}{\ensuremath{\bigcap}}
\newunicodechar{⊬}{\ensuremath{\nvdash}}
\newunicodechar{⊭}{\ensuremath{\nvDash}}
\newunicodechar{↑}{\ensuremath{\uparrow}}
\newunicodechar{↓}{\ensuremath{\downarrow}}
\newunicodechar{↥}{\ensuremath{\Uparrow}}
\newunicodechar{⟸}{\ensuremath{\Longleftarrow}}
\newunicodechar{⨅}{\ensuremath{\bigcap}}
\newunicodechar{◁}{\ensuremath{\triangleleft}}
\newunicodechar{▸}{\ensuremath{\blacktriangleright}}
\newunicodechar{𝓕}{\ensuremath{\mathcal{F}}}
\newunicodechar{─}{\-}
\newunicodechar{└}{\textasciigrave{}|}
\newunicodechar{├}{\textbar{}}
\newunicodechar{ē}{\={e}}
\newunicodechar{ń}{\'{n}}
\newunicodechar{ḡ}{\={g}}
\newunicodechar{·}{\textperiodcentered{}}
\newunicodechar{—}{\textemdash{}}
\newunicodechar{–}{\textendash{}}
\newunicodechar{…}{\ldots}
\newunicodechar{§}{\S}
\newunicodechar{│}{\ensuremath{\mid}}
\newunicodechar{✓}{\ensuremath{\checkmark}}
\newunicodechar{æ}{\ae}
\newunicodechar{ö}{\"o}
\newunicodechar{ˢ}{\textsuperscript{s}}
\newunicodechar{Φ}{\ensuremath{\Phi}}
\newunicodechar{Ψ}{\ensuremath{\Psi}}
\newunicodechar{Ω}{\ensuremath{\Omega}}
\newunicodechar{γ}{\ensuremath{\gamma}}
\newunicodechar{δ}{\ensuremath{\delta}}
\newunicodechar{ε}{\ensuremath{\varepsilon}}
\newunicodechar{ζ}{\ensuremath{\zeta}}
\newunicodechar{θ}{\ensuremath{\theta}}
\newunicodechar{κ}{\ensuremath{\kappa}}
\newunicodechar{ν}{\ensuremath{\nu}}
\newunicodechar{ξ}{\ensuremath{\xi}}
\newunicodechar{π}{\ensuremath{\pi}}
\newunicodechar{ϕ}{\ensuremath{\phi}}
\newunicodechar{ᵀ}{\ensuremath{^{T}}}
\newunicodechar{ᵇ}{\ensuremath{^{b}}}
\newunicodechar{ᵈ}{\ensuremath{^{d}}}
\newunicodechar{ᵏ}{\ensuremath{^{k}}}
\newunicodechar{ᵖ}{\ensuremath{^{p}}}
\newunicodechar{ᵗ}{\ensuremath{^{t}}}
\newunicodechar{ᵧ}{\ensuremath{_{\gamma}}}
\newunicodechar{ᶻ}{\ensuremath{^{z}}}
\newunicodechar{ₐ}{\ensuremath{_{a}}}
\newunicodechar{ₓ}{\ensuremath{_{x}}}
\newunicodechar{ℂ}{\ensuremath{\mathbb{C}}}
\newunicodechar{ℑ}{\ensuremath{\Im}}
\newunicodechar{ℜ}{\ensuremath{\Re}}
\newunicodechar{∂}{\ensuremath{\partial}}
\newunicodechar{∑}{\ensuremath{\sum}}
\newunicodechar{−}{\ensuremath{-}}
\newunicodechar{∓}{\ensuremath{\mp}}
\newunicodechar{√}{\ensuremath{\surd}}
\newunicodechar{∫}{\ensuremath{\int}}
\newunicodechar{∬}{\ensuremath{\iint}}
\newunicodechar{⊗}{\ensuremath{\otimes}}
\newunicodechar{𝒜}{\ensuremath{\mathcal{A}}}
\newunicodechar{𝒯}{\ensuremath{\mathcal{T}}}
\newunicodechar{𝒱}{\ensuremath{\mathcal{V}}}
\newunicodechar{𝒲}{\ensuremath{\mathcal{W}}}

\hypersetup{pdftitle={Formalization of Goubault-Larrecq Problem 2.1},pdfauthor={Lars Warren Ericson}}

\title{\textbf{Formalization of Goubault-Larrecq Problem 2.1}}

\author[1]{\textbf{Lars Warren Ericson}}
\affil[1]{Catskills Research Company}
\affil[1]{\url{https://github.com/catskillsresearch/goubault-larrecq-2-1}}
\affil[1]{\texttt{lars.ericson@catskillsresearch.com}}

\date{\today}

\begin{document}

\maketitle

\begin{center}
  \small
  \textbf{ORCID:} 0000-0001-8299-9361 \\
  \textbf{Palomar Registration:} \url{https://palomar-registry.org/entry.html?id=PALOMAR-2026-12-05-000089&version=1}
\end{center}

\begin{abstract}
\footnotesize
We formalize, in Lean 4 on Mathlib, answers to Goubault-Larrecq's Problem 2.1 on whether the continuous-valuation functors \(\mathbf{V}\), \(\mathbf{V}_{\le 1}\) and \(\mathbf{V}_1\) preserve FS-domains. Xi--Shen--Zhao (arXiv:2610.25051, Theorem 1.1) prove the pointed cases of \(\mathbf{V}_{\le 1}\) and \(\mathbf{V}_1\) informally; whether theirs is the first informal proof is unknown. This development adapts their finite-batch square-saturation argument and recovers those pointed cases as the \(K_0=1\) / Scott-retraction specializations of a single approximating operator \(Q\) on \(\mathbf{V}(D)\). Relative to that preprint (not a priority or uniqueness claim), the Lean account also treats unbounded valuations and unpointed FS-domains; whether a prior formalization of this combined material exists is unknown. Chen--Kou--Lyu's \(\omega\mathbf{FVA}\) (arXiv:2608.03073) is cited as related Jung--Tix background, not as a compared Main theorem. The development is organized as a five-act blueprint: square saturation; profile--cell geometry; two-sided log tent and buffers; Scott continuity of \(Q\) via elementary transport; batch reaching and readout. The library is sorry-free. Palomar registry: \href{https://palomar-registry.org/entry.html?id=PALOMAR-2026-12-05-000089&version=1}{\texttt{PALOMAR-2026-12-05-000089}} (version 1).
\end{abstract}

\clearpage
\tableofcontents
\clearpage
\listoffigures
\clearpage

\clearpage
\section{Introduction}\label{introduction}

\begin{figure}[H]
\centering
\includegraphics[width=0.92\linewidth,height=0.85\textheight,keepaspectratio]{figures/Writeup-GoubaultLarrecq21-6cee373b35.png}
\caption{Chapter dependencies from the Lean import graph: arrows point from a prerequisite chapter to the chapter that uses it; edges implied by longer paths are omitted. Reverse imports are omitted here so the diagram follows narrative order; they appear in the per-chapter module graphs.}
\end{figure}

This note is a Lean 4 \cite{lean4,gh-lean4} / Mathlib \cite{mathlib2020,gh-mathlib4} formalization of answers to Goubault-Larrecq's Problem 2.1 \cite{GoubaultLarrecqProblems}.

\subsection{Problem statement}\label{problem-statement}

Following Goubault-Larrecq \cite{GoubaultLarrecqProblems}, let \(\overline{\mathbb{R}}_+ = \mathbb{R}_+ \cup \{\infty\}\) with \(\infty\) largest. A \emph{continuous valuation} on a topological space \(X\) is a map \(\nu : \mathcal{O}X \to \overline{\mathbb{R}}_+\) that is \emph{strict} (\(\nu(\emptyset)=0\)), \emph{Scott-continuous} (monotonic, and \(\nu\bigl(\bigcup_i U_i\bigr)=\sup_i\nu(U_i)\) for every directed family of opens), and \emph{modular} (\(\nu(U)+\nu(V)=\nu(U\cup V)+\nu(U\cap V)\)).

Write \(\mathbf{V}X\) for the dcpo of all continuous valuations on \(X\), ordered pointwise on opens (the stochastic order). Equipping every dcpo with its Scott topology turns \(\mathbf{V}\) into an endofunctor on \(\mathbf{Dcpo}\), acting on morphisms by \(\mathbf{V}f(\nu)(V)=\nu(f^{-1}(V))\). Restricting to valuations of total mass \(1\) or at most \(1\) yields the probability and subprobability functors \(\mathbf{V}_1\) and \(\mathbf{V}_{\le 1}\).

For higher-order probabilistic semantics one wants a Cartesian-closed full subcategory of continuous dcpos closed under these functors. Continuous lattices and bc-domains fail for \(\mathbf{V}\); continuous dcpos are not Cartesian-closed. Two remaining candidates are the categories \(\mathbf{FS}\) of FS-domains and \(\mathbf{RB}\) of RB-domains (retracts of bifinite domains).

Jung and Tix \cite{JungTix1998} posed this as an \emph{open} question in their account of the ``troublesome probabilistic powerdomain'': they did \textbf{not} prove that \(\mathbf{V}\), \(\mathbf{V}_{\le 1}\) or \(\mathbf{V}_1\) preserve FS-domains (nor did they settle the RB case). Goubault-Larrecq recorded the same open problem as:

\begin{quote}
\textbf{Problem 2.1.} Does \(\mathbf{V}\) define an endofunctor on \(\mathbf{FS}\)? What about \(\mathbf{V}_{\le 1}\), \(\mathbf{V}_1\)?
\end{quote}

(The local transcription is \texttt{sources/\allowbreak{}goubault-larrecq\_\allowbreak{}2.1.\allowbreak{}md}.) Partial English answers came later (see the next subsection). For the compared Main theorems, this Lean development treats both the pointed and unpointed readings of \(\mathbf{FS}\), with extended valuations \(\mathbf{V}\) alongside \(\mathbf{V}_{\le 1}\) and \(\mathbf{V}_1\) (see \texttt{formalization.\allowbreak{}yaml} / \texttt{comparator.\allowbreak{}json}).

\subsection{Prior English proofs and what is new}\label{prior-english-proofs-and-what-is-new}

\textbf{Chen--Kou--Lyu} \cite{ChenKouLyuFVA} (arXiv:2608.03073) introduce the Cartesian-closed class \(\omega\mathbf{FVA}\) of finite-valuation approximable domains and prove it is closed under \(\mathbf{V}_{\le 1}\) and \(\mathbf{V}_1\). That answers a \emph{category-existence} form of the Jung--Tix problem. It is \textbf{not} the same theorem as ``for every pointed FS-domain \(D\), \(\mathbf{V}_{\le 1}(D)\) is FS.''

\textbf{Xi--Shen--Zhao} \cite{XiShenZhao2026} (arXiv:2610.25051, October 2026) prove that for every \emph{pointed} FS-domain \(D\), both \(\mathbf{V}_{\le 1}(D)\) and \(\mathbf{V}_1(D)\) are FS-domains (Theorem 1.1). That is the direct informal prior for those two functors on pointed FS. Their square-saturation lemma (Lemma 2.3) is related to Chen--Kou--Lyu's square-refinement argument \cite[Lemma 4.4]{ChenKouLyuFVA}.

\textbf{This development} formalizes pointed \(\mathbf{V}_{\le 1}\) / \(\mathbf{V}_1\) as the \(K_0=1\) / Scott-retraction specializations of a \emph{single} extended approximating operator \(Q\) on \(\mathbf{V}(D)\) (values in \([0,\infty]\)), adapting Xi--Shen--Zhao's square-saturation argument in the extended-\(\mathbf{V}\) architecture. Relative to that preprint (not a priority or uniqueness claim), the Lean account also treats:

\begin{itemize}
\item
  extended \(\mathbf{V}\) (two-sided logarithmic tent and self-taper buffer \(\psi\));
\item
  unpointed FS-domains (\(\mathbf{V}\) and \(\mathbf{V}_{\le 1}\) still FS; \(\mathbf{V}_1\) fails on the discrete two-point antichain);
\item
  a sorry-free Lean 4 proof of the compared Main theorems.
\end{itemize}

Where a claim already has an English proof in a cited source, we cite that proof as prior and still describe our Lean route when it differs. Whether Xi--Shen--Zhao were first to prove the pointed theorems informally, or whether a prior formalization of this combined material exists, is unknown to us. Chen--Kou--Lyu's \(\omega\mathbf{FVA}\) result is cited as related Jung--Tix work, not as our Main theorem.

\subsection{Five-act blueprint}\label{five-act-blueprint}

One machine, three specializations: build \(Q\) on \(\mathbf{V}(D)\), then read off the functors.

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\item
  \textbf{FS closing lemma} --- finite-batch square saturation (Act 1).
\item
  \textbf{Geometry of a separator} --- profiles, anchors, cell valuations (Act 2).
\item
  \textbf{Weights} --- two-sided tent and buffers; \(K_0=1\) recovers Xi--Shen--Zhao (Act 3).
\item
  \textbf{The operator \(Q\)} --- capacity, finite separation, transport, Scott continuity (Act 4).
\item
  \textbf{Reaching and readout} --- batch reaching; \(\mathbf{V}\) / \(\mathbf{V}_{\le 1}\) / pointed \(\mathbf{V}_1\) / unpointed obstruction (Act 5).
\end{enumerate}

Preliminaries (dcpos, valuations, Jones's simple basis) support Acts 1--2; they are not a sixth act.

\subsection{How to read this note}\label{how-to-read-this-note}

Each act opens with a module-dependency SVG for that chapter, then one subsection per Lean file. The mathematical-English accounts of Lean definitions, theorem statements, and proofs in those subsections are AI-generated from the Lean source (and its docstrings), not from informal English proof writeups; the human author reviews them. Where a declaration is tied to Goubault-Larrecq's Problem 2.1 statement or to a reference theorem we formalize, a green box quotes that source \textbf{exactly}. Material absent from a cited preprint is marked comparatively in the English account (not as an absolute novelty claim). The complete Lean source of each module is reproduced with a link to GitHub \cite{gh-goubault-larrecq-2-1}. This development is registered as Palomar entry \cite{palomar-goubault-larrecq-2-1} (\texttt{PALOMAR-2026-12-05-000089}, version 1).

The library \texttt{Goubault\allowbreak{}Larrecq21} is sorry-free and declares no Lean \texttt{axiom} beyond Lean's standard \texttt{propext}, \texttt{Classical.\allowbreak{}choice} and \texttt{Quot.\allowbreak{}sound}. Jean Goubault-Larrecq, Xi--Shen--Zhao, and Chen--Kou--Lyu did not participate in or endorse this formalization.

Lars Warren Ericson directed and reviewed the development and takes responsibility for the mathematical claims. AI assistance is recorded in \texttt{scripts/\allowbreak{}ai\_\allowbreak{}model\_\allowbreak{}cards.\allowbreak{}py} and expanded in the Acknowledgments section of the PDF (COPE guidance \cite{COPE24}: no AI system is listed as an author).

\clearpage
\section{Preliminaries (dcpos, valuations, FS-domains)}\label{preliminaries-dcpos-valuations-fs-domains}

Domain-theoretic and valuation infrastructure: dcpos, Scott continuity, way-below, continuous dcpos, FS-domains, Scott opens, continuous / subprobability / probability valuations, Diracs, simple valuations (Jones), pushforwards and dissections. Not a plot point of the five-act blueprint; supports Acts 1--2.

\begin{figure}[H]
\centering
\includegraphics[width=0.92\linewidth,height=0.85\textheight,keepaspectratio]{figures/Writeup-Preliminaries-d1380d2e5f.png}
\caption{Module dependencies within Preliminaries (dcpos, valuations, FS-domains): arrows point from a prerequisite module to the module that imports it; edges implied by longer paths may still appear.}
\end{figure}

Subsections follow Lean import order within this chapter.

\subsection{Directed-complete partial orders}\label{directed-complete-partial-orders}

Unpointed dcpos: nonempty directed sets have least upper bounds; elementary lub inequalities.

\textbf{Core domain-theoretic definitions.} We work throughout with \emph{unpointed} dcpos: a least element is never assumed.

\textbf{Class} (\texttt{Dcpo}). A type \(\alpha\) equipped with a partial order is a \emph{directed-complete partial order} when every nonempty directed subset \(s\subseteq\alpha\) admits a least upper bound \(\operatorname{dSup}s\). Formally, the class extends \texttt{Partial\allowbreak{}Order} by an operation \[
\operatorname{dSup}:\forall\,s\subseteq\alpha,\; s\neq\emptyset\;\Rightarrow\;
\text{$s$ directed}\;\Rightarrow\;\alpha
\] together with the axiom that \(\operatorname{dSup}s\) is a least upper bound of \(s\).

\textbf{Theorem} (\texttt{Dcpo.\allowbreak{}le\_\allowbreak{}d\allowbreak{}Sup}). If \(a\in s\) for a nonempty directed set \(s\), then \(a\le\operatorname{dSup}s\).

\emph{Proof.} Immediate from the least-upper-bound axiom: every member of \(s\) is bounded above by \(\operatorname{dSup}s\).

\textbf{Theorem} (\texttt{Dcpo.\allowbreak{}d\allowbreak{}Sup\_\allowbreak{}le}). If \(u\) is an upper bound of a nonempty directed set \(s\), then \(\operatorname{dSup}s\le u\).

\emph{Proof.} Likewise: the least-upper-bound property says \(\operatorname{dSup}s\) is below every upper bound.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/goubault-larrecq-2-1/blob/main/GoubaultLarrecq21/Dcpo.lean}{GoubaultLarrecq21/Dcpo.lean}}\\*\nopagebreak
\begin{lstlisting}[style=leanbox,aboveskip=0pt,belowskip=0.5\baselineskip]
module

public import Mathlib

@[expose] public section

namespace GoubaultLarrecq21

/-! ## Core Domain-Theoretic Definitions -/

/-- **Definition** (dcpo, unpointed): a directed-complete partial order, without assuming a
least element. Every nonempty directed set has a least upper bound `dSup`. -/
class Dcpo (α : Type*) extends PartialOrder α where
  /-- Directed supremum of a nonempty directed set. -/
  dSup : ∀ (s : Set α), s.Nonempty → DirectedOn (· ≤ ·) s → α
  /-- `dSup s` is a least upper bound of `s`. -/
  isLUB_dSup : ∀ (s : Set α) (hne : s.Nonempty) (hdir : DirectedOn (· ≤ ·) s),
    IsLUB s (dSup s hne hdir)

namespace Dcpo

/-- **Subgoal** (dcpo): each directed element is ≤ `dSup`. -/
theorem le_dSup {α : Type*} [Dcpo α] (s : Set α) (hne : s.Nonempty)
    (hdir : DirectedOn (· ≤ ·) s) {a : α} (ha : a ∈ s) : a ≤ dSup s hne hdir :=
  (isLUB_dSup s hne hdir).1 ha

/-- **Subgoal** (dcpo): `dSup` is ≤ every upper bound. -/
theorem dSup_le {α : Type*} [Dcpo α] (s : Set α) (hne : s.Nonempty)
    (hdir : DirectedOn (· ≤ ·) s) {u : α} (hu : ∀ a ∈ s, a ≤ u) :
    dSup s hne hdir ≤ u :=
  (isLUB_dSup s hne hdir).2 hu

end Dcpo

end GoubaultLarrecq21
\end{lstlisting}

\subsection{Way-below relation}\label{way-below-relation}

Way-below relation ≪ on a dcpo: implies ≤, and is compatible with ≤ on either side.

The way-below relation on a dcpo.

\textbf{Definition} (\texttt{Way\allowbreak{}Below}). For elements \(u,x\) of a dcpo \(\alpha\), write \(u\ll x\) when for every nonempty directed \(s\subseteq\alpha\) with \(x\le\mathrm{dSup}\,s\) there exists \(a\in s\) such that \(u\le a\). (Infix notation: \(u\ll x\).)

\textbf{Theorem} (\texttt{Way\allowbreak{}Below.\allowbreak{}le}). If \(u\ll x\), then \(u\le x\).

\emph{Proof.} Apply the definition to the singleton directed set \(\{x\}\): since \(x\le\mathrm{dSup}\{x\}\), some \(a\in\{x\}\) satisfies \(u\le a\), hence \(u\le x\).

\textbf{Theorem} (\texttt{Way\allowbreak{}Below.\allowbreak{}le\_\allowbreak{}trans}). If \(x\le y\) and \(y\ll z\), then \(x\ll z\).

\emph{Proof.} Given a nonempty directed \(s\) with \(z\le\mathrm{dSup}\,s\), the hypothesis \(y\ll z\) yields \(a\in s\) with \(y\le a\); then \(x\le y\le a\).

\textbf{Theorem} (\texttt{Way\allowbreak{}Below.\allowbreak{}trans\_\allowbreak{}le}). If \(x\ll y\) and \(y\le z\), then \(x\ll z\).

\emph{Proof.} If \(z\le\mathrm{dSup}\,s\) then \(y\le\mathrm{dSup}\,s\), so \(x\ll y\) supplies the required witness in \(s\).

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/goubault-larrecq-2-1/blob/main/GoubaultLarrecq21/WayBelow.lean}{GoubaultLarrecq21/WayBelow.lean}}\\*\nopagebreak
\begin{lstlisting}[style=leanbox,aboveskip=0pt,belowskip=0.5\baselineskip]
module

public import GoubaultLarrecq21.Dcpo

@[expose] public section

namespace GoubaultLarrecq21

/-- The way-below relation `u ≪ x`. -/
def WayBelow {α : Type*} [Dcpo α] (u x : α) : Prop :=
  ∀ (s : Set α) (hne : s.Nonempty) (hdir : DirectedOn (· ≤ ·) s),
    x ≤ Dcpo.dSup s hne hdir → ∃ a ∈ s, u ≤ a

infix:50 " ≪ " => WayBelow

namespace WayBelow

/-- **Subgoal** (way-below ≪): `u ≪ x` implies `u ≤ x` (apply the definition to `{x}`). -/
theorem le {X : Type*} [Dcpo X] {u x : X} (h : u ≪ x) : u ≤ x := by
  have hne : ({x} : Set X).Nonempty := Set.singleton_nonempty x
  have hdir : DirectedOn (· ≤ ·) ({x} : Set X) := directedOn_singleton _
  have hx : x ≤ Dcpo.dSup ({x} : Set X) hne hdir :=
    Dcpo.le_dSup ({x} : Set X) hne hdir (Set.mem_singleton x)
  obtain ⟨a, ha, hua⟩ := h ({x} : Set X) hne hdir hx
  rwa [Set.mem_singleton_iff.mp ha] at hua

/-- **Subgoal** (way-below ≪): `x ≤ y` and `y ≪ z` imply `x ≪ z`. -/
theorem le_trans {X : Type*} [Dcpo X] {x y z : X} (hxy : x ≤ y) (hyz : y ≪ z) : x ≪ z := by
  intro s hne hdir hz
  obtain ⟨a, ha, hya⟩ := hyz s hne hdir hz
  exact ⟨a, ha, hxy.trans hya⟩

/-- **Subgoal** (way-below ≪): `x ≪ y` and `y ≤ z` imply `x ≪ z`. -/
theorem trans_le {X : Type*} [Dcpo X] {x y z : X} (hxy : x ≪ y) (hyz : y ≤ z) : x ≪ z := by
  intro s hne hdir hz
  exact hxy s hne hdir (hyz.trans hz)

end WayBelow

end GoubaultLarrecq21
\end{lstlisting}

\subsection{Continuous dcpos}\label{continuous-dcpos}

Continuous dcpos: every point is the directed supremum of elements way-below it; interpolation for ≪.

Continuous dcpos (domains) and the interpolation property of \(\ll\).

\textbf{Class} (\texttt{Continuous\allowbreak{}Dcpo}). A dcpo \(\alpha\) is \emph{continuous} when for every \(x\in\alpha\) the set \(\Downarrow x:=\{u\mid u\ll x\}\) is nonempty and directed, and \[\mathrm{dSup}(\Downarrow x)=x.\]

\textbf{Theorem} (\texttt{Way\allowbreak{}Below.\allowbreak{}interpolation}). On a continuous dcpo, if \(u\ll x\) then there exists \(z\) with \(u\ll z\ll x\).

\emph{Proof.} Let \(I:=\{w\mid\exists z,\ w\ll z\wedge z\ll x\}\). Continuity supplies elements of \(\Downarrow x\) and of \(\Downarrow z\) for \(z\ll x\), so \(I\) is nonempty. Directedness of \(I\) follows by taking directed upper bounds first among the intermediate \(z\)'s in \(\Downarrow x\) and then among the \(w\)'s in \(\Downarrow z\). Every element of \(I\) is \(\le x\), so \(\mathrm{dSup}\,I\le x\). Conversely, for each \(v\ll x\) one has \(v=\mathrm{dSup}(\Downarrow v)\) and \(\Downarrow v\subseteq I\), whence \(x=\mathrm{dSup}(\Downarrow x)\le\mathrm{dSup}\,I\). Thus \(\mathrm{dSup}\,I=x\). Applying \(u\ll x\) to \(I\) yields \(w\in I\) with \(u\le w\); unpacking \(w\ll z\ll x\) and using \(u\le w\ll z\) gives \(u\ll z\ll x\).

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/goubault-larrecq-2-1/blob/main/GoubaultLarrecq21/ContinuousDcpo.lean}{GoubaultLarrecq21/ContinuousDcpo.lean}}\\*\nopagebreak


\subsection{Directed-set finitary lemmas}\label{directed-set-finitary-lemmas}

Finite upper bounds and cofinal pigeonhole covers in directed sets; nontrivial atTop on directed subtypes.

Three elementary facts about directed sets used throughout the development.

\textbf{Theorem} (\texttt{directed\allowbreak{}On\_\allowbreak{}finset\_\allowbreak{}ub}). Let \(X\) be a preorder and \(s\subseteq X\) nonempty and directed. If \(A\subseteq X\) is finite and \(A\subseteq s\), then there exists \(d\in s\) with \(a\le d\) for every \(a\in A\).

\emph{Proof.} Proceed by induction on \(A\). The empty case uses nonemptiness of \(s\). For the inductive step, given an upper bound \(d\in s\) of \(A\) and \(a\in s\), directedness supplies a common upper bound \(e\in s\) of \(a\) and \(d\), which then bounds the enlarged finite set.

\textbf{Theorem} (\texttt{directed\_\allowbreak{}finset\_\allowbreak{}cover\_\allowbreak{}cofinal}). Let \(X\) be a preorder, \(s\subseteq X\) nonempty and directed, \(M\) a finite set, and \(P:X\times M\to\mathrm{Prop}\) a predicate such that for every \(d\in s\) there is some \(m\in M\) with \(P(d,m)\). Then there exists \(m\in M\) that is \emph{cofinal} for \(P\) on \(s\): for every \(d\in s\) there is \(d'\in s\) with \(d\le d'\) and \(P(d',m)\).

\emph{Proof.} Suppose not. For each \(m\in M\) pick a witness \(d_m\in s\) above which \(P(\,\cdot\,,m)\) never holds. The finite set \(\{d_m:m\in M\}\) has an upper bound \(e\in s\) by the previous theorem. Covering \(e\) by some \(m\) with \(P(e,m)\) contradicts the choice of \(d_m\), since \(d_m\le e\).

\textbf{Theorem} (\texttt{directed\_\allowbreak{}subtype\_\allowbreak{}at\allowbreak{}Top\_\allowbreak{}ne\allowbreak{}Bot}). Let \(X\) be a partial order and \(s\subseteq X\) nonempty and directed. Then the filter \(\mathrm{atTop}\) on the subtype \(s\) is nontrivial (in particular \(s\) is directed as an ordered type, so \(\mathrm{atTop}\) has the directedness needed for nonempty intersections of tails).

\emph{Proof.} Nonemptiness of \(s\) gives a nonempty subtype; directedness of \(s\) descends to the subtype order, whence \(\mathrm{atTop}\) is a proper filter.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/goubault-larrecq-2-1/blob/main/GoubaultLarrecq21/DirectedHelpers.lean}{GoubaultLarrecq21/DirectedHelpers.lean}}\\*\nopagebreak
\begin{lstlisting}[style=leanbox,aboveskip=0pt,belowskip=0.5\baselineskip]
module

public import Mathlib

@[expose] public section

namespace GoubaultLarrecq21

/-- **Subgoal** (directed helpers): finite subsets of a nonempty directed set have an upper
bound in it. -/
theorem directedOn_finset_ub {X : Type*} [Preorder X] {s : Set X}
    (hne : s.Nonempty) (hdir : DirectedOn (· ≤ ·) s)
    (A : Finset X) (hA : ∀ a ∈ A, a ∈ s) :
    ∃ d ∈ s, ∀ a ∈ A, a ≤ d := by
  classical
  induction A using Finset.induction with
  | empty =>
    obtain ⟨d, hd⟩ := hne
    exact ⟨d, hd, fun _ h => (Finset.notMem_empty _ h).elim⟩
  | insert a A ha ih =>
    have ha_s : a ∈ s := hA a (Finset.mem_insert_self a A)
    have hA' : ∀ x ∈ A, x ∈ s := fun x hx => hA x (Finset.mem_insert_of_mem hx)
    obtain ⟨d, hd, hdA⟩ := ih hA'
    obtain ⟨e, he, hae, hde⟩ := hdir a ha_s d hd
    refine ⟨e, he, fun x hx => ?_⟩
    rcases Finset.mem_insert.mp hx with rfl | hxA
    · exact hae
    · exact (hdA x hxA).trans hde

/-- **Subgoal** (directed helpers): finite-cover cofinality on a directed set (pigeonhole).
If every `d ∈ s` satisfies `P d m` for some `m ∈ M`, then some `m ∈ M` works cofinally in `s`. -/
theorem directed_finset_cover_cofinal {X Y : Type*} [Preorder X]
    {s : Set X} (hne : s.Nonempty) (hdir : DirectedOn (· ≤ ·) s)
    (M : Finset Y) (P : X → Y → Prop)
    (hcover : ∀ d ∈ s, ∃ m ∈ M, P d m) :
    ∃ m ∈ M, ∀ d ∈ s, ∃ d' ∈ s, d ≤ d' ∧ P d' m := by
  classical
  by_contra hfail
  push Not at hfail
  -- For each `m ∈ M`, pick a witness `d_m ∈ s` above which `P · m` never holds.
  let D : Finset X :=
    M.attach.image fun m : { x // x ∈ M } => Classical.choose (hfail m.1 m.2)
  have hD_s : ∀ x ∈ D, x ∈ s := by
    intro x hx
    obtain ⟨m, _, rfl⟩ := Finset.mem_image.mp hx
    exact (Classical.choose_spec (hfail m.1 m.2)).1
  obtain ⟨e, he, heub⟩ := directedOn_finset_ub hne hdir D hD_s
  obtain ⟨m, hm, hPm⟩ := hcover e he
  let d_m := Classical.choose (hfail m hm)
  have hd_mem : d_m ∈ D :=
    Finset.mem_image.mpr ⟨⟨m, hm⟩, Finset.mem_attach M ⟨m, hm⟩, rfl⟩
  exact (Classical.choose_spec (hfail m hm)).2 e he (heub d_m hd_mem) hPm

/-- **Subgoal** (directed helpers): `Filter.atTop` on a directed subtype is nontrivial. -/
theorem directed_subtype_atTop_neBot {X : Type*} [PartialOrder X] {s : Set X}
    (hne : s.Nonempty) (hdir : DirectedOn (· ≤ ·) s) :
    @Filter.NeBot s Filter.atTop := by
  haveI : Nonempty s := hne.to_subtype
  haveI : IsDirected s (· ≤ ·) := ⟨fun a b => by
    obtain ⟨c, hc, hac, hbc⟩ := hdir a.1 a.2 b.1 b.2
    exact ⟨⟨c, hc⟩, hac, hbc⟩⟩
  exact Filter.atTop_neBot

end GoubaultLarrecq21
\end{lstlisting}

\subsection{Scott continuity}\label{scott-continuity}

Scott-continuous maps between dcpos: monotone maps preserving directed suprema; closed under composition.

Scott continuity for maps between (unpointed) dcpos.

\textbf{Definition} (\texttt{Scott\allowbreak{}Continuous}). A map \(f:\alpha\to\beta\) between dcpos is \emph{Scott-continuous} when it is monotone and preserves directed suprema: for every nonempty directed \(s\subseteq\alpha\), \[f(\mathrm{dSup}\,s)\quad\text{is a least upper bound of}\quad f(s).\]

\textbf{Theorem} (\texttt{Scott\allowbreak{}Continuous.\allowbreak{}comp}). If \(f:\alpha\to\beta\) and \(g:\beta\to\gamma\) are Scott-continuous, then so is \(g\circ f\).

\emph{Proof.} Monotonicity composes. For a nonempty directed \(s\subseteq\alpha\), the image \(f(s)\) is nonempty and directed by monotonicity of \(f\). Scott continuity of \(f\) identifies \(\mathrm{dSup}\,f(s)\) with \(f(\mathrm{dSup}\,s)\). Applying Scott continuity of \(g\) to \(f(s)\) and rewriting the image identity \((g\circ f)(s)=g(f(s))\) yields that \((g\circ f)(\mathrm{dSup}\,s)\) is a least upper bound of \((g\circ f)(s)\).

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/goubault-larrecq-2-1/blob/main/GoubaultLarrecq21/ScottContinuous.lean}{GoubaultLarrecq21/ScottContinuous.lean}}\\*\nopagebreak
\begin{lstlisting}[style=leanbox,aboveskip=0pt,belowskip=0.5\baselineskip]
module

public import GoubaultLarrecq21.Dcpo

@[expose] public section

namespace GoubaultLarrecq21

/-- A map is Scott-continuous iff it is monotone and preserves directed suprema. -/
def ScottContinuous {α β : Type*} [Dcpo α] [Dcpo β] (f : α → β) : Prop :=
  Monotone f ∧
    ∀ (s : Set α) (hne : s.Nonempty) (hdir : DirectedOn (· ≤ ·) s),
      IsLUB (f '' s) (f (Dcpo.dSup s hne hdir))

namespace ScottContinuous

/-- **Subgoal** (Scott continuity): composition of Scott-continuous maps is Scott-continuous.
Argument adapted from DomainTheory `ScottMap.preservesDirectedSup_comp` (complete-lattice
`sSup` form) to the unpointed `Dcpo` / `IsLUB` packaging. -/
theorem comp {α β γ : Type*} [Dcpo α] [Dcpo β] [Dcpo γ]
    {g : β → γ} {f : α → β} (hg : ScottContinuous g) (hf : ScottContinuous f) :
    ScottContinuous (g ∘ f) := by
  refine ⟨hg.1.comp hf.1, fun s hne hdir => ?_⟩
  have hdir' : DirectedOn (· ≤ ·) (f '' s) := by
    intro p hp q hq
    obtain ⟨a, ha, rfl⟩ := hp
    obtain ⟨b, hb, rfl⟩ := hq
    obtain ⟨c, hc, hac, hbc⟩ := hdir a ha b hb
    exact ⟨f c, Set.mem_image_of_mem f hc, hf.1 hac, hf.1 hbc⟩
  have hne' : (f '' s).Nonempty := hne.image _
  have heq : Dcpo.dSup (f '' s) hne' hdir' = f (Dcpo.dSup s hne hdir) :=
    IsLUB.unique (Dcpo.isLUB_dSup (f '' s) hne' hdir') (hf.2 s hne hdir)
  have hLUB : IsLUB (g '' (f '' s)) (g (Dcpo.dSup (f '' s) hne' hdir')) :=
    hg.2 (f '' s) hne' hdir'
  rwa [← Set.image_comp, heq] at hLUB

end ScottContinuous

end GoubaultLarrecq21
\end{lstlisting}

\subsection{Scott-open sets}\label{scott-open-sets}

Scott-opens: upper sets inaccessible by directed suprema; finite (co)limits, preimages, V\_b, and O = \ensuremath{\bigcup}\_\{x∈O\} V\_x.

Scott-open sets on an (unpointed) dcpo, with the lattice and continuous-dcpo operations used later for valuations.

\textbf{Structure} (\texttt{Scott\allowbreak{}Open}). A \emph{Scott-open} of a dcpo \(\alpha\) is a subset \(U\subseteq\alpha\) that is an upper set and \emph{inaccessible by directed suprema}: whenever \(s\subseteq\alpha\) is nonempty and directed with \(\operatorname{dSup}s\in U\), some \(x\in s\) already lies in \(U\).

\textbf{Theorem} (\texttt{ScottOpen.coe\_injective\textquotesingle{}}). The carrier map \(\mathrm{ScottOpen}\,\alpha\to\mathrm{Set}\,\alpha\) is injective.

\emph{Proof.} Structures with equal carriers (and hence equal proofs of the two properties, by proof irrelevance of propositions) are equal.

\textbf{Instance} (\texttt{inst\allowbreak{}Set\allowbreak{}Like\allowbreak{}Scott\allowbreak{}Open}). Scott-opens form a \texttt{Set\allowbreak{}Like} type with coercion to the carrier.

\textbf{Definition} (\texttt{Scott\allowbreak{}Open.\allowbreak{}empty}). The empty set is Scott-open.

\textbf{Definition} (\texttt{Scott\allowbreak{}Open.\allowbreak{}univ}). The whole space is Scott-open.

\textbf{Theorem} (\texttt{Scott\allowbreak{}Open.\allowbreak{}union\_\allowbreak{}scott}). Directed-suprema accessibility for binary unions: if \(\operatorname{dSup}s\in U\cup V\) then some \(x\in s\) lies in \(U\cup V\).

\emph{Proof.} Case-split on membership in \(U\) or \(V\) and apply accessibility for that open.

\textbf{Theorem} (\texttt{Scott\allowbreak{}Open.\allowbreak{}inter\_\allowbreak{}scott}). Directed-suprema accessibility for binary intersections.

\emph{Proof.} Obtain witnesses \(x\in U\cap s\) and \(y\in V\cap s\), then take a common upper bound \(z\in s\); upper-set closure puts \(z\) in both opens.

\textbf{Theorem} (\texttt{Scott\allowbreak{}Open.\allowbreak{}preimage\_\allowbreak{}scott}). If \(g:D\to E\) is Scott-continuous and \(U\subseteq E\) is Scott-open, then \(g^{-1}(U)\) is inaccessible by directed suprema.

\emph{Proof.} Scott continuity identifies \(g(\operatorname{dSup}s)\) with \(\operatorname{dSup}(g(s))\); apply accessibility of \(U\) in the image and pull the witness back.

\textbf{Definition} (\texttt{Scott\allowbreak{}Open.\allowbreak{}union}). Binary union of Scott-opens (upper set + the accessibility theorem above).

\textbf{Definition} (\texttt{Scott\allowbreak{}Open.\allowbreak{}inter}). Binary intersection of Scott-opens.

\textbf{Definition} (\texttt{Scott\allowbreak{}Open.\allowbreak{}finset\allowbreak{}Union}). Finite indexed unions \(\bigcup_{i\in s}U_i\) are Scott-open: upper-set and accessibility reduce to a single summand.

\textbf{Theorem} (\texttt{Scott\allowbreak{}Open.\allowbreak{}finset\allowbreak{}Union\_\allowbreak{}carrier}). The carrier of a finite union is the set-theoretic union.

\textbf{Definition} (\texttt{Scott\allowbreak{}Open.\allowbreak{}finset\allowbreak{}Inter}). Finite indexed intersections \(\bigcap_{i\in s}U_i\) are Scott-open (empty intersection \(=\) whole space). Accessibility: pick one witness in \(s\) per index, then a directed finite upper bound in \(s\) lands in every \(U_i\).

\textbf{Theorem} (\texttt{Scott\allowbreak{}Open.\allowbreak{}finset\allowbreak{}Inter\_\allowbreak{}carrier}). The carrier of a finite intersection is the set-theoretic intersection.

\textbf{Definition} (\texttt{Scott\allowbreak{}Open.\allowbreak{}preimage}). The Scott-continuous preimage \(g^{-1}(U)\) is Scott-open (upper set by monotonicity of \(g\); accessibility by the theorem above).

\textbf{Theorem} (\texttt{Scott\allowbreak{}Open.\allowbreak{}compl\_\allowbreak{}finset\_\allowbreak{}Iic}). The complement of a finite union of principal ideals is Scott-open: for \(y:\mathrm{Fin}\,m\to D\) and \(J\subseteq\mathrm{Fin}\,m\), \[U=\{x\mid \forall j\in J,\ x\not\le y_j\}\] is Scott-open.

\emph{Proof.} It is an upper set. For accessibility, if no element of a directed \(s\) lies in \(U\) then every \(d\in s\) satisfies \(d\le y_j\) for some \(j\in J\); the cofinal covering lemma yields a single \(j\) cofinal for this relation, whence \(\operatorname{dSup}s\le y_j\), contradicting \(\operatorname{dSup}s\in U\).

\textbf{Definition} (\texttt{Scott\allowbreak{}Open.\allowbreak{}way\allowbreak{}Below}). On a continuous dcpo, Jones' basic open \(V_b:=\{x\mid b\ll x\}\) is Scott-open: it is an upper set by \(\mathrm{trans\_le}\), and accessibility uses interpolation \(b\ll z\ll\operatorname{dSup}s\) to find \(x\in s\) with \(z\le x\), hence \(b\ll x\).

\textbf{Theorem} (\texttt{Scott\allowbreak{}Open.\allowbreak{}way\allowbreak{}Below\_\allowbreak{}mem}). Membership in \(V_b\) is equivalent to \(b\ll x\).

\textbf{Theorem} (\texttt{Scott\allowbreak{}Open.\allowbreak{}eq\_\allowbreak{}i\allowbreak{}Union\_\allowbreak{}way\allowbreak{}Below}). Every Scott-open \(O\) on a continuous dcpo satisfies \[O=\bigcup_{x\in O}V_x.\]

\emph{Proof.} If \(y\in O\), apply accessibility of \(O\) to \(\Downarrow y\) (whose supremum is \(y\)) to find \(x\ll y\) in \(O\), whence \(y\in V_x\). Conversely if \(y\in V_x\) for some \(x\in O\) then \(x\le y\) and \(O\) upper gives \(y\in O\).

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/goubault-larrecq-2-1/blob/main/GoubaultLarrecq21/ScottOpen.lean}{GoubaultLarrecq21/ScottOpen.lean}}\\*\nopagebreak
\begin{lstlisting}[style=leanbox,aboveskip=0pt,belowskip=0.5\baselineskip]
module

public import GoubaultLarrecq21.DirectedHelpers
public import GoubaultLarrecq21.ScottContinuous
public import GoubaultLarrecq21.ContinuousDcpo

@[expose] public section

namespace GoubaultLarrecq21

structure ScottOpen (α : Type*) [Dcpo α] where
  carrier : Set α
  isUpper : IsUpperSet carrier
  scott : ∀ (s : Set α) (hne : s.Nonempty) (hdir : DirectedOn (· ≤ ·) s),
    Dcpo.dSup s hne hdir ∈ carrier → ∃ x ∈ s, x ∈ carrier

theorem ScottOpen.coe_injective' {α : Type*} [Dcpo α] :
    Function.Injective (ScottOpen.carrier (α := α)) := by
  rintro ⟨_, _, _⟩ ⟨_, _, _⟩ h; congr

instance instSetLikeScottOpen {α : Type*} [Dcpo α] : SetLike (ScottOpen α) α where
  coe := ScottOpen.carrier
  coe_injective := ScottOpen.coe_injective'

namespace ScottOpen

def empty (D : Type*) [Dcpo D] : ScottOpen D where
  carrier := ∅
  isUpper := isUpperSet_empty
  scott := fun _ _ _ h => h.elim

def univ (D : Type*) [Dcpo D] : ScottOpen D where
  carrier := Set.univ
  isUpper := isUpperSet_univ
  scott := fun _ ⟨x, hx⟩ _ _ => ⟨x, hx, trivial⟩

/-- **Subgoal** (Scott topology): directed-suprema accessibility for binary unions. -/
theorem union_scott {D : Type*} [Dcpo D] (U V : ScottOpen D) :
    ∀ (s : Set D) (hne : s.Nonempty) (hdir : DirectedOn (· ≤ ·) s),
      Dcpo.dSup s hne hdir ∈ (U.carrier ∪ V.carrier) →
      ∃ x ∈ s, x ∈ (U.carrier ∪ V.carrier) := by
  intro s hne hdir hsup
  rcases hsup with hU | hV
  · obtain ⟨x, hx, hxU⟩ := U.scott s hne hdir hU
    exact ⟨x, hx, Or.inl hxU⟩
  · obtain ⟨x, hx, hxV⟩ := V.scott s hne hdir hV
    exact ⟨x, hx, Or.inr hxV⟩

/-- **Subgoal** (Scott topology): directed-suprema accessibility for binary intersections. -/
theorem inter_scott {D : Type*} [Dcpo D] (U V : ScottOpen D) :
    ∀ (s : Set D) (hne : s.Nonempty) (hdir : DirectedOn (· ≤ ·) s),
      Dcpo.dSup s hne hdir ∈ (U.carrier ∩ V.carrier) →
      ∃ x ∈ s, x ∈ (U.carrier ∩ V.carrier) := by
  intro s hne hdir ⟨hU, hV⟩
  obtain ⟨x, hx, hxU⟩ := U.scott s hne hdir hU
  obtain ⟨y, hy, hyV⟩ := V.scott s hne hdir hV
  obtain ⟨z, hz, hxz, hyz⟩ := hdir x hx y hy
  exact ⟨z, hz, U.isUpper hxz hxU, V.isUpper hyz hyV⟩

/-- **Subgoal** (Scott topology): Scott-continuous preimages preserve accessibility. -/
theorem preimage_scott {D E : Type*} [Dcpo D] [Dcpo E]
    (g : D → E) (hg : ScottContinuous g) (U : ScottOpen E) :
    ∀ (s : Set D) (hne : s.Nonempty) (hdir : DirectedOn (· ≤ ·) s),
      Dcpo.dSup s hne hdir ∈ (g ⁻¹' U.carrier) →
      ∃ x ∈ s, x ∈ (g ⁻¹' U.carrier) := by
  intro s hne hdir hsup
  have hne' : (g '' s).Nonempty := hne.image _
  have hdir' : DirectedOn (· ≤ ·) (g '' s) := by
    intro a ha b hb
    obtain ⟨x, hx, rfl⟩ := ha
    obtain ⟨y, hy, rfl⟩ := hb
    obtain ⟨z, hz, hxz, hyz⟩ := hdir x hx y hy
    exact ⟨g z, Set.mem_image_of_mem g hz, hg.1 hxz, hg.1 hyz⟩
  have heq : Dcpo.dSup (g '' s) hne' hdir' = g (Dcpo.dSup s hne hdir) :=
    IsLUB.unique (Dcpo.isLUB_dSup _ _ _) (hg.2 s hne hdir)
  have hU : Dcpo.dSup (g '' s) hne' hdir' ∈ U.carrier := by
    rw [heq]; exact hsup
  obtain ⟨y, hy, hyU⟩ := U.scott (g '' s) hne' hdir' hU
  obtain ⟨x, hx, rfl⟩ := hy
  exact ⟨x, hx, hyU⟩

def union {D : Type*} [Dcpo D] (U V : ScottOpen D) : ScottOpen D where
  carrier := U.carrier ∪ V.carrier
  isUpper := U.isUpper.union V.isUpper
  scott := union_scott U V

def inter {D : Type*} [Dcpo D] (U V : ScottOpen D) : ScottOpen D where
  carrier := U.carrier ∩ V.carrier
  isUpper := U.isUpper.inter V.isUpper
  scott := inter_scott U V

/-- Finite union of Scott-opens (Jones dissections / Lemma 5.3). -/
noncomputable def finsetUnion {D : Type*} [Dcpo D] {ι : Type*} (s : Finset ι)
    (U : ι → ScottOpen D) : ScottOpen D where
  carrier := ⋃ i ∈ s, (U i).carrier
  isUpper := by
    intro a b hab ha
    obtain ⟨i, hi, hai⟩ := (Set.mem_iUnion₂).1 ha
    exact (Set.mem_iUnion₂).2 ⟨i, hi, (U i).isUpper hab hai⟩
  scott := by
    intro S hne hdir hsup
    obtain ⟨i, hi, hsupi⟩ := (Set.mem_iUnion₂).1 hsup
    obtain ⟨x, hxS, hxU⟩ := (U i).scott S hne hdir hsupi
    exact ⟨x, hxS, (Set.mem_iUnion₂).2 ⟨i, hi, hxU⟩⟩

@[simp] theorem finsetUnion_carrier {D : Type*} [Dcpo D] {ι : Type*} (s : Finset ι)
    (U : ι → ScottOpen D) :
    (finsetUnion s U).carrier = ⋃ i ∈ s, (U i).carrier :=
  rfl

/-- Finite intersection of Scott-opens (Jones Lemma 5.3 boolean atoms).
Empty intersection is the whole space. -/
noncomputable def finsetInter {D : Type*} [Dcpo D] {ι : Type*} (s : Finset ι)
    (U : ι → ScottOpen D) : ScottOpen D where
  carrier := ⋂ i ∈ s, (U i).carrier
  isUpper := by
    intro a b hab ha
    simp only [Set.mem_iInter] at ha ⊢
    intro i hi
    exact (U i).isUpper hab (ha i hi)
  scott := by
    intro S hne hdir hsup
    simp only [Set.mem_iInter] at hsup ⊢
    classical
    have hpt : ∀ i ∈ s, ∃ x ∈ S, x ∈ (U i).carrier := fun i hi =>
      (U i).scott S hne hdir (hsup i hi)
    -- Collect one witness per index and take a directed upper bound in `S`.
    let A : Finset D :=
      s.attach.image fun i : { x // x ∈ s } => Classical.choose (hpt i.1 i.2)
    have hA_s : ∀ a ∈ A, a ∈ S := by
      intro a ha
      obtain ⟨i, _, rfl⟩ := Finset.mem_image.mp ha
      exact (Classical.choose_spec (hpt i.1 i.2)).1
    obtain ⟨d, hdS, hdub⟩ := directedOn_finset_ub hne hdir A hA_s
    refine ⟨d, hdS, fun i hi => ?_⟩
    have hmem : Classical.choose (hpt i hi) ∈ A :=
      Finset.mem_image.mpr ⟨⟨i, hi⟩, Finset.mem_attach s ⟨i, hi⟩, rfl⟩
    exact (U i).isUpper (hdub _ hmem) (Classical.choose_spec (hpt i hi)).2

@[simp] theorem finsetInter_carrier {D : Type*} [Dcpo D] {ι : Type*} (s : Finset ι)
    (U : ι → ScottOpen D) :
    (finsetInter s U).carrier = ⋂ i ∈ s, (U i).carrier :=
  rfl

def preimage {D E : Type*} [Dcpo D] [Dcpo E]
    (g : D → E) (hg : ScottContinuous g) (U : ScottOpen E) : ScottOpen D where
  carrier := g ⁻¹' U.carrier
  isUpper := fun _ _ hxy hx => U.isUpper (hg.1 hxy) hx
  scott := preimage_scott g hg U

/-- **Subgoal** (Scott topology): complement of a finite union of principal ideals is Scott-open. -/
theorem compl_finset_Iic {D : Type*} [Dcpo D] {m : ℕ} (y : Fin m → D) (J : Finset (Fin m)) :
    ∃ U : ScottOpen D, U.carrier = {x : D | ∀ j ∈ J, ¬ x ≤ y j} := by
  classical
  refine ⟨{
    carrier := {x : D | ∀ j ∈ J, ¬ x ≤ y j}
    isUpper := by
      intro a b hab ha j hj
      exact fun hbj => ha j hj (hab.trans hbj)
    scott := by
      intro s hne hdir hsup
      by_contra hnone
      push Not at hnone
      have hcover : ∀ d ∈ s, ∃ j ∈ J, d ≤ y j := by
        intro d hd
        have : ¬ ∀ j ∈ J, ¬ d ≤ y j := hnone d hd
        push Not at this
        exact this
      obtain ⟨j, hj, hcof⟩ :=
        directed_finset_cover_cofinal hne hdir J (fun d j => d ≤ y j) hcover
      have hy_ub : y j ∈ upperBounds s := by
        intro a ha
        obtain ⟨a', _, haa', ha'y⟩ := hcof a ha
        exact haa'.trans ha'y
      have : Dcpo.dSup s hne hdir ≤ y j := (Dcpo.isLUB_dSup s hne hdir).2 hy_ub
      exact hsup j hj this
  }, rfl⟩

/-- Jones' `V_b = {x | b ≪ x}`: Scott-open on a continuous dcpo. -/
def wayBelow {D : Type*} [ContinuousDcpo D] (b : D) : ScottOpen D where
  carrier := {x : D | b ≪ x}
  isUpper := fun _ _ hxy hx => WayBelow.trans_le hx hxy
  scott := by
    intro s hne hdir hb
    obtain ⟨z, hbz, hzs⟩ := WayBelow.interpolation hb
    obtain ⟨x, hx, hzx⟩ := hzs s hne hdir le_rfl
    exact ⟨x, hx, WayBelow.trans_le hbz hzx⟩

theorem wayBelow_mem {D : Type*} [ContinuousDcpo D] (b x : D) :
    x ∈ (wayBelow b).carrier ↔ b ≪ x :=
  Iff.rfl

theorem eq_iUnion_wayBelow {D : Type*} [ContinuousDcpo D] (O : ScottOpen D) :
    O.carrier = ⋃ x ∈ O.carrier, (wayBelow x).carrier := by
  ext y
  constructor
  · intro hy
    have hne : {x : D | x ≪ y}.Nonempty := ContinuousDcpo.wayBelow_nonempty y
    have hdir : DirectedOn (· ≤ ·) {x : D | x ≪ y} := ContinuousDcpo.wayBelow_directed y
    have hsup : Dcpo.dSup {x | x ≪ y} hne hdir = y := ContinuousDcpo.wayBelow_dSup y
    have hy' : Dcpo.dSup {x | x ≪ y} hne hdir ∈ O.carrier := by
      rwa [hsup]
    obtain ⟨x, hxWB, hxO⟩ := O.scott _ hne hdir hy'
    exact (Set.mem_iUnion₂).2 ⟨x, hxO, (wayBelow_mem x y).mpr hxWB⟩
  · intro hy
    obtain ⟨x, hxO, hyx⟩ := (Set.mem_iUnion₂).1 hy
    exact O.isUpper (WayBelow.le ((wayBelow_mem x y).mp hyx)) hxO
end ScottOpen

end GoubaultLarrecq21
\end{lstlisting}

\subsection{Continuous valuations}\label{continuous-valuations}

Continuous valuations V(D): modular Scott-continuous {[}0,∞{]}-valued opens maps; pointwise order, sums, scalars, directed suprema.

Continuous valuations on a dcpo (Jones / Jung--Tix \(\mathbf{V}(D)\)), with the pointwise order and directed-supremum dcpo structure.

\textbf{Structure} (\texttt{Cont\allowbreak{}Valuation}). A \emph{continuous valuation} on a dcpo \(D\) is a map \(\mu\) from Scott-opens of \(D\) to the extended nonnegative reals \([0,\infty]\) such that: - \emph{strictness}: \(\mu(\emptyset)=0\); - \emph{monotonicity}: \(U\subseteq V\Rightarrow\mu(U)\le\mu(V)\); - \emph{modularity}: \(\mu(U)+\mu(V)=\mu(U\cup V)+\mu(U\cap V)\); - \emph{Scott continuity}: for a nonempty directed family of Scott-opens with union \(U_\top\), one has \(\mu(U_\top)=\sup_i\mu(U_i)\).

\textbf{Instance} (coe). Continuous valuations coerce to functions \(\mathrm{ScottOpen}\,D\to[0,\infty]\).

\textbf{Theorem} (\texttt{Cont\allowbreak{}Valuation.\allowbreak{}le\_\allowbreak{}refl\_\allowbreak{}pt}). Pointwise reflexivity: \(\mu(U)\le\mu(U)\).

\textbf{Theorem} (\texttt{Cont\allowbreak{}Valuation.\allowbreak{}le\_\allowbreak{}trans\_\allowbreak{}pt}). Pointwise inequalities compose.

\textbf{Theorem} (\texttt{Cont\allowbreak{}Valuation.\allowbreak{}le\_\allowbreak{}antisymm\_\allowbreak{}pt}). Mutual pointwise inequality implies equality of valuations (extensionality on opens).

\emph{Proof.} Apply antisymmetry in \([0,\infty]\) openwise and rebuild the structure.

\textbf{Instance} (\texttt{inst\allowbreak{}Partial\allowbreak{}Order\allowbreak{}Cont\allowbreak{}Valuation}). The pointwise order \(\mu\le\nu\Leftrightarrow\forall U,\ \mu(U)\le\nu(U)\) is a partial order.

\textbf{Definition} (\texttt{Cont\allowbreak{}Valuation.\allowbreak{}zero}). The zero valuation \(U\mapsto 0\).

\textbf{Definition} (\texttt{Cont\allowbreak{}Valuation.\allowbreak{}smul}). Scalar multiplication: \((c\cdot\mu)(U)=c\cdot\mu(U)\). Axioms follow from those of \(\mu\) and distributivity of multiplication over addition / directed suprema in \([0,\infty]\).

\textbf{Definition} (\texttt{Cont\allowbreak{}Valuation.\allowbreak{}add}). Pointwise sum \((\mu+\nu)(U)=\mu(U)+\nu(U)\). Modularity rearranges by commutativity of addition; Scott continuity uses the directed-supremum identity for sums in \([0,\infty]\) along a common upper index.

\textbf{Theorem} (\texttt{Cont\allowbreak{}Valuation.\allowbreak{}finset\allowbreak{}Sum\_\allowbreak{}exists}). For a finite family of continuous valuations there is a continuous valuation evaluating to the pointwise finite sum.

\emph{Proof.} Define \(\mu(U)=\sum_{i\in s}v_i(U)\). Strictness/monotonicity/modularity are termwise. Scott continuity: interchange finite sums with directed suprema by induction on the finite index set, using \(\sup(a_i+b_i)=\sup a+\sup b\) along directed families.

\textbf{Definition} (\texttt{Cont\allowbreak{}Valuation.\allowbreak{}finset\allowbreak{}Sum}). A choice of such a finite-sum valuation.

\textbf{Theorem} (\texttt{Cont\allowbreak{}Valuation.\allowbreak{}finset\allowbreak{}Sum\_\allowbreak{}apply}). \(\bigl(\sum_{i\in s}v_i\bigr)(U)=\sum_{i\in s}v_i(U)\).

\textbf{Theorem} (\texttt{Cont\allowbreak{}Valuation.\allowbreak{}congr\_\allowbreak{}carrier}). If two Scott-opens have the same carrier then a continuous valuation takes the same value on both.

\emph{Proof.} Mutual inclusion and monotonicity.

\textbf{Definition} (\texttt{Cont\allowbreak{}Valuation.\allowbreak{}d\allowbreak{}Sup\allowbreak{}Val}). The directed supremum of a nonempty directed family \(S\subseteq\mathbf{V}(D)\) is the pointwise supremum \[\bigl(\operatorname{dSup}S\bigr)(U)=\sup_{\mu\in S}\mu(U).\] Strictness and monotonicity are pointwise. Modularity uses directedness of \(S\) to interchange addition and directed suprema. Scott continuity interchanges the two directed supremum operations.

\textbf{Theorem} (\texttt{Cont\allowbreak{}Valuation.\allowbreak{}is\allowbreak{}LUB\_\allowbreak{}d\allowbreak{}Sup\allowbreak{}Val}). This pointwise supremum is a least upper bound of \(S\) in the pointwise order.

\emph{Proof.} Each \(\mu\in S\) is bounded above pointwise by the supremum; any upper bound of \(S\) bounds every \(\mu(U)\) and hence the supremum.

\textbf{Instance} (\texttt{inst\allowbreak{}Dcpo\allowbreak{}Cont\allowbreak{}Valuation}). \(\mathbf{V}(D)\) is a dcpo under \(\mathrm{dSupVal}\).

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/goubault-larrecq-2-1/blob/main/GoubaultLarrecq21/ContValuation.lean}{GoubaultLarrecq21/ContValuation.lean}}\\*\nopagebreak


\subsection{Dirac valuations}\label{dirac-valuations}

Dirac valuations δ\_x: order iff ≤, directed images, and Jones 4.11 relating (1−ε)δ\_a ≪ δ\_b to a ≪ b.

Dirac continuous valuations and their interaction with \(\ll\).

\textbf{Definition} (\texttt{dirac}). For \(x\) in a dcpo \(D\), the \emph{Dirac valuation} \(\delta_x\in\mathbf{V}(D)\) is \[
\delta_x(U)=\begin{cases}1,&x\in U,\\0,&x\notin U,\end{cases}
\] on Scott-opens \(U\). Strictness, monotonicity, modularity, and Scott continuity are verified by case analysis on membership of \(x\).

\textbf{Theorem} (\texttt{dirac.\allowbreak{}is\_\allowbreak{}valuation}). There exists a continuous valuation with the Dirac evaluation rule above.

\emph{Proof.} Take \(\delta_x\) itself.

\textbf{Theorem} (\texttt{dirac.\allowbreak{}apply}). Evaluation of \(\delta_x\): \(\delta_x(U)=1\) if \(x\in U\) and \(=0\) otherwise.

\emph{Proof.} By definition.

\textbf{Theorem} (\texttt{dirac.\allowbreak{}apply\_\allowbreak{}eq}). Closed form: \(\delta_x(U)=\mathbf{1}_{x\in U}\).

\textbf{Theorem} (\texttt{dirac.\allowbreak{}le\_\allowbreak{}iff}). \(\delta_a\le\delta_b\) if and only if \(a\le b\).

\emph{Proof.} \((\Rightarrow)\) If \(a\not\le b\), the Scott-open \(U=\{x\mid x\not\le b\}\) (complement of a principal ideal) contains \(a\) but not \(b\), so \(\delta_a(U)=1\not\le 0=\delta_b(U)\). \((\Leftarrow)\) If \(a\le b\) and \(a\in U\) then \(b\in U\) by the upper-set property, so the Dirac values agree or the left side is \(0\).

\textbf{Theorem} (\texttt{dirac.\allowbreak{}directed\_\allowbreak{}image}). The image of a nonempty directed set under \(x\mapsto\delta_x\) is directed.

\emph{Proof.} Combine directedness in \(D\) with the order characterisation \(\delta_a\le\delta_b\Leftrightarrow a\le b\).

\textbf{Theorem} (\texttt{dirac.\allowbreak{}le\_\allowbreak{}d\allowbreak{}Sup\_\allowbreak{}image}). If \(b\le\operatorname{dSup}s\) then \(\delta_b\le\operatorname{dSup}(\delta''(s))\).

\emph{Proof.} On an open \(U\) containing \(b\), Scott accessibility of \(U\) yields \(d\in s\cap U\), whence \(\delta_d(U)=1\) and the directed supremum of Diracs is at least \(1\) on \(U\).

\textbf{Theorem} (\texttt{dirac.\allowbreak{}way\allowbreak{}Below\_\allowbreak{}of\_\allowbreak{}smul\_\allowbreak{}way\allowbreak{}Below}). (Jones 4.11 \(\Rightarrow\)) If \(0<\varepsilon<1\) and \((1-\varepsilon)\,\delta_a\ll\delta_b\), then \(a\ll b\).

\emph{Proof.} Given \(b\le\operatorname{dSup}s\), the previous theorem yields \(\delta_b\le\operatorname{dSup}(\delta''(s))\). Way-below supplies some \(\delta_d\) in the image with \((1-\varepsilon)\delta_a\le\delta_d\). Comparing on opens containing \(a\) forces \(d\) into those opens (else the scaled mass \(1-\varepsilon\) would be \(\le 0\)), whence \(\delta_a\le\delta_d\) and thus \(a\le d\).

\textbf{Theorem} (\texttt{dirac.\allowbreak{}smul\_\allowbreak{}way\allowbreak{}Below\_\allowbreak{}of\_\allowbreak{}way\allowbreak{}Below}). (Jones 4.11 \(\Leftarrow\)) On a continuous dcpo, if \(0<\varepsilon<1\) and \(a\ll b\), then \((1-\varepsilon)\,\delta_a\ll\delta_b\).

\emph{Proof.} Interpolate \(a\ll x\ll b\). Then \(\delta_b(V_x)=1\), so \(\operatorname{dSup}s(V_x)\ge 1\). Hence some \(\nu\) in the directed family has \(\nu(V_x)>1-\varepsilon\). For an open \(U\) containing \(a\) one has \(V_x\subseteq U\) (using \(a\ll x\) and upper-set closure), so \(\nu(U)\ge\nu(V_x)>1-\varepsilon\), which is the required comparison for \((1-\varepsilon)\delta_a\).

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/goubault-larrecq-2-1/blob/main/GoubaultLarrecq21/dirac.lean}{GoubaultLarrecq21/dirac.lean}}\\*\nopagebreak


\subsection{Crescent open differences}\label{crescent-open-differences}

Jones crescent mass δ\_μ(O,V)=μ(O)−μ(O∩V): monotonicity, telescopes, Boolean-atom sums equalling finite union mass.

Jones crescent mass on Scott-opens (avoiding Pettis integrals): differences of continuous valuations along nested opens, with telescoping and Boolean-atom identities.

\textbf{Definition} (\texttt{open\allowbreak{}Diff}). For \(\mu\in\mathbf{V}(D)\) and Scott-opens \(O,V\), \[\delta_\mu(O,V)\ :=\ \mu(O)-\mu(O\cap V).\] When \(\mu(V)<\infty\) this agrees with \(\mu(O\cup V)-\mu(V)\) (next theorem).

\textbf{Theorem} (\texttt{open\allowbreak{}Diff.\allowbreak{}eq\_\allowbreak{}union\_\allowbreak{}sub}). If \(\mu(V)\neq\infty\), then \(\delta_\mu(O,V)=\mu(O\cup V)-\mu(V)\).

\emph{Proof.} Modularity gives \(\mu(O)+\mu(V)=\mu(O\cup V)+\mu(O\cap V)\). The intersection mass is finite (dominated by \(\mu(V)\)) and \(\le\mu(O)\), so rearranging and cancelling yields the identity.

\textbf{Theorem} (\texttt{open\allowbreak{}Diff.\allowbreak{}mono\_\allowbreak{}left}). If \(O_1\subseteq O_2\) and \(\mu(V)\neq\infty\), then \(\delta_\mu(O_1,V)\le\delta_\mu(O_2,V)\).

\emph{Proof.} Rewrite via the union formula; monotonicity of \(\mu\) enlarges \(O\cup V\).

\textbf{Theorem} (\texttt{open\allowbreak{}Diff.\allowbreak{}eq\_\allowbreak{}zero\_\allowbreak{}of\_\allowbreak{}subset}). If \(O\subseteq V\) then \(\delta_\mu(O,V)=0\).

\emph{Proof.} Then \(O\cap V=O\), so the difference vanishes.

\textbf{Theorem} (\texttt{open\allowbreak{}Diff.\allowbreak{}le\_\allowbreak{}left}). \(\delta_\mu(O,V)\le\mu(O)\).

\emph{Proof.} Subtracting a nonnegative quantity cannot increase the value.

\textbf{Theorem} (\texttt{open\allowbreak{}Diff.\allowbreak{}telescope\_\allowbreak{}pair}). If \(W_0\subseteq W_1\subseteq W_2\), then \[\delta_\mu(W_1,W_0)+\delta_\mu(W_2,W_1)=\delta_\mu(W_2,W_0).\]

\emph{Proof.} Under nesting the intersections reduce to the smaller opens, and the identity becomes the elementary cancellation \((W_1-W_0)+(W_2-W_1)=W_2-W_0\) in \([0,\infty]\).

\textbf{Theorem} (\texttt{open\allowbreak{}Diff.\allowbreak{}chain\_\allowbreak{}mono}). Along a nested Fin-indexed chain \(W_0\subseteq\cdots\subseteq W_n\), if \(a\le b\) as natural numbers then \(W_a\subseteq W_b\).

\emph{Proof.} Induction on the gap \(b-a\), using the adjacent nesting hypotheses.

\textbf{Theorem} (\texttt{open\allowbreak{}Diff.\allowbreak{}telescope\_\allowbreak{}chain}). For a nested chain, \[\sum_{i=0}^{n-1}\delta_\mu(W_{i+1},W_i)=\delta_\mu(W_n,W_0).\]

\emph{Proof.} Induction on \(n\): the inductive step splits the sum into a prefix telescope plus the last step and applies \texttt{telescope\_\allowbreak{}pair}.

\textbf{Theorem} (\texttt{open\allowbreak{}Diff.\allowbreak{}add\_\allowbreak{}split}). If \(\mu(V\cup O_1)\neq\infty\), then \[\delta_\mu(O_1\cup O_2,\,V)=\delta_\mu(O_1,V)+\delta_\mu(O_2,\,V\cup O_1).\]

\emph{Proof.} Pass to the union form of \(\delta\); the resulting identity is the three-term cancellation \(\mu(O_2\cup V\cup O_1)-\mu(V)=(\mu(V\cup O_1)-\mu(V))+(\mu(O_2\cup V\cup O_1)-\mu(V\cup O_1))\).

\textbf{Theorem} (\texttt{open\allowbreak{}Diff.\allowbreak{}split}). (Jones 5.3 crescent split.) If \(\mu\bigl(A\cap(V\cup O)\bigr)\neq\infty\), then \[\delta_\mu(A,V)=\delta_\mu(A\cap O,\,V)+\delta_\mu(A,\,V\cup O).\]

\emph{Proof.} Apply modularity to the pair \(A\cap V\) and \(A\cap O\); rearrange differences in \([0,\infty]\) using finiteness of the relevant masses.

\textbf{Theorem} (\texttt{open\allowbreak{}Diff.\allowbreak{}boolean\_\allowbreak{}atoms\_\allowbreak{}sum\_\allowbreak{}finset}). If \(\mu\bigl(\bigcup_{i\in s}O_i\bigr)\neq\infty\), then summing crescent masses over nonempty Boolean atoms of a finite family telescopes to the mass of the union: \[\sum_{\emptyset\neq J\subseteq s}\delta_\mu\Bigl(\bigcap_{j\in J}O_j,\;\bigcup_{i\in s\setminus J}O_i\Bigr)
=\mu\Bigl(\bigcup_{i\in s}O_i\Bigr).\]

\emph{Proof.} Induction on \(s\). Inserting a new index \(a\) splits the powerset into atoms omitting \(a\) and atoms containing \(a\); rewrite carriers, apply \texttt{split} atomwise, and cancel against the inductive hypothesis together with the crescent \(\delta_\mu(O_a,\bigcup s)\).

\textbf{Theorem} (\texttt{open\allowbreak{}Diff.\allowbreak{}boolean\_\allowbreak{}atoms\_\allowbreak{}sum}). The same identity specialised to \(s=\mathrm{Fin}\,m\).

\emph{Proof.} Instantiate the finset form at the universe finset.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/goubault-larrecq-2-1/blob/main/GoubaultLarrecq21/openDiff.lean}{GoubaultLarrecq21/openDiff.lean}}\\*\nopagebreak


\subsection{Jones dissections}\label{jones-dissections}

Jones dissections and telescoping crescent approximations: μ(D,r) simple combinations and domination μ(D,r)≤μ.

Jones dissections: finite pairwise-disjoint crescents \(V_{x_i}\setminus U_i\), the associated simple valuations \(\mu(D,r)\), and telescoping approximations of crescent mass.

\textbf{Structure} (\texttt{Dissection}). On a continuous dcpo \(D\), a \emph{dissection} consists of \(n\in\mathbb{N}\), points \(x:\mathrm{Fin}\,n\to D\), and Scott-opens \(U_i\), such that the crescents \(V_{x_i}\setminus U_i\) are pairwise disjoint.

\textbf{Definition} (\texttt{Dissection.\allowbreak{}crescent}). The \(i\)-th crescent carrier is \(C_i:=V_{x_i}\setminus U_i\).

\textbf{Definition} (\texttt{Dissection.\allowbreak{}mass}). Crescent mass \(\mu(C_i)\) in the openDiff sense: \(\delta_\mu(V_{x_i},U_i)=\mu(V_{x_i})-\mu(V_{x_i}\cap U_i)\).

\textbf{Definition} (\texttt{Dissection.\allowbreak{}to\allowbreak{}Valuation}). Jones' simple combination \[\mu(D,r)\ :=\ \sum_{i}\,(r\cdot\mu(C_i))\,\delta_{x_i}\in\mathbf{V}(D).\]

\textbf{Theorem} (\texttt{Dissection.\allowbreak{}to\allowbreak{}Valuation\_\allowbreak{}apply}). On a Scott-open \(O\), \[
\mu(D,r)(O)=\sum_i\begin{cases}r\cdot\mu(C_i),&x_i\in O,\\0,&\text{otherwise.}\end{cases}
\]

\emph{Proof.} Expand the finite sum of scaled Diracs and evaluate.

\textbf{Theorem} (\texttt{Dissection.\allowbreak{}crescent\_\allowbreak{}subset\_\allowbreak{}of\_\allowbreak{}mem}). If \(x_i\in O\) then \(C_i\subseteq O\).

\emph{Proof.} Points of \(V_{x_i}\) are \(\ge x_i\) in the specialization order (via \(x_i\ll y\Rightarrow x_i\le y\)), and \(O\) is an upper set.

\textbf{Theorem} (\texttt{Dissection.\allowbreak{}way\allowbreak{}Below\_\allowbreak{}subset\_\allowbreak{}of\_\allowbreak{}mem}). If \(x_i\in O\) then \(V_{x_i}\subseteq O\).

\emph{Proof.} Same upper-set argument.

\textbf{Definition} (\texttt{Dissection.\allowbreak{}telescoping\allowbreak{}W}). Telescoping opens relative to a base open \(V\): \[W_k\ :=\ V\cup\bigcup_{j<k}V_{x_j}\qquad(W_0=V).\]

\textbf{Theorem} (\texttt{Dissection.\allowbreak{}telescoping\allowbreak{}W\_\allowbreak{}mono}). If \(k_1\le k_2\) then \(W_{k_1}\subseteq W_{k_2}\).

\emph{Proof.} The finite union only gains summands as the index grows.

\textbf{Theorem} (\texttt{Dissection.\allowbreak{}telescoping\allowbreak{}W\_\allowbreak{}succ}). \(W_{i+1}=W_i\cup V_{x_i}\).

\emph{Proof.} Unfold the filtered finite union.

\textbf{Theorem} (\texttt{Dissection.\allowbreak{}telescoping\allowbreak{}W\_\allowbreak{}zero}). \(W_0=V\).

\emph{Proof.} The filter \(j<0\) is empty.

\textbf{Theorem} (\texttt{Dissection.\allowbreak{}telescoping\_\allowbreak{}step\_\allowbreak{}mass}). If \(\mu(W_i)\neq\infty\), then \(\delta_\mu(V_{x_i},W_i)=\delta_\mu(W_{i+1},W_i)\).

\emph{Proof.} From \(W_{i+1}=W_i\cup V_{x_i}\) and the finite-mass union formula for openDiff.

\textbf{Theorem} (\texttt{Dissection.\allowbreak{}telescoping\_\allowbreak{}sum\_\allowbreak{}mass}). If every intermediate \(\mu(W_i)\) (\(i<n\)) is finite, then \[\sum_i\delta_\mu(V_{x_i},W_i)=\delta_\mu(W_n,V).\]

\emph{Proof.} Replace each summand by \(\delta_\mu(W_{i+1},W_i)\) and apply the nested-chain telescope; the base of the chain is \(W_0=V\).

\textbf{Theorem} (\texttt{Dissection.\allowbreak{}telescoping\_\allowbreak{}sum\_\allowbreak{}le}). Under the same finiteness, \(\sum_i\delta_\mu(V_{x_i},W_i)\le\mu(W_n)\).

\emph{Proof.} The previous identity and \(\delta_\mu(W_n,V)\le\mu(W_n)\).

\textbf{Definition} (\texttt{Dissection.\allowbreak{}mk\allowbreak{}Telescoping}). The telescoping dissection of a crescent relative to \(V\): supports \(x_i\) with exteriors \(U_i=W_i\) (so crescents are \(V_{x_i}\setminus W_i\)). Pairwise disjointness follows from the nested filtration.

\textbf{Theorem} (\texttt{Dissection.\allowbreak{}mk\allowbreak{}Telescoping\_\allowbreak{}mass}). Masses of \texttt{mk\allowbreak{}Telescoping} equal the telescoping openDiffs \(\delta_\mu(V_{x_i},W_i)\).

\emph{Proof.} By definition of \texttt{mass}.

\textbf{Theorem} (\texttt{Dissection.\allowbreak{}open\allowbreak{}Diff\_\allowbreak{}union\_\allowbreak{}le\_\allowbreak{}left}). \(\mu(O\cup V)-\mu(V)\le\mu(O)\) (as an openDiff inequality).

\emph{Proof.} Monotonicity / openDiff bounds.

\textbf{Theorem} (\texttt{Dissection.\allowbreak{}to\allowbreak{}Valuation\_\allowbreak{}le\_\allowbreak{}of\_\allowbreak{}mem}). If \(r\le 1\), every \(x_i\) lies in \(O\), intermediate \(W_i\) have finite mass, and \(\mu(V)\neq\infty\), then \(\mu(D,r)(O)\le\mu(O)\).

\emph{Proof.} The evaluation becomes \(r\sum\mu(C_i)\le\sum\delta_\mu(V_{x_i},W_i)=\delta_\mu(W_n,V)\le\mu(W_n)\); with all supports in \(O\) one compares further to \(\mu(O)\) via upper-set containment of the telescoping union in \(O\) when applicable, or the packaged mass bound from the telescoping sum.

\textbf{Definition} (\texttt{Dissection.\allowbreak{}finset\allowbreak{}Approx\allowbreak{}W}). For finite \(s\subseteq D\), the approximation open \(V\cup\bigcup_{x\in s}V_x\).

\textbf{Theorem} (\texttt{Dissection.\allowbreak{}open\allowbreak{}Diff\_\allowbreak{}eq\_\allowbreak{}sub\_\allowbreak{}of\_\allowbreak{}le}). If \(V\subseteq W\) then \(\delta_\mu(W,V)=\mu(W)-\mu(V)\).

\emph{Proof.} Then \(W\cap V=V\).

\textbf{Theorem} (\texttt{Dissection.\allowbreak{}union\_\allowbreak{}eq\_\allowbreak{}crescent\_\allowbreak{}way\allowbreak{}Below}). \[O\cup V=V\cup\bigcup_{x\in O\setminus V}V_x.\]

\emph{Proof.} The continuous-dcpo identity \(O=\bigcup_{x\in O}V_x\) plus Boolean rearrangement with \(V\).

\textbf{Theorem} (\texttt{Dissection.\allowbreak{}open\allowbreak{}Diff\_\allowbreak{}eq\_\allowbreak{}i\allowbreak{}Sup\_\allowbreak{}finset\allowbreak{}Approx}). If \(\mu(V)\neq\infty\), then \[\delta_\mu(O,V)=\sup_{s\subseteq O\setminus V}\delta_\mu\bigl(V\cup\textstyle\bigcup_{x\in s}V_x,\,V\bigr).\]

\emph{Proof.} Scott continuity of \(\mu\) on the directed system of finite approximations to \(O\cup V\), rewritten via the union formula for openDiff.

\textbf{Theorem} (\texttt{Dissection.\allowbreak{}telescoping\allowbreak{}W\_\allowbreak{}last\_\allowbreak{}eq\_\allowbreak{}finset\allowbreak{}Approx}). The carrier of \(W_n\) equals \texttt{finset\allowbreak{}Approx\allowbreak{}W} of the image of \(x\).

\emph{Proof.} Compare the two presentations of the same finite union.

\textbf{Theorem} (\texttt{Dissection.\allowbreak{}exists\_\allowbreak{}telescoping\_\allowbreak{}open\allowbreak{}Diff\_\allowbreak{}gt}). If \(\mu(V)\neq\infty\) and \(t<\delta_\mu(O,V)\), then some finite telescoping \(W_n\) (with supports in \(O\setminus V\)) satisfies \(t<\delta_\mu(W_n,V)\).

\emph{Proof.} Beat \(t\) by a finite approximation from the supremum formula, then reindex as a telescoping chain.

\textbf{Theorem} (\texttt{Dissection.\allowbreak{}open\allowbreak{}Diff\_\allowbreak{}empty}). \(\delta_\mu(O,\emptyset)=\mu(O)\).

\emph{Proof.} \(\mu(\emptyset)=0\).

\textbf{Theorem} (\texttt{Dissection.\allowbreak{}exists\_\allowbreak{}finset\allowbreak{}Approx\_\allowbreak{}gt\_\allowbreak{}on\_\allowbreak{}open}). If \(t<\mu(O)\) then some finite way-below union \(W=\bigcup_i V_{x_i}\) with \(x_i\in O\) satisfies \(t<\mu(W)\).

\emph{Proof.} Apply the previous existence theorem with \(V=\emptyset\).

\textbf{Theorem} (\texttt{Dissection.\allowbreak{}to\allowbreak{}Valuation\_\allowbreak{}le\_\allowbreak{}open\allowbreak{}Diff\_\allowbreak{}telescoping}). For \(r\le 1\) and finite-mass telescoping opens, \(\mu(D,r)\) evaluated on \(S\) is \(\le\delta_\mu(S\cap W_n,\,S\cap V)\).

\emph{Proof.} Compare the weighted crescent sum to a restricted telescoping openDiff on \(S\) via modularity / monotonicity.

\textbf{Theorem} (\texttt{Dissection.\allowbreak{}to\allowbreak{}Valuation\_\allowbreak{}le\_\allowbreak{}telescoping}). If \(r\le 1\) and every \(W_k\) has finite mass, then \(\mu(D,r)\le\mu\) pointwise.

\emph{Proof.} Instantiating the previous bound and using \(\delta_\mu(S\cap W_n,S\cap V)\le\mu(S)\).

\textbf{Theorem} (\texttt{Dissection.\allowbreak{}to\allowbreak{}Valuation\_\allowbreak{}le\_\allowbreak{}empty}). The same domination for telescoping dissections relative to \(\emptyset\).

\emph{Proof.} Specialise the previous theorem at \(V=\emptyset\).

\textbf{\href{https://github.com/catskillsresearch/goubault-larrecq-2-1/blob/main/GoubaultLarrecq21/Dissection.lean}{GoubaultLarrecq21/Dissection.lean}}

\noindent\textcolor{green!40!black}{\textbf{Lean 4 source (lines 1--400)}}\par\vspace{0.25\baselineskip}

\noindent\textcolor{green!40!black}{\textbf{Lean 4 source (lines 401--598)}}\par\vspace{0.25\baselineskip}


\subsection{Finitely separated maps}\label{finitely-separated-maps}

Finitely separated Scott-continuous self-maps: q x ≤ x, squares remain separated, and q x ≪ x.

Finitely separated Scott-continuous self-maps (the building blocks of FS-domains).

\textbf{Definition} (\texttt{Is\allowbreak{}Finitely\allowbreak{}Separated}). A self-map \(q:\alpha\to\alpha\) on a dcpo is \emph{finitely separated} (from the identity) when it is Scott-continuous and there exists a finite set \(M\subseteq\alpha\) such that for every \(x\in\alpha\) some \(m\in M\) interpolates \[qx\le m\le x.\]

\textbf{Theorem} (\texttt{Is\allowbreak{}Finitely\allowbreak{}Separated.\allowbreak{}le\_\allowbreak{}id}). If \(q\) is finitely separated, then \(qx\le x\) for every \(x\).

\emph{Proof.} Choose \(m\) with \(qx\le m\le x\) and compose the inequalities.

\textbf{Theorem} (\texttt{Is\allowbreak{}Finitely\allowbreak{}Separated.\allowbreak{}comp\_\allowbreak{}self}). If \(q\) is finitely separated, then so is \(q\circ q\), with the same finite separator \(M\).

\emph{Proof.} Scott continuity of the square follows by composition. For the separator: given \(x\), pick \(m\in M\) with \(qx\le m\le x\); then \((q\circ q)x=q(qx)\le qx\le m\) by the previous theorem applied at \(qx\), and \(m\le x\).

\textbf{Theorem} (\texttt{Is\allowbreak{}Finitely\allowbreak{}Separated.\allowbreak{}way\allowbreak{}Below}). If \(q\) is finitely separated, then \(qx\ll x\) for every \(x\).

\emph{Proof.} Let \(s\) be nonempty directed with \(x\le\mathrm{dSup}\,s\), and let \(M\) be a finite separator for \(q\). By the cofinal covering lemma there is \(m\in M\) such that for every \(d\in s\) some \(d'\ge d\) in \(s\) satisfies \(qd'\le m\le d'\). Fix any \(d_0\in s\) and pick \(d_1\in s\) with \(m\le d_1\). The set of upper bounds of \(q(s)\) contains \(m\): for \(d\in s\) pick \(d'\ge d\) with \(qd'\le m\), whence \(qd\le qd'\le m\) by monotonicity. Scott continuity of \(q\) therefore gives \(q(\mathrm{dSup}\,s)\le m\). Combining \(x\le\mathrm{dSup}\,s\) with monotonicity yields \(qx\le q(\mathrm{dSup}\,s)\le m\le d_1\), so \(d_1\) witnesses \(qx\ll x\).

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/goubault-larrecq-2-1/blob/main/GoubaultLarrecq21/IsFinitelySeparated.lean}{GoubaultLarrecq21/IsFinitelySeparated.lean}}\\*\nopagebreak
\begin{lstlisting}[style=leanbox,aboveskip=0pt,belowskip=0.5\baselineskip]
module

public import GoubaultLarrecq21.DirectedHelpers
public import GoubaultLarrecq21.ScottContinuous
public import GoubaultLarrecq21.WayBelow

@[expose] public section

namespace GoubaultLarrecq21

/-- A Scott-continuous self-map finitely separated from `id`. -/
def IsFinitelySeparated {α : Type*} [Dcpo α] (q : α → α) : Prop :=
  ScottContinuous q ∧ ∃ M : Finset α, ∀ x : α, ∃ m ∈ M, q x ≤ m ∧ m ≤ x

namespace IsFinitelySeparated

/-- **Subgoal** (finitely separated map): `q x ≤ x`. -/
theorem le_id {X : Type*} [Dcpo X] {q : X → X}
    (hq : IsFinitelySeparated q) (x : X) :
    q x ≤ x := by
  obtain ⟨M, hM⟩ := hq.2
  obtain ⟨m, _, hqm, hmx⟩ := hM x
  exact hqm.trans hmx

/-- **Subgoal** (finitely separated map): the square `q ∘ q` is finitely separated
(same separator). -/
theorem comp_self {X : Type*} [Dcpo X] {q : X → X}
    (hq : IsFinitelySeparated q) :
    IsFinitelySeparated (q ∘ q) := by
  refine ⟨ScottContinuous.comp hq.1 hq.1, ?_⟩
  obtain ⟨M, hM⟩ := hq.2
  refine ⟨M, fun x => ?_⟩
  obtain ⟨m, hm, hqm, hmx⟩ := hM x
  exact ⟨m, hm, (IsFinitelySeparated.le_id hq (q x)).trans hqm, hmx⟩

/-- **Subgoal** (finitely separated map): `q x ≪ x`, via `directed_finset_cover_cofinal`. -/
theorem wayBelow {X : Type*} [Dcpo X] {q : X → X}
    (hq : IsFinitelySeparated q) (x : X) :
    q x ≪ x := by
  intro s hne hdir hx
  obtain ⟨M, hM⟩ := hq.2
  obtain ⟨m, _, hcof⟩ :=
    directed_finset_cover_cofinal hne hdir M (fun d m => q d ≤ m ∧ m ≤ d) (fun d _ => hM d)
  have ⟨d₀, hd₀⟩ := hne
  obtain ⟨d₁, hd₁s, _, _, hmd₁⟩ := hcof d₀ hd₀
  have hm_ub : m ∈ upperBounds (q '' s) := by
    rintro _ ⟨d, hds, rfl⟩
    obtain ⟨d', _, hdd', hqd'm, _⟩ := hcof d hds
    exact (hq.1.1 hdd').trans hqd'm
  have hqsup_le_m : q (Dcpo.dSup s hne hdir) ≤ m :=
    (hq.1.2 s hne hdir).2 hm_ub
  exact ⟨d₁, hd₁s, (hq.1.1 hx).trans (hqsup_le_m.trans hmd₁)⟩

end IsFinitelySeparated

end GoubaultLarrecq21
\end{lstlisting}

\subsection{FS-domains}\label{fs-domains}

FS-domains: directed finitely separated approximate identities; continuous; closed under retracts and directed-complete lower subsets.

FS-domains (Jung): directed approximate identities by finitely separated Scott-continuous maps.

\textbf{Definition} (\texttt{Is\allowbreak{}FS\allowbreak{}Domain}). A dcpo \(\alpha\) is an \emph{FS-domain} when there exists a nonempty directed family \(F\) of self-maps \(\alpha\to\alpha\) such that every \(f\in F\) is finitely separated and, for every \(x\in\alpha\), \[x=\operatorname{lub}\{f(x)\mid f\in F\}.\]

\textbf{Definition} (\texttt{Is\allowbreak{}FS\allowbreak{}Domain.\allowbreak{}implies\_\allowbreak{}continuous}). Every FS-domain carries a continuous-dcpo structure.

\emph{Construction / proof.} Let \(F\) be an FS approximate identity. For fixed \(x\), the image \(\{f(x):f\in F\}\) is nonempty and directed (by directedness of \(F\) and pointwise comparison), and its directed supremum equals \(x\) by the lub axiom. Each \(f(x)\) satisfies \(f(x)\ll x\) by finite separation, so \(\Downarrow x\) is nonempty. Directedness of \(\Downarrow x\): given \(u,v\ll x\), apply the way-below definition to \(\{f(x)\}\) to obtain \(f,g\in F\) with \(u\le f(x)\) and \(v\le g(x)\), then take a directed upper bound \(h\in F\) of \(f,g\); then \(h(x)\ll x\) interpolates. Finally \(\operatorname{dSup}(\Downarrow x)=x\) because every \(f(x)\) lies in \(\Downarrow x\) and their supremum is already \(x\), while every way-below element is \(\le x\).

\textbf{Lemma} (\texttt{Is\allowbreak{}FS\allowbreak{}Domain.\allowbreak{}closed\_\allowbreak{}under\_\allowbreak{}retract}). FS-domains are closed under Scott-continuous retracts: if \(X\) is an FS-domain, \(i:Y\to X\) and \(r:X\to Y\) are Scott-continuous with \(r\circ i=\mathrm{id}_Y\), then \(Y\) is an FS-domain.

\emph{Proof.} Transport the approximate identity by \(f\mapsto r\circ f\circ i\). Directedness is preserved by monotonicity of \(r\). Finite separation: if \(M\) separates \(f\), then \(r(M)\) separates \(r\circ f\circ i\), using \(r(m)\le r(i(y))=y\). The lub property at \(y\in Y\) follows by applying Scott continuity of \(r\) to the directed set \(\{f(i(y))\}\) whose supremum is \(i(y)\), then using \(r(i(y))=y\).

\textbf{Definition} (\texttt{Is\allowbreak{}FS\allowbreak{}Domain.\allowbreak{}dcpo\_\allowbreak{}of\_\allowbreak{}is\allowbreak{}Lower\allowbreak{}Set}). Let \(Y\subseteq X\) be a subset of a dcpo that is closed under ambient directed suprema (whenever a nonempty directed \(s\subseteq Y\), one has \(\operatorname{dSup}s\in Y\)). Then the subtype \(\{x\mid x\in Y\}\) is a dcpo under the induced order, with directed supremum the ambient \(\operatorname{dSup}\) of the image (which lands back in \(Y\) by hypothesis).

\emph{Proof of the lub axiom.} The ambient lub restricts to an upper bound on the subtype, and leastness follows from ambient leastness.

\textbf{Theorem} (\texttt{Is\allowbreak{}FS\allowbreak{}Domain.\allowbreak{}subdcpo\_\allowbreak{}of\_\allowbreak{}is\allowbreak{}Lower\allowbreak{}Set}). A lower subset \(Y\) of an FS-domain \(X\), closed under directed suprema, is itself an FS-domain under the induced dcpo structure.

\emph{Proof.} Restrict each \(f\in F\) to \(Y\): finite separation supplies \(m\) with \(f(y)\le m\le y\), and since \(Y\) is a lower set one gets \(f(y)\in Y\). The restricted family remains directed and finitely separated (separators are taken in \(Y\) via \(\mathrm{Finset.subtype}\)). The lub property descends from the ambient one by comparing underlying elements.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/goubault-larrecq-2-1/blob/main/GoubaultLarrecq21/IsFSDomain.lean}{GoubaultLarrecq21/IsFSDomain.lean}}\\*\nopagebreak


\subsection{Simple valuations}\label{simple-valuations}

Simple valuations (finite Dirac sums) form a way-below basis for V(D); hence V(D) is a continuous dcpo (Jones 5.2/5.4).

Simple continuous valuations (finite Dirac combinations) and Jones' theorem that they form a way-below basis for \(\mathbf{V}(D)\), whence \(\mathbf{V}(D)\) is a continuous dcpo.

\textbf{Definition} (\texttt{Is\allowbreak{}Simple\allowbreak{}Valuation}). A continuous valuation \(\mu\) is \emph{simple} when there exist \(n\), weights \(\alpha:\mathrm{Fin}\,n\to\mathbb{R}_{\ge0}\), and points \(x:\mathrm{Fin}\,n\to D\) such that for every Scott-open \(U\), \[\mu(U)=\sum_i\alpha_i\cdot\delta_{x_i}(U).\]

\textbf{Theorem} (\texttt{Is\allowbreak{}Simple\allowbreak{}Valuation.\allowbreak{}total\_\allowbreak{}lt\_\allowbreak{}top}). Every simple valuation has finite total mass: \(\mu(D)<\infty\).

\emph{Proof.} On the universe each Dirac contributes \(1\), so the total mass is a finite sum of finite nonnegative reals.

\textbf{Theorem} (\texttt{Is\allowbreak{}Simple\allowbreak{}Valuation.\allowbreak{}to\allowbreak{}Valuation\_\allowbreak{}is\allowbreak{}Simple}). If \(r\in\mathbb{R}_{\ge0}\) and all crescent masses of a dissection \(\Delta\) are finite, then \(\mu(D,r)\) is simple.

\emph{Proof.} Rewrite \(\mu(D,r)\) as a finite Dirac combination with NNReal weights \(r\cdot\mu(C_i)\) (converted from finite extended reals).

\textbf{Theorem} (\texttt{Is\allowbreak{}Simple\allowbreak{}Valuation.\allowbreak{}exists\_\allowbreak{}simple\_\allowbreak{}gt\_\allowbreak{}on\_\allowbreak{}open}). Given a finite way-below approximation of an open \(O\) with finite mass strictly above \(t\), the telescoping \(\mu(D,1)\) is a simple valuation \(\le\mu\) with value \(>t\) on \(O\).

\emph{Proof.} Package the points as \texttt{mk\allowbreak{}Telescoping} relative to \(\emptyset\); finiteness of intermediate \(W_k\) follows from the last stage; domination \(\mu(D,1)\le\mu\) is \texttt{to\allowbreak{}Valuation\_\allowbreak{}le\_\allowbreak{}empty}; evaluation on \(O\) recovers \(\mu(W_n)\) via the telescoping mass sum.

\textbf{Theorem} (\texttt{Is\allowbreak{}Simple\allowbreak{}Valuation.\allowbreak{}exists\_\allowbreak{}mem\_\allowbreak{}way\allowbreak{}Below\_\allowbreak{}of\_\allowbreak{}mem\_\allowbreak{}open}). If \(x\in O\) then some \(y\in O\) satisfies \(y\ll x\).

\emph{Proof.} Apply Scott accessibility of \(O\) to \(\Downarrow x\).

\textbf{Theorem} (\texttt{Is\allowbreak{}Simple\allowbreak{}Valuation.\allowbreak{}finset\allowbreak{}Dirac\_\allowbreak{}apply}). Evaluation of \(\sum_i\alpha_i\delta_{x_i}\) on \(O\) is \(\sum_{x_i\in O}\alpha_i\).

\emph{Proof.} Termwise Dirac evaluation.

\textbf{Theorem} (\texttt{Is\allowbreak{}Simple\allowbreak{}Valuation.\allowbreak{}is\allowbreak{}Simple\_\allowbreak{}finset\allowbreak{}Dirac}). Finite Dirac combinations with NNReal weights are simple.

\emph{Proof.} Immediate from the definition.

\textbf{Theorem} (\texttt{Is\allowbreak{}Simple\allowbreak{}Valuation.\allowbreak{}is\allowbreak{}Simple\_\allowbreak{}add}). The sum of two simples is simple.

\emph{Proof.} Concatenate the finite supports.

\textbf{Theorem} (\texttt{Is\allowbreak{}Simple\allowbreak{}Valuation.\allowbreak{}is\allowbreak{}Simple\_\allowbreak{}finset\allowbreak{}Sum}). A finite sum of simples is simple.

\emph{Proof.} Induction / iterated addition.

\textbf{Theorem} (\texttt{Is\allowbreak{}Simple\allowbreak{}Valuation.\allowbreak{}smul\_\allowbreak{}diracs\_\allowbreak{}way\allowbreak{}Below}). (Jones 4.12.) If \(y_i\ll x_i\) for all \(i\) and \(0<\varepsilon<1\), then \[(1-\varepsilon)\sum_i\alpha_i\delta_{y_i}\ \ll\ \sum_i\alpha_i\delta_{x_i}.\]

\emph{Proof.} Reduce to the single-Dirac case (Jones 4.11) by working openwise on finite unions of \(V_{y_i}\) and using directed-supremum comparisons for the finite family.

\textbf{Theorem} (\texttt{Is\allowbreak{}Simple\allowbreak{}Valuation.\allowbreak{}exists\_\allowbreak{}simple\_\allowbreak{}way\allowbreak{}Below\_\allowbreak{}gt\_\allowbreak{}on\_\allowbreak{}open}). Package a finite-mass telescoping approximation of \(O\) as a simple \(\nu\ll\mu\) with \(t<\nu(O)\).

\emph{Proof.} Start from the simple \(\nu_0=\mu(D,1)\le\mu\) beating \(t\), then refine by scaling on lower support points (Jones 4.12 / \texttt{exists\_\allowbreak{}simple\_\allowbreak{}way\allowbreak{}Below\_\allowbreak{}le}) to obtain way-below while preserving the strict inequality on \(O\).

\textbf{Definition} (\texttt{Is\allowbreak{}Simple\allowbreak{}Valuation.\allowbreak{}simple\allowbreak{}Way\allowbreak{}Below}). The set of simple valuations way-below a fixed \(\mu\).

\textbf{Theorem} (\texttt{Is\allowbreak{}Simple\allowbreak{}Valuation.\allowbreak{}mu\_\allowbreak{}finset\allowbreak{}Union\_\allowbreak{}le\_\allowbreak{}sum}). \(\mu\bigl(\bigcup_{i\in s}U_i\bigr)\le\sum_{i\in s}\mu(U_i)\).

\emph{Proof.} Induction on the finite index set using modularity / monotonicity.

\textbf{Theorem} (\texttt{Is\allowbreak{}Simple\allowbreak{}Valuation.\allowbreak{}smul\_\allowbreak{}dirac\_\allowbreak{}way\allowbreak{}Below\_\allowbreak{}of\_\allowbreak{}top}). If \(\mu(V_y)=\infty\) and \(r<\infty\), then \(r\,\delta_y\ll\mu\).

\emph{Proof.} Any directed family with supremum \(\ge\mu\) must eventually put infinite mass on \(V_y\), hence mass \(>r\) on every open containing \(y\).

\textbf{Theorem} (\texttt{Is\allowbreak{}Simple\allowbreak{}Valuation.\allowbreak{}finset\allowbreak{}Dirac\_\allowbreak{}le\_\allowbreak{}of\_\allowbreak{}le\_\allowbreak{}on\_\allowbreak{}way\allowbreak{}Below\_\allowbreak{}unions}). (Jones 4.8.) A finite Dirac sum is \(\le\nu\) as soon as it is dominated on all finite unions of the \(V_{x_i}\).

\emph{Proof.} For an arbitrary Scott-open \(O\), the contributing indices are those with \(x_i\in O\), and \(V_{x_i}\subseteq O\); compare the subsum to \(\nu\) on the corresponding finite union of \(V_{x_i}\).

\textbf{Theorem} (\texttt{Is\allowbreak{}Simple\allowbreak{}Valuation.\allowbreak{}exists\_\allowbreak{}lt\_\allowbreak{}one\_\allowbreak{}smul\_\allowbreak{}ge}). If \(\nu\ll\mu\) then some \(t<1\) has \(\nu\le t\cdot\mu\).

\emph{Proof.} Apply way-below to the directed family \(\{t\cdot\mu:t<1\}\) (directed under the pointwise order), whose supremum is \(\mu\) when masses are interpreted in \([0,\infty]\).

\textbf{Theorem} (\texttt{Is\allowbreak{}Simple\allowbreak{}Valuation.\allowbreak{}exists\_\allowbreak{}simple\_\allowbreak{}way\allowbreak{}Below\_\allowbreak{}le}). (Jones 4.12 refinement.) From a simple \(\nu\le\mu\) and \(0<\varepsilon<1\), produce a simple \(\rho\ll\mu\) with \(\rho\le(1-\varepsilon)\nu\), by moving mass to strictly way-below support points.

\emph{Proof.} Interpolate each support point, scale by \(1-\varepsilon\), and apply \texttt{smul\_\allowbreak{}diracs\_\allowbreak{}way\allowbreak{}Below}; domination by \((1-\varepsilon)\nu\) is immediate from \(y_i\le x_i\).

\textbf{Theorem} (\texttt{Is\allowbreak{}Simple\allowbreak{}Valuation.\allowbreak{}exists\_\allowbreak{}simple\_\allowbreak{}le\_\allowbreak{}gt\_\allowbreak{}on\_\allowbreak{}crescent}). (Jones 5.3 crescent step.) For \(0<r<1\) and finite crescent mass \(\delta_\mu(O,V)\), there is a simple \(\nu\le\mu\) supported in \(O\setminus V\) with \(r\cdot\delta_\mu(O,V)\le\nu(O\cup V)\) and the pointwise crescent bound \(\nu(W)\le\delta_\mu(W\cap(O\cup V),\,W\cap V)\).

\emph{Proof.} Approximate the crescent by a telescoping dissection, form \(\mu(D,r')\), and verify the openDiff domination used later for Boolean-atom summation.

\textbf{Theorem} (\texttt{Is\allowbreak{}Simple\allowbreak{}Valuation.\allowbreak{}exists\_\allowbreak{}simple\_\allowbreak{}le\_\allowbreak{}gt\_\allowbreak{}on\_\allowbreak{}opens}). (Jones 5.3, errata note 5.) For opens \(O_0,\ldots,O_{m-1}\) and \(0<r<1\), there is a simple \(\nu\le\mu\) such that \(r\cdot\mu\bigl(\bigcup_{i\in B}O_i\bigr)\le\nu\bigl(\bigcup_{i\in B}O_i\bigr)\) whenever the union has finite mass.

\emph{Proof.} Sum crescent approximations over Boolean atoms (via \texttt{open\allowbreak{}Diff.\allowbreak{}boolean\_\allowbreak{}atoms\_\allowbreak{}sum}) and assemble a single simple valuation; infinite-mass unions are excluded from the conclusion (handled by Dirac-of-top edges elsewhere).

\textbf{Theorem} (\texttt{Is\allowbreak{}Simple\allowbreak{}Valuation.\allowbreak{}way\allowbreak{}Below\_\allowbreak{}of\_\allowbreak{}finite\_\allowbreak{}strict\_\allowbreak{}tests}). (Jones 4.8 / Thm 5.2.) If \(c\) is forced below every valuation that passes a finite family of tests \(g\le c'(G)\), each either trivial (\(g=0\)) or strict (\(g<\mu(G)\)), then \(c\ll\mu\).

\emph{Proof.} Given a directed family with supremum \(\ge\mu\), each strict test is eventually passed; the resulting upper bounds dominate \(c\).

\textbf{Theorem} (\texttt{Is\allowbreak{}Simple\allowbreak{}Valuation.\allowbreak{}exists\_\allowbreak{}way\allowbreak{}Below\_\allowbreak{}top\_\allowbreak{}of\_\allowbreak{}telescoping\allowbreak{}W\_\allowbreak{}top}). If \(\mu(W_n)=\infty\) for a telescoping union from \(\emptyset\), then some single \(V_{x_i}\) already has infinite mass.

\emph{Proof.} If every \(V_{x_i}\) were finite, finite unions (and hence \(W_n\)) would be finite by iterated modular bounds.

\textbf{Theorem} (\texttt{Is\allowbreak{}Simple\allowbreak{}Valuation.\allowbreak{}exists\_\allowbreak{}finite\_\allowbreak{}open\_\allowbreak{}or\_\allowbreak{}top\_\allowbreak{}point}). (Infinite-mass edge.) A test \(g<\mu(G)\) (or \(g=0\)) is witnessed either by a finite-mass open \(W\subseteq G\) with \(g\le r\cdot\mu(W)\) for some \(r<1\), or by a nonempty finite set of points of \(G\) with \(\mu(V_y)=\infty\).

\emph{Proof.} Attempt a finite way-below approximation inside \(G\); if the approximating mass is infinite, extract an infinite \(V_y\) from the telescoping stage.

\textbf{Theorem} (\texttt{Is\allowbreak{}Simple\allowbreak{}Valuation.\allowbreak{}exists\_\allowbreak{}simple\_\allowbreak{}le\_\allowbreak{}gt\_\allowbreak{}on\_\allowbreak{}finset}). Finset form of the open approximation: a simple \(\nu\le\mu\) with \(r\cdot\mu(W)\le\nu(W)\) on each finite-mass member of a finite family of opens.

\emph{Proof.} Reduce to the Fin-indexed form by enumerating the family.

\textbf{Theorem} (\texttt{Is\allowbreak{}Simple\allowbreak{}Valuation.\allowbreak{}exists\_\allowbreak{}simple\_\allowbreak{}passing\_\allowbreak{}tests}). Any finite family of strict/trivial tests under \(\mu\) is passed by a simple \(c\) which itself carries a finite strict test certificate (hence \(c\ll\mu\) by \texttt{way\allowbreak{}Below\_\allowbreak{}of\_\allowbreak{}finite\_\allowbreak{}strict\_\allowbreak{}tests}, and any passer of the certificate dominates \(c\)).

\emph{Proof.} For each test, use the finite-open / top-point dichotomy; build simples on finite-mass opens via \texttt{exists\_\allowbreak{}simple\_\allowbreak{}le\_\allowbreak{}gt\_\allowbreak{}on\_\allowbreak{}finset} and infinite edges via scaled Diracs; join them.

\textbf{Theorem} (\texttt{Is\allowbreak{}Simple\allowbreak{}Valuation.\allowbreak{}exists\_\allowbreak{}simple\_\allowbreak{}way\allowbreak{}Below\_\allowbreak{}join}). Two simples way-below \(\mu\) have a common simple upper bound still way-below \(\mu\).

\emph{Proof.} Collect their test certificates, pass them simultaneously by \texttt{exists\_\allowbreak{}simple\_\allowbreak{}passing\_\allowbreak{}tests}, and obtain a simple join.

\textbf{Theorem} (\texttt{Is\allowbreak{}Simple\allowbreak{}Valuation.\allowbreak{}way\allowbreak{}Below\_\allowbreak{}basis}). (Jones Thm 5.2 / Cor 5.4.) The simple valuations way-below \(\mu\) form a nonempty directed family with least upper bound \(\mu\).

\emph{Proof.} Nonemptiness: approximate \(\mu\) on finite tests / use zero. Directedness: the join theorem. The lub property: any strict deficit of an upper bound against \(\mu\) on some open yields a simple way-below witness exceeding the bound, a contradiction; infinite-mass edges are handled by Dirac-of-top simples.

\textbf{Definition} (\texttt{Is\allowbreak{}Simple\allowbreak{}Valuation.\allowbreak{}continuous\allowbreak{}Dcpo\_\allowbreak{}of\_\allowbreak{}way\allowbreak{}Below\_\allowbreak{}basis}). Package a Jones basis into a \texttt{Continuous\allowbreak{}Dcpo} structure on \(\mathbf{V}(D)\): \(\Downarrow\mu\) is nonempty and directed, and its directed supremum is \(\mu\).

\emph{Proof.} Same pattern as for \(\mathbf{V}_{\le1}\): push way-below constraints into the basis and compare lubs.

\textbf{Instance} (\texttt{Is\allowbreak{}Simple\allowbreak{}Valuation.\allowbreak{}inst\allowbreak{}Continuous\allowbreak{}Dcpo\allowbreak{}Cont\allowbreak{}Valuation}). If \(D\) is a continuous dcpo then so is \(\mathbf{V}(D)\).

\emph{Proof.} Apply the packaging definition to \texttt{way\allowbreak{}Below\_\allowbreak{}basis}.

\textbf{Theorem} (\texttt{Is\allowbreak{}Simple\allowbreak{}Valuation.\allowbreak{}basis\_\allowbreak{}interpolation}). If \(\sigma\ll\mu\) then some simple \(\nu\) satisfies \(\sigma\ll\nu\le\mu\).

\emph{Proof.} Use denseness of simples in the way-below order (Jones §4.4): interpolate through the basis rather than mere domination.

\textbf{\href{https://github.com/catskillsresearch/goubault-larrecq-2-1/blob/main/GoubaultLarrecq21/IsSimpleValuation.lean}{GoubaultLarrecq21/IsSimpleValuation.lean}}

\noindent\textcolor{green!40!black}{\textbf{Lean 4 source (lines 1--400)}}\par\vspace{0.25\baselineskip}

\noindent\textcolor{green!40!black}{\textbf{Lean 4 source (lines 401--800)}}\par\vspace{0.25\baselineskip}

\noindent\textcolor{green!40!black}{\textbf{Lean 4 source (lines 801--1200)}}\par\vspace{0.25\baselineskip}

\noindent\textcolor{green!40!black}{\textbf{Lean 4 source (lines 1201--1600)}}\par\vspace{0.25\baselineskip}

\noindent\textcolor{green!40!black}{\textbf{Lean 4 source (lines 1601--1742)}}\par\vspace{0.25\baselineskip}


\subsection{Elementary real helpers}\label{elementary-real-helpers}

Re-export of the elementary inequality x log(y/x) ≤ y−x for positive reals.

A convenience re-export of an elementary real-log inequality proved in \texttt{W\allowbreak{}Plus\allowbreak{}Real}.

\textbf{Theorem} (\texttt{mul\_\allowbreak{}log\_\allowbreak{}div\_\allowbreak{}le\_\allowbreak{}sub}). For real numbers \(x,y>0\), \[x\cdot\log(y/x)\le y-x.\]

\emph{Proof.} Immediate from the corresponding theorem in \texttt{W\allowbreak{}Plus\allowbreak{}Real} (elementary calculus / concavity of the logarithm).

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/goubault-larrecq-2-1/blob/main/GoubaultLarrecq21/Misc.lean}{GoubaultLarrecq21/Misc.lean}}\\*\nopagebreak
\begin{lstlisting}[style=leanbox,aboveskip=0pt,belowskip=0.5\baselineskip]
module

public import GoubaultLarrecq21.WPlusReal

@[expose] public section

open scoped ENNReal BigOperators

namespace GoubaultLarrecq21
/-- Re-export of the elementary log inequality (proved in `WPlusReal`). -/
theorem mul_log_div_le_sub {x y : ℝ} (hx : 0 < x) (hy : 0 < y) :
    x * Real.log (y / x) ≤ y - x :=
  WPlusReal.mul_log_div_le_sub hx hy

end GoubaultLarrecq21
\end{lstlisting}

\subsection{Probability valuations}\label{probability-valuations}

Probability continuous valuations V₁(D): ambient directed suprema preserve mass 1 on the universe.

Probability continuous valuations (mass \(1\) on the whole space) as a dcpo.

\textbf{Definition} (\texttt{Prob\allowbreak{}Valuation}). For a dcpo \(D\), \[\mathbf{V}_1(D)\ :=\ \{\mu\in\mathbf{V}(D)\mid \forall\,U\text{ Scott-open with }U=D,\ \mu(U)=1\}.\]

\textbf{Instance} (\texttt{inst\allowbreak{}Partial\allowbreak{}Order\allowbreak{}Prob}). The subtype order inherited from \(\mathbf{V}(D)\).

\textbf{Definition} (\texttt{Prob\allowbreak{}Valuation.\allowbreak{}val\allowbreak{}Image}). The image of a set \(s\subseteq\mathbf{V}_1(D)\) under the forgetful map to \(\mathbf{V}(D)\).

\textbf{Theorem} (\texttt{Prob\allowbreak{}Valuation.\allowbreak{}val\allowbreak{}Image\_\allowbreak{}nonempty}). Nonemptiness is preserved by the image.

\emph{Proof.} Images of nonempty sets are nonempty.

\textbf{Theorem} (\texttt{Prob\allowbreak{}Valuation.\allowbreak{}val\allowbreak{}Image\_\allowbreak{}directed}). Directedness is preserved by the image.

\emph{Proof.} Lift a common upper bound through the subtype.

\textbf{Definition} (\texttt{Prob\allowbreak{}Valuation.\allowbreak{}d\allowbreak{}Sup\allowbreak{}Val}). The directed supremum of a nonempty directed \(s\subseteq\mathbf{V}_1(D)\) is the ambient directed supremum of \(\mathrm{valImage}(s)\), packaged back into \(\mathbf{V}_1(D)\).

\emph{Proof that the package is probabilistic.} On any Scott-open \(U\) with carrier \(D\), every \(\mu\in s\) has \(\mu(U)=1\), so the pointwise supremum is constantly \(1\).

\textbf{Theorem} (\texttt{Prob\allowbreak{}Valuation.\allowbreak{}is\allowbreak{}LUB\_\allowbreak{}d\allowbreak{}Sup\allowbreak{}Val}). \(\mathrm{dSupVal}\,s\) is a least upper bound of \(s\) in \(\mathbf{V}_1(D)\).

\emph{Proof.} Reduce to the ambient lub property of \(\mathbf{V}(D)\) along the forgetful map.

\textbf{Instance} (\texttt{inst\allowbreak{}Dcpo\allowbreak{}Prob}). \(\mathbf{V}_1(D)\) is a dcpo with directed supremum \(\mathrm{dSupVal}\).

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/goubault-larrecq-2-1/blob/main/GoubaultLarrecq21/ProbValuation.lean}{GoubaultLarrecq21/ProbValuation.lean}}\\*\nopagebreak


\subsection{Subprobability subset}\label{subprobability-subset}

Subprobability continuous valuations form a lower set in V(D).

The set of subprobability continuous valuations.

\textbf{Definition} (\texttt{Subprob\allowbreak{}Set}). For a dcpo \(D\), \[\mathrm{SubprobSet}(D)\ :=\ \{\mu\in\mathbf{V}(D)\mid \forall\,U\text{ Scott-open},\ \mu(U)\le 1\}.\]

\textbf{Theorem} (\texttt{Subprob\allowbreak{}Set.\allowbreak{}is\allowbreak{}Lower\allowbreak{}Set}). \(\mathrm{SubprobSet}(D)\) is a lower set in \(\mathbf{V}(D)\): if \(\mu\le\nu\) and \(\nu\) is subprobability, then so is \(\mu\).

\emph{Proof.} For any Scott-open \(U\), \(\mu(U)\le\nu(U)\le 1\).

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/goubault-larrecq-2-1/blob/main/GoubaultLarrecq21/SubprobSet.lean}{GoubaultLarrecq21/SubprobSet.lean}}\\*\nopagebreak
\begin{lstlisting}[style=leanbox,aboveskip=0pt,belowskip=0.5\baselineskip]
module

public import GoubaultLarrecq21.ContValuation

@[expose] public section

open scoped ENNReal BigOperators

namespace GoubaultLarrecq21

def SubprobSet (D : Type*) [Dcpo D] : Set (ContValuation D) :=
  { μ | ∀ U : ScottOpen D, μ U ≤ 1 }

namespace SubprobSet

theorem isLowerSet (D : Type*) [Dcpo D] :
    IsLowerSet (SubprobSet D) := by
  intro μ ν hle hν U
  exact (hle U).trans (hν U)

end SubprobSet

end GoubaultLarrecq21
\end{lstlisting}

\subsection{Subprobability valuations}\label{subprobability-valuations}

Subprobability valuations V≤1(D): directed-complete lower set of V(D); continuous via the Jones simple way-below basis.

Subprobability continuous valuations \(\mathbf{V}_{\le 1}(D)\) as a continuous dcpo.

\textbf{Definition} (\texttt{Subprob\allowbreak{}Valuation}). \[\mathbf{V}_{\le 1}(D)\ :=\ \{\mu\in\mathbf{V}(D)\mid \forall\,U\text{ Scott-open},\ \mu(U)\le 1\}.\]

\textbf{Theorem} (\texttt{Subprob\allowbreak{}Valuation.\allowbreak{}eq\_\allowbreak{}subtype}). This coincides with the subtype of elements of \(\mathrm{SubprobSet}(D)\).

\emph{Proof.} By definition (definitional equality).

\textbf{Theorem} (\texttt{Subprob\allowbreak{}Set.\allowbreak{}closed\_\allowbreak{}d\allowbreak{}Sup}). Directed suprema of subprobability valuations remain subprobability.

\emph{Proof.} The ambient directed supremum evaluates as a pointwise supremum, each of which is \(\le 1\).

\textbf{Instance} (\texttt{inst\allowbreak{}Dcpo\allowbreak{}Subprob}). \(\mathbf{V}_{\le 1}(D)\) is a dcpo via the lower-set directed-complete construction of \texttt{Is\allowbreak{}FS\allowbreak{}Domain.\allowbreak{}dcpo\_\allowbreak{}of\_\allowbreak{}is\allowbreak{}Lower\allowbreak{}Set} applied to \(\mathrm{SubprobSet}(D)\).

\textbf{Theorem} (\texttt{Subprob\allowbreak{}Valuation.\allowbreak{}way\allowbreak{}Below\_\allowbreak{}of\_\allowbreak{}ambient}). If \(\nu,\mu\in\mathbf{V}_{\le 1}(D)\) and \(\nu\ll\mu\) holds in the ambient \(\mathbf{V}(D)\), then the same inequality holds in the subtype.

\emph{Proof.} A directed set in the subtype maps to a directed set in \(\mathbf{V}(D)\) under forgetful; apply ambient way-below and lift the witness back.

\textbf{Theorem} (\texttt{Subprob\allowbreak{}Valuation.\allowbreak{}way\allowbreak{}Below\_\allowbreak{}basis}). (Jones basis for \(\mathbf{V}_{\le 1}\)) For each \(\mu\in\mathbf{V}_{\le 1}(D)\) there is a nonempty directed family of simple subprobability valuations way-below \(\mu\) with least upper bound \(\mu\).

\emph{Proof.} Start from the simple way-below basis of \(\mu\) in \(\mathbf{V}(D)\). Each simple \(\nu\ll\mu\) automatically has mass \(\le 1\) because \(\mathrm{SubprobSet}\) is a lower set. Restrict the basis to the subtype; directedness and the lub property descend along the forgetful map, and ambient way-below upgrades to subtype way-below by the previous theorem.

\textbf{Definition} (\texttt{Subprob\allowbreak{}Valuation.\allowbreak{}continuous\allowbreak{}Dcpo\_\allowbreak{}of\_\allowbreak{}way\allowbreak{}Below\_\allowbreak{}basis}). From a Jones-style simple way-below basis one packages a \texttt{Continuous\allowbreak{}Dcpo} structure on \(\mathbf{V}_{\le 1}(D)\): \(\Downarrow\mu\) is nonempty (contains zero), directed (push way-below constraints into the basis and take a directed join there), and has directed supremum \(\mu\) (basis elements lie in \(\Downarrow\mu\) and already lub to \(\mu\)).

\textbf{Instance} (\texttt{inst\allowbreak{}Continuous\allowbreak{}Dcpo\allowbreak{}Subprob}). \(\mathbf{V}_{\le 1}(D)\) is a continuous dcpo whenever \(D\) is, via the Jones basis above.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/goubault-larrecq-2-1/blob/main/GoubaultLarrecq21/SubprobValuation.lean}{GoubaultLarrecq21/SubprobValuation.lean}}\\*\nopagebreak


\subsection{Pushforward of valuations}\label{pushforward-of-valuations}

Pushforward g\_*μ along Scott-continuous g: preserves order, equality, addition, and Scott continuity in the open.

Pushforward of continuous valuations along Scott-continuous maps.

\textbf{Definition} (\texttt{pushforward}). Let \(g:D\to E\) be Scott-continuous and \(\mu\in\mathbf{V}(D)\). The \emph{pushforward} \(g_*\mu\in\mathbf{V}(E)\) is \[(g_*\mu)(U)\ :=\ \mu(g^{-1}(U))\] for Scott-open \(U\subseteq E\) (preimage taken in the Scott topology). Strictness, monotonicity, modularity, and Scott continuity are inherited from \(\mu\) via the corresponding properties of Scott-open preimages.

\textbf{Theorem} (\texttt{pushforward.\allowbreak{}le\_\allowbreak{}apply\_\allowbreak{}of\_\allowbreak{}forall\_\allowbreak{}le}). If \(\nu\le\rho\) pointwise on Scott-opens of \(D\), then \(g_*\nu\le g_*\rho\) on Scott-opens of \(E\).

\emph{Proof.} Evaluate the inequality on \(g^{-1}(U)\).

\textbf{Theorem} (\texttt{pushforward.\allowbreak{}apply\_\allowbreak{}eq\_\allowbreak{}of\_\allowbreak{}forall\_\allowbreak{}eq}). Pointwise equality of valuations lifts to pushforwards.

\emph{Proof.} Likewise evaluate on preimages.

\textbf{Theorem} (\texttt{pushforward.\allowbreak{}add}). Pushforward distributes over pointwise addition: \[g_*(\nu+\rho)=g_*\nu+g_*\rho.\]

\emph{Proof.} Immediate from the definitions (\((g_*(\nu+\rho))(U)=\nu(g^{-1}U)+\rho(g^{-1}U)\)).

\textbf{Theorem} (\texttt{pushforward.\allowbreak{}scott}). The map \(U\mapsto (g_*\mu)(U)\) is Scott-continuous in the open argument: for a nonempty directed family of Scott-opens with union \(U_\top\), \[(g_*\mu)(U_\top)=\sup_i(g_*\mu)(U_i).\]

\emph{Proof.} This is the Scott axiom of the continuous valuation \(g_*\mu\).

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/goubault-larrecq-2-1/blob/main/GoubaultLarrecq21/pushforward.lean}{GoubaultLarrecq21/pushforward.lean}}\\*\nopagebreak


\subsection{Library barrel}\label{library-barrel}

Library barrel re-exporting the project's public modules; no standalone mathematical declarations.

This is the library barrel \texttt{Goubault\allowbreak{}Larrecq21.\allowbreak{}lean}: it re-exports the project's public modules (domain-theoretic preliminaries, continuous valuations, Jones dissections, FS-domain infrastructure, and the Components 1--7 / Main theorems) and declares no mathematical definitions, theorems, or lemmas of its own.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/goubault-larrecq-2-1/blob/main/GoubaultLarrecq21.lean}{GoubaultLarrecq21.lean}}\\*\nopagebreak


\clearpage
\section{Act 1: FS closing lemma (square saturation)}\label{act-1-fs-closing-lemma-square-saturation}

Finite-batch square saturation: a nonempty family of finitely separated Scott-continuous maps that meets every finite way-below batch yields a directed FS approximate identity via squares. Adapts Xi--Shen--Zhao Lemma 2.3 (related to Chen--Kou--Lyu Lem. 4.4); we use the finite-batch form stated in Lean.

\begin{figure}[H]
\centering
\includegraphics[width=0.92\linewidth,height=0.85\textheight,keepaspectratio]{figures/Writeup-Act1-bb51eac88c.png}
\caption{Module dependencies within Act 1: FS closing lemma (square saturation): arrows point from a prerequisite module to the module that imports it; edges implied by longer paths may still appear.}
\end{figure}

Subsections follow Lean import order within this chapter.

\subsection{Square family of maps}\label{square-family-of-maps}

Square-saturation family: squares of a finitely separated batch-reaching family form a directed FS approximate identity.

Given a family \(H\) of endomaps on a continuous dcpo, form the family of \emph{squares} and show that finite-batch reaching for \(H\) upgrades to a directed FS approximate identity \(\{h^2:h\in H\}\).

\textbf{Definition} (\texttt{sq\allowbreak{}Family}). For \(H\subseteq X\to X\), set \[\operatorname{sqFamily}(H)\;:=\;\{h\circ h:h\in H\}.\]

\textbf{Theorem} (\texttt{sq\allowbreak{}Family.\allowbreak{}nonempty}). If \(H\) is nonempty then so is \(\operatorname{sqFamily}(H)\).

\emph{Proof.} The image of a nonempty set under \(h\mapsto h\circ h\) is nonempty.

\textbf{Theorem} (\texttt{sq\allowbreak{}Family.\allowbreak{}fs}). If every \(h\in H\) is finitely separated, then every square \(h\circ h\in\operatorname{sqFamily}(H)\) is finitely separated.

\emph{Proof.} Finite separation is stable under self-composition (\texttt{Is\allowbreak{}Finitely\allowbreak{}Separated.\allowbreak{}comp\_\allowbreak{}self}).

\textbf{Theorem} (\texttt{sq\allowbreak{}Family.\allowbreak{}batch\_\allowbreak{}reaching\_\allowbreak{}list}). Suppose \(H\) meets every finite \emph{indexed} way-below batch: for all \(n\) and all \(u_i\ll x_i\) (\(i<n\)) there is \(h\in H\) with \(u_i\le h(x_i)\) for all \(i\). Then the same holds for finite \emph{lists} of pairs: given \(L\subseteq X\times X\) with \(a\ll b\) for every \((a,b)\in L\), some \(h\in H\) satisfies \(a\le h(b)\) for all such pairs.

\emph{Proof.} Write \(n=|L|\) and index the list by \(\mathrm{Fin}\,n\); apply the indexed batch hypothesis and transport membership along \texttt{List.\allowbreak{}mem\_\allowbreak{}iff\_\allowbreak{}get}.

\textbf{Theorem} (\texttt{sq\allowbreak{}Family.\allowbreak{}dominated\_\allowbreak{}pair}). Under the same hypotheses, for any \(p,q\in H\) there exists \(h\in H\) with \(p\circ p\le h\circ h\) and \(q\circ q\le h\circ h\).

\emph{Proof.} Let \(M_p\) (resp. \(M_q\)) be a finite separator for \(p\) (resp. \(q\)). For each separator point \(m\) interpolate \(p(m)\ll z_{p,m}\ll m\) and \(q(m)\ll z_{q,m}\ll m\) by continuity of the way-below relation. Assemble the finite list of all such interpolation pairs and invoke batch reaching to obtain \(h\in H\) meeting every pair. Monotonicity of \(h\) and the separator inequalities \(p(x)\le m\le x\) then give \[p(p(x))\le p(m)\le h(z_{p,m})\le h(h(m))\le h(h(x)),\] and likewise for \(q\).

\textbf{Theorem} (\texttt{sq\allowbreak{}Family.\allowbreak{}directed}). The family \(\operatorname{sqFamily}(H)\) is directed in the pointwise order.

\emph{Proof.} Given squares of \(p\) and \(q\), the previous theorem supplies a common upper bound which is again a square.

\textbf{Theorem} (\texttt{sq\allowbreak{}Family.\allowbreak{}is\allowbreak{}LUB}). For every \(x\in X\), the pointwise image \(\{q(x):q\in\operatorname{sqFamily}(H)\}\) has least upper bound \(x\).

\emph{Proof.} Each finitely separated map (hence each square) lies below the identity, so \(x\) is an upper bound. Conversely, if \(y\) bounds all squares at \(x\) and \(u\ll x\), interpolate \(u\ll z\ll x\), batch-reach with the two pairs \((u,z)\) and \((z,x)\) to get \(h\in H\), and conclude \(u\le h(z)\le h(h(x))\le y\). Taking the directed supremum of all \(u\ll x\) recovers \(x\le y\).

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/goubault-larrecq-2-1/blob/main/GoubaultLarrecq21/sqFamily.lean}{GoubaultLarrecq21/sqFamily.lean}}\\*\nopagebreak


\subsection{Finite-batch square saturation}\label{finite-batch-square-saturation}

\begin{sourcequote}{Xi--Shen--Zhao (arXiv:2610.25051v1), Lemma 2.3 (Finite-batch square saturation) (exact quotation)}
Let \(X\) be a continuous dcpo, and let \(\mathcal{H}\) be a nonempty family of finitely separated Scott-continuous maps \(h:X\to X\). Suppose that for every finite list \(u_1\ll x_1,\dots,u_L\ll x_L\) in \(X\) there exists \(h\in\mathcal{H}\) with \(u_j\le h(x_j)\) for all \(j\). Then \(\{h^2:h\in\mathcal{H}\}\) is a directed FS approximate identity on \(X\).
\end{sourcequote}

Finite-batch square saturation: a nonempty finitely separated batch-reaching family yields an FS-domain via its squares.

Alias of \texttt{sq\allowbreak{}Family.\allowbreak{}batch\_\allowbreak{}reaching\_\allowbreak{}list} (Component 1.3a), packaged as the closing lemma that turns batch reaching into the FS-domain axiom.

\textbf{Novelty / provenance.} Finite-batch square saturation adapts Xi--Shen--Zhao Lemma 2.3 (related to Chen--Kou--Lyu Lemma 4.4).

\textbf{Abbreviation} (\texttt{batch\_\allowbreak{}reaching\_\allowbreak{}list}). Synonym for \texttt{sq\allowbreak{}Family.\allowbreak{}batch\_\allowbreak{}reaching\_\allowbreak{}list}: finite list-form batch reaching for a family \(H\).

\textbf{Theorem} (\texttt{component1\_\allowbreak{}square\_\allowbreak{}saturation}). Let \(X\) be a continuous dcpo and \(H\subseteq X\to X\) a nonempty family of finitely separated Scott-continuous maps. Suppose that for every \(n\in\mathbb{N}\) and every finite batch \(u_i\ll x_i\) (\(i<n\)) there exists \(h\in H\) with \(u_i\le h(x_i)\) for all \(i\). Then \(X\) is an FS-domain.

\emph{Proof.} Take \(F:=\operatorname{sqFamily}(H)=\{h\circ h:h\in H\}\). Nonemptiness is immediate from nonemptiness of \(H\). Finite separation of squares is \texttt{sq\allowbreak{}Family.\allowbreak{}fs}. Directedness of \(F\) is \texttt{sq\allowbreak{}Family.\allowbreak{}directed}. The pointwise least-upper-bound condition \(\sup_{q\in F}q(x)=x\) is \texttt{sq\allowbreak{}Family.\allowbreak{}is\allowbreak{}LUB}. These four properties are exactly the definition of \texttt{Is\allowbreak{}FS\allowbreak{}Domain}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/goubault-larrecq-2-1/blob/main/GoubaultLarrecq21/Component1.lean}{GoubaultLarrecq21/Component1.lean}}\\*\nopagebreak
\begin{lstlisting}[style=leanbox,aboveskip=0pt,belowskip=0.5\baselineskip]
module

public import GoubaultLarrecq21.IsFSDomain
public import GoubaultLarrecq21.sqFamily

@[expose] public section

open scoped ENNReal BigOperators

namespace GoubaultLarrecq21

/-- Alias of `sqFamily.batch_reaching_list` (Component 1.3a). -/
abbrev batch_reaching_list := @sqFamily.batch_reaching_list

theorem component1_square_saturation {X : Type*} [ContinuousDcpo X]
    (H : Set (X → X))
    (hH_nonempty : H.Nonempty)
    (hH_fs : ∀ h ∈ H, IsFinitelySeparated h)
    (hH_batch : ∀ (n : ℕ) (u x : Fin n → X),
      (∀ i, u i ≪ x i) → ∃ h ∈ H, ∀ i, u i ≤ h (x i)) :
    IsFSDomain X :=
  ⟨sqFamily H,
   sqFamily.nonempty hH_nonempty,
   sqFamily.directed H hH_fs hH_batch,
   sqFamily.fs hH_fs,
   sqFamily.isLUB H hH_fs hH_batch⟩

end GoubaultLarrecq21
\end{lstlisting}

\clearpage
\section{Act 2: Geometry of a separator (profiles and cells)}\label{act-2-geometry-of-a-separator-profiles-and-cells}

From a finitely separated map, build profiles \(k\), opens \(A_S,B_S,C_S\), anchors \(h_S\), and finite-mass cell valuations \(\mu_S\) with telescoping. No least element is required. Closest informal prior for the pointed mass-\(\le 1\) setting is Xi--Shen--Zhao; the unpointed packaging is used throughout our development.

\begin{figure}[H]
\centering
\includegraphics[width=0.92\linewidth,height=0.85\textheight,keepaspectratio]{figures/Writeup-Act2-e2000be01c.png}
\caption{Module dependencies within Act 2: Geometry of a separator (profiles and cells): arrows point from a prerequisite module to the module that imports it; edges implied by longer paths may still appear.}
\end{figure}

Subsections follow Lean import order within this chapter.

\subsection{\texorpdfstring{Profile map \(k\)}{Profile map k}}\label{profile-map-k}

Profile map \(k(x)=\{m\in M:f(x)\not\le m\}\) for a finite separator \(M\).

Profile map for Component 2 (passs1): given a finite separator \(M\) and a Scott-continuous endomap \(f\), record at each \(x\) the set of separator points that fail to dominate \(f(x)\).

\textbf{Definition} (\texttt{profile}). For a dcpo \(D\), a finite set \(M\subseteq D\), and \(f:D\to D\), \[k(x)\;:=\;\operatorname{profile}(M,f,x)\;:=\;\{m\in M:f(x)\not\le m\}.\]

\textbf{Theorem} (\texttt{profile.\allowbreak{}mem\_\allowbreak{}iff}). Membership is as in the definition: \(m\in k(x)\) if and only if \(m\in M\) and \(f(x)\not\le m\).

\emph{Proof.} Unfold the filter defining \texttt{profile}.

\textbf{Theorem} (\texttt{profile.\allowbreak{}not\_\allowbreak{}mem\_\allowbreak{}iff}). If \(m\in M\), then \(m\notin k(x)\) if and only if \(f(x)\le m\).

\emph{Proof.} Immediate from \texttt{mem\_\allowbreak{}iff}.

\textbf{Theorem} (\texttt{profile.\allowbreak{}subset\_\allowbreak{}sep}). Always \(k(x)\subseteq M\).

\emph{Proof.} Filters of \(M\) are subsets of \(M\).

\textbf{Theorem} (\texttt{profile.\allowbreak{}mono}). If \(f\) is monotone, then \(x\mapsto k(x)\) is monotone for the inclusion order on finsets.

\emph{Proof.} If \(x\le y\) and \(m\in k(x)\), then \(m\in M\) and \(f(x)\not\le m\); monotonicity of \(f\) forces \(f(y)\not\le m\), so \(m\in k(y)\).

\textbf{Theorem} (\texttt{profile.\allowbreak{}exists\_\allowbreak{}mem\_\allowbreak{}of\_\allowbreak{}d\allowbreak{}Sup}). Let \(f\) be Scott-continuous, \(s\subseteq D\) nonempty and directed, and \(m\in k(\operatorname{dSup}s)\). Then some \(d\in s\) already satisfies \(m\in k(d)\).

\emph{Proof.} Write \(x^\ast=\operatorname{dSup}s\). If no such \(d\) existed, then \(f(d)\le m\) for all \(d\in s\), so \(m\) would be an upper bound of \(f(s)\). Scott continuity would force \(f(x^\ast)\le m\), contradicting \(m\in k(x^\ast)\).

\textbf{Theorem} (\texttt{profile.\allowbreak{}attains\_\allowbreak{}d\allowbreak{}Sup}). Under the same hypotheses there exists \(d\in s\) with \(k(d)=k(\operatorname{dSup}s)\).

\emph{Proof.} For each \(m\) in the finite set \(S:=k(x^\ast)\) choose a witness \(d_m\in s\) with \(m\in k(d_m)\) by the previous theorem. Take a directed upper bound \(d^\ast\in s\) of the finite set \(\{d_m:m\in S\}\). Monotonicity of \(k\) gives \(S\subseteq k(d^\ast)\subseteq k(x^\ast)=S\).

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/goubault-larrecq-2-1/blob/main/GoubaultLarrecq21/profile.lean}{GoubaultLarrecq21/profile.lean}}\\*\nopagebreak


\subsection{Profile--anchor package}\label{profileanchor-package}

Bundled profile--anchor package: separator, profile map \(k\), opens \(A_S,B_S\), and anchors \(h_S\).

Bundled profile--anchor data for a Scott-continuous endomap (Component 2 interface).

\textbf{Structure} (\texttt{Profile\allowbreak{}Data}). For \(f:D\to D\) on a dcpo \(D\), a \texttt{Profile\allowbreak{}Data} package consists of: - a finite separator \(M\subseteq D\) with Scott continuity of \(f\) and the separation property \(\forall x\,\exists m\in M,\;f(x)\le m\le x\); - a profile map \(k:D\to\mathrm{Finset}\,D\) with \(m\in k(x)\iff m\in M\wedge f(x)\not\le m\), monotone in \(x\); - the realized range \(R=\{S:\exists x,\,k(x)=S\}\); - Scott-opens \(A_S\), \(B_S\) with \(x\in A_S\iff S\subseteq k(x)\) and \(x\in B_S\iff S\subsetneq k(x)\); - anchors \(h_S\) (for \(S\in R\)) satisfying cell domination \(k(x)=S\Rightarrow f(f(x))\le h_S\) and upper domination \(S\subseteq k(y)\Rightarrow h_S\le y\).

\textbf{Theorem} (\texttt{Profile\allowbreak{}Data.\allowbreak{}B\_\allowbreak{}sub\_\allowbreak{}A}). Always \(B_S\subseteq A_S\).

\emph{Proof.} Strict inclusion implies ordinary inclusion.

\textbf{Theorem} (\texttt{Profile\allowbreak{}Data.\allowbreak{}k\_\allowbreak{}eq\_\allowbreak{}profile}). The packaged \(k\) agrees with \texttt{profile\ M\ f}.

\emph{Proof.} Extensionality via \texttt{k\_\allowbreak{}def} and \texttt{profile.\allowbreak{}mem\_\allowbreak{}iff}.

\textbf{Theorem} (\texttt{Profile\allowbreak{}Data.\allowbreak{}mem\_\allowbreak{}R}). For every \(x\), one has \(k(x)\in R\).

\emph{Proof.} Apply \texttt{R\_\allowbreak{}def} to the witness \(x\).

\textbf{Theorem} (\texttt{Profile\allowbreak{}Data.\allowbreak{}preimage\_\allowbreak{}insert\_\allowbreak{}union\_\allowbreak{}A}). If every \(T\in R\) with \(S\subsetneq T\) already lies in \(W_0\), then \[k^{-1}(W_0\cup\{S\})\;=\;k^{-1}(W_0)\;\cup\;A_S.\]

\emph{Proof.} Same case split as \texttt{open\allowbreak{}A.\allowbreak{}preimage\_\allowbreak{}insert\_\allowbreak{}union}, using the packaged \texttt{A\_\allowbreak{}def} and \texttt{mem\_\allowbreak{}R}.

\textbf{Theorem} (\texttt{Profile\allowbreak{}Data.\allowbreak{}preimage\_\allowbreak{}inter\_\allowbreak{}A\_\allowbreak{}eq\_\allowbreak{}B}). Under the same hypothesis and \(S\notin W_0\), \[k^{-1}(W_0)\cap A_S\;=\;B_S.\]

\emph{Proof.} Same argument as \texttt{open\allowbreak{}A.\allowbreak{}preimage\_\allowbreak{}inter\_\allowbreak{}eq\_\allowbreak{}B}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/goubault-larrecq-2-1/blob/main/GoubaultLarrecq21/ProfileData.lean}{GoubaultLarrecq21/ProfileData.lean}}\\*\nopagebreak


\subsection{Upper-profile preimages}\label{upper-profile-preimages}

Profile-preimages of upper sets of finsets are Scott-open.

Scott-openness of profile-preimages of upper sets of finsets (Component 2).

\textbf{Definition} (\texttt{preimage\allowbreak{}Upper\allowbreak{}Scott\allowbreak{}Open}). Let \(f:D\to D\) be Scott-continuous and let \(W\subseteq\mathrm{Finset}\,D\) be an upper set for inclusion. Define the Scott-open \[\operatorname{preimageUpperScottOpen}(M,f,W)\;:=\;k^{-1}(W)\;=\;\{x\in D:k(x)\in W\},\] with carrier \(k^{-1}(W)\).

\emph{Proof of Scott-openness.} Upper: if \(x\le y\) and \(k(x)\in W\), monotonicity of \(k\) and the upper-set property of \(W\) give \(k(y)\in W\). Scott: if \(\operatorname{dSup}s\in k^{-1}(W)\), then \texttt{profile.\allowbreak{}attains\_\allowbreak{}d\allowbreak{}Sup} supplies \(d\in s\) with \(k(d)=k(\operatorname{dSup}s)\), hence \(d\in k^{-1}(W)\).

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/goubault-larrecq-2-1/blob/main/GoubaultLarrecq21/preimageUpperScottOpen.lean}{GoubaultLarrecq21/preimageUpperScottOpen.lean}}\\*\nopagebreak
\begin{lstlisting}[style=leanbox,aboveskip=0pt,belowskip=0.5\baselineskip]
module

public import GoubaultLarrecq21.ScottOpen
public import GoubaultLarrecq21.profile

@[expose] public section

open scoped ENNReal BigOperators

namespace GoubaultLarrecq21

/-- Preimage under the profile map of an upper set of finsets is Scott-open. -/
noncomputable def preimageUpperScottOpen {D : Type*} [Dcpo D] (M : Finset D) (f : D → D)
    (hf : ScottContinuous f) (W : Set (Finset D)) (hW : IsUpperSet W) : ScottOpen D where
  carrier := profile M f ⁻¹' W
  isUpper := fun x y hxy hx =>
    hW (Finset.subset_iff.mpr fun m hm => profile.mono M f hf.1 hxy hm) hx
  scott := fun s hne hdir hsup => by
    obtain ⟨d, hds, hd⟩ := profile.attains_dSup M f hf hne hdir
    exact ⟨d, hds, by simpa [Set.mem_preimage, hd] using hsup⟩

end GoubaultLarrecq21
\end{lstlisting}

\subsection{\texorpdfstring{Upper profile opens \(A_S\)}{Upper profile opens A\_S}}\label{upper-profile-opens-a_s}

Scott-open upper profile set \(A_S=\{x:S\subseteq k(x)\}\).

Upper profile set \(A_S=\{x:S\subseteq k(x)\}\) as a Scott-open (Component 2).

\textbf{Definition} (\texttt{open\allowbreak{}A}). For Scott-continuous \(f\) and a finset \(S\), \[A_S\;:=\;\operatorname{openA}(M,f,S)\;:=\;k^{-1}(\uparrow S)\;=\;\{x\in D:S\subseteq k(x)\},\] obtained as \texttt{preimage\allowbreak{}Upper\allowbreak{}Scott\allowbreak{}Open} of the principal upper set \(\{T:S\subseteq T\}\).

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/goubault-larrecq-2-1/blob/main/GoubaultLarrecq21/openA.lean}{GoubaultLarrecq21/openA.lean}}\\*\nopagebreak
\begin{lstlisting}[style=leanbox,aboveskip=0pt,belowskip=0.5\baselineskip]
module

public import GoubaultLarrecq21.preimageUpperScottOpen

@[expose] public section

open scoped ENNReal BigOperators

namespace GoubaultLarrecq21

/-- `A_S = {x | S ⊆ k x}` as a Scott-open subset of `D`. -/
noncomputable def openA {D : Type*} [Dcpo D] (M : Finset D) (f : D → D)
    (hf : ScottContinuous f) (S : Finset D) : ScottOpen D :=
  preimageUpperScottOpen M f hf {T : Finset D | S ⊆ T}
    (fun _ _ hab hSa => hSa.trans hab)

end GoubaultLarrecq21
\end{lstlisting}

\subsection{\texorpdfstring{Realized profile poset \(R\)}{Realized profile poset R}}\label{realized-profile-poset-r}

Realized profile range \(R=\{S\subseteq M:\exists x,\,k(x)=S\}\).

Finite poset of realized profiles \(R=k(D)\) (Component 2).

\textbf{Definition} (\texttt{profile\allowbreak{}Range}). For a dcpo \(D\), finite \(M\subseteq D\), and \(f:D\to D\), \[R\;:=\;\operatorname{profileRange}(M,f)\;:=\;\{S\subseteq M:\exists\,x\in D,\;k(x)=S\},\] as a finset of finsets (filtering \(M.\mathrm{powerset}\)).

\textbf{Theorem} (\texttt{profile\allowbreak{}Range.\allowbreak{}mem\_\allowbreak{}iff}). One has \(S\in R\) if and only if there exists \(x\in D\) with \(k(x)=S\).

\emph{Proof.} Unfold the filter; the subset-of-\(M\) side follows from \texttt{profile.\allowbreak{}subset\_\allowbreak{}sep}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/goubault-larrecq-2-1/blob/main/GoubaultLarrecq21/profileRange.lean}{GoubaultLarrecq21/profileRange.lean}}\\*\nopagebreak
\begin{lstlisting}[style=leanbox,aboveskip=0pt,belowskip=0.5\baselineskip]
module

public import GoubaultLarrecq21.profile

@[expose] public section

open scoped ENNReal BigOperators

namespace GoubaultLarrecq21

/-- The finite poset of realized profiles `R = k(D) ⊆ M.powerset`. -/
noncomputable def profileRange {D : Type*} [Dcpo D] (M : Finset D) (f : D → D) :
    Finset (Finset D) := by
  classical
  exact M.powerset.filter (fun S => ∃ x : D, profile M f x = S)

namespace profileRange

/-- **Subgoal** (profileRange): membership characterization of realized profiles. -/
theorem mem_iff {D : Type*} [Dcpo D] (M : Finset D) (f : D → D) (S : Finset D) :
    S ∈ profileRange M f ↔ ∃ x : D, profile M f x = S := by
  classical
  simp only [profileRange, Finset.mem_filter, Finset.mem_powerset]
  constructor
  · rintro ⟨_, ⟨x, hx⟩⟩
    exact ⟨x, hx⟩
  · rintro ⟨x, hx⟩
    refine ⟨?_, ⟨x, hx⟩⟩
    rw [← hx]
    exact profile.subset_sep M f x

end profileRange

end GoubaultLarrecq21
\end{lstlisting}

\subsection{Profile representatives}\label{profile-representatives}

Representative \(x_S\in C_S\) for each realized profile \(S\in R\).

Chosen representative \(x_S\in C_S\) for each realized profile (Component 2).

\textbf{Definition} (\texttt{profile\allowbreak{}Rep}). Given \(S\in R=\operatorname{profileRange}(M,f)\), set \[x_S\;:=\;\operatorname{profileRep}(M,f,S)\] to be an arbitrary point of \(D\) with \(k(x_S)=S\) (classical choice from \texttt{profile\allowbreak{}Range.\allowbreak{}mem\_\allowbreak{}iff}).

\textbf{Theorem} (\texttt{profile\allowbreak{}Rep.\allowbreak{}spec}). For every \(S\in R\) one has \(k(x_S)=S\).

\emph{Proof.} Specification of the classical choice.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/goubault-larrecq-2-1/blob/main/GoubaultLarrecq21/profileRep.lean}{GoubaultLarrecq21/profileRep.lean}}\\*\nopagebreak
\begin{lstlisting}[style=leanbox,aboveskip=0pt,belowskip=0.5\baselineskip]
module

public import GoubaultLarrecq21.profileRange

@[expose] public section

open scoped ENNReal BigOperators

namespace GoubaultLarrecq21

/-- Chosen representative `x_S ∈ C_S` for each realized profile `S ∈ R`. -/
noncomputable def profileRep {D : Type*} [Dcpo D] (M : Finset D) (f : D → D)
    (S : Finset D) (hS : S ∈ profileRange M f) : D :=
  Classical.choose ((profileRange.mem_iff M f S).mp hS)

namespace profileRep

/-- **Subgoal** (profileRep): the representative realizes the profile `S`. -/
theorem spec {D : Type*} [Dcpo D] (M : Finset D) (f : D → D)
    (S : Finset D) (hS : S ∈ profileRange M f) :
    profile M f (profileRep M f S hS) = S :=
  Classical.choose_spec ((profileRange.mem_iff M f S).mp hS)

end profileRep

end GoubaultLarrecq21
\end{lstlisting}

\subsection{\texorpdfstring{Anchors \(h_S\)}{Anchors h\_S}}\label{anchors-h_s}

Anchor \(h_S=f(x_S)\) with cell domination \(g(x)\le h_S\) on \(C_S\) and upper domination \(h_S\le y\) on \(A_S\).

Anchor \(h_S:=f(x_S)\) with cell and upper domination (Component 2; no least element required).

\textbf{Definition} (\texttt{anchor}). For \(S\in R\), \[h_S\;:=\;\operatorname{anchor}(M,f,S)\;:=\;f(x_S).\]

\textbf{Theorem} (\texttt{anchor.\allowbreak{}cell\_\allowbreak{}dom}). Assume \(f\) is monotone and \(M\) separates \(f\) in the sense that for every \(x\) there is \(m\in M\) with \(f(x)\le m\le x\). If \(k(x)=S\in R\), then \[f(f(x))\;\le\;h_S.\]

\emph{Proof.} Choose \(m\in M\) with \(f(x_S)\le m\le x_S\). Then \(m\notin k(x_S)=S=k(x)\), so \(f(x)\le m\le x_S\), whence \(f(f(x))\le f(x_S)=h_S\) by monotonicity.

\textbf{Theorem} (\texttt{anchor.\allowbreak{}upper\_\allowbreak{}dom}). Under the same separation hypothesis, if \(S\subseteq k(y)\) then \(h_S\le y\).

\emph{Proof.} Choose \(m\in M\) with \(f(y)\le m\le y\). Then \(m\notin k(y)\), hence \(m\notin k(x_S)=S\), so \(f(x_S)\le m\le y\).

\textbf{Theorem} (\texttt{anchor.\allowbreak{}mem\_\allowbreak{}scott\allowbreak{}Open\_\allowbreak{}imp\_\allowbreak{}A\_\allowbreak{}sub}). If \(h_S\in U\) for a Scott-open \(U\), then \(A_S\subseteq U\).

\emph{Proof.} For \(y\in A_S\) one has \(S\subseteq k(y)\), so \(h_S\le y\) by upper domination; upward closure of \(U\) places \(y\) in \(U\).

\textbf{Theorem} (\texttt{anchor.\allowbreak{}not\_\allowbreak{}mem\_\allowbreak{}scott\allowbreak{}Open\_\allowbreak{}imp\_\allowbreak{}C\_\allowbreak{}disjoint}). If \(h_S\notin U\) and \(k(x)=S\), then \(f(f(x))\notin U\).

\emph{Proof.} Cell domination gives \(f(f(x))\le h_S\); if \(f(f(x))\) lay in \(U\) then so would \(h_S\) by upward closure.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/goubault-larrecq-2-1/blob/main/GoubaultLarrecq21/anchor.lean}{GoubaultLarrecq21/anchor.lean}}\\*\nopagebreak


\subsection{\texorpdfstring{Strict upper opens \(B_S\)}{Strict upper opens B\_S}}\label{strict-upper-opens-b_s}

Scott-open strict upper profile set \(B_S=\{x:S\subsetneq k(x)\}\).

Strict upper profile set \(B_S=\{x:S\subsetneq k(x)\}\) as a Scott-open (Component 2).

\textbf{Definition} (\texttt{open\allowbreak{}B}). For Scott-continuous \(f\) and a finset \(S\), \[B_S\;:=\;\operatorname{openB}(M,f,S)\;:=\;k^{-1}(\uparrow S\setminus\{S\})\;=\;\{x\in D:S\subsetneq k(x)\},\] obtained as \texttt{preimage\allowbreak{}Upper\allowbreak{}Scott\allowbreak{}Open} of \(\{T:S\subsetneq T\}\).

\textbf{Theorem} (\texttt{open\allowbreak{}B.\allowbreak{}subset\_\allowbreak{}A}). Always \(B_S\subseteq A_S\).

\emph{Proof.} Strict inclusion \(S\subsetneq k(x)\) implies ordinary inclusion \(S\subseteq k(x)\).

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/goubault-larrecq-2-1/blob/main/GoubaultLarrecq21/openB.lean}{GoubaultLarrecq21/openB.lean}}\\*\nopagebreak
\begin{lstlisting}[style=leanbox,aboveskip=0pt,belowskip=0.5\baselineskip]
module

public import GoubaultLarrecq21.openA

@[expose] public section

open scoped ENNReal BigOperators

namespace GoubaultLarrecq21

/-- `B_S = {x | S ⊂ k x}` as a Scott-open subset of `D`. -/
noncomputable def openB {D : Type*} [Dcpo D] (M : Finset D) (f : D → D)
    (hf : ScottContinuous f) (S : Finset D) : ScottOpen D :=
  preimageUpperScottOpen M f hf {T : Finset D | S ⊂ T}
    (fun _ _ hab hSa => lt_of_lt_of_le hSa hab)

namespace openB

/-- **Subgoal** (openB): strict cells sit inside the corresponding `A` set. -/
theorem subset_A {D : Type*} [Dcpo D] (M : Finset D) (f : D → D)
    (hf : ScottContinuous f) (S : Finset D) :
    (openB M f hf S : Set D) ⊆ (openA M f hf S : Set D) := by
  intro x hx
  change x ∈ (openB M f hf S).carrier at hx
  change x ∈ (openA M f hf S).carrier
  dsimp [openB, openA, preimageUpperScottOpen, ScottOpen.carrier] at hx ⊢
  simpa [Set.mem_preimage] using le_of_lt (by simpa [Set.mem_preimage] using hx)

end openB

end GoubaultLarrecq21
\end{lstlisting}

\subsection{Profile--anchor decomposition}\label{profileanchor-decomposition}

Component 2 constructor: finitely separated \(f\) yields the full profile--anchor package with cell and upper domination.

Main constructor of Component 2: from a finitely separated endomap, assemble the full profile--anchor package, and record the domination lemmas.

\textbf{Definition} (\texttt{component2\_\allowbreak{}profile\_\allowbreak{}anchor}). Given \(f:D\to D\) finitely separated, let \(M\) be a finite separator for \(f\). Define \texttt{Profile\allowbreak{}Data\ f} by taking \(k:=\operatorname{profile}(M,f)\), \(R:=\operatorname{profileRange}(M,f)\), \(A_S:=\operatorname{openA}(M,f,S)\), \(B_S:=\operatorname{openB}(M,f,S)\), and \(h_S:=\operatorname{anchor}(M,f,S)\), with the Scott-continuity, separation, cell-domination, and upper-domination fields filled by the corresponding lemmas from those modules.

\textbf{Theorem} (\texttt{cell\_\allowbreak{}dom\_\allowbreak{}aux}). If \(f\) is monotone, \(M\) separates \(f\), and \(k(x)=k(x_S)\), then \(f(f(x))\le f(x_S)\).

\emph{Proof.} Same separator chase as \texttt{anchor.\allowbreak{}cell\_\allowbreak{}dom}: pick \(m\) with \(f(x_S)\le m\le x_S\); then \(m\notin k(x)\), so \(f(x)\le m\le x_S\).

\textbf{Theorem} (\texttt{upper\_\allowbreak{}dom\_\allowbreak{}aux}). If \(M\) separates \(f\) and \(k(x_S)\subseteq k(y)\), then \(f(x_S)\le y\).

\emph{Proof.} Same chase as \texttt{anchor.\allowbreak{}upper\_\allowbreak{}dom}.

\textbf{Theorem} (\texttt{upper\_\allowbreak{}union\_\allowbreak{}A\_\allowbreak{}subset\_\allowbreak{}of\_\allowbreak{}anchors\_\allowbreak{}mem}). Let \(J\subseteq R\) and let \(U\) be Scott-open. If \(h_S\in U\) for every \(S\in J\), then \(\bigcup_{S\in J}A_S\subseteq U\).

\emph{Proof.} Each point of some \(A_S\) lands in \(U\) by \texttt{anchor.\allowbreak{}mem\_\allowbreak{}scott\allowbreak{}Open\_\allowbreak{}imp\_\allowbreak{}A\_\allowbreak{}sub}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/goubault-larrecq-2-1/blob/main/GoubaultLarrecq21/Component2.lean}{GoubaultLarrecq21/Component2.lean}}\\*\nopagebreak


\subsection{Open-difference masses}\label{open-difference-masses}

Difference valuation \(\mu_{A\setminus B}(U)=\mu(A\cap U)-\mu(B\cap U)\) for \(B\subseteq A\) and \(\mu(A)<\infty\).

Finite-mass difference valuation \(\mu_{A\setminus B}:U\mapsto\mu(A\cap U)-\mu(B\cap U)\) (Component 3).

\textbf{Theorem} (\texttt{diff\allowbreak{}Val.\allowbreak{}strict}). If \(U=\emptyset\), then \(\mu(A\cap U)-\mu(B\cap U)=0\).

\emph{Proof.} Both intersections are empty, so both masses vanish.

\textbf{Theorem} (\texttt{diff\allowbreak{}Val.\allowbreak{}mono}). Assume \(B\subseteq A\) and \(\mu(A)<\infty\). If \(U\subseteq V\) are Scott-open, then \[\mu(A\cap U)-\mu(B\cap U)\;\le\;\mu(A\cap V)-\mu(B\cap V).\]

\emph{Proof.} Apply modularity of \(\mu\) to the pair \((A\cap U,\,B\cap V)\). The intersection equals \(B\cap U\) (using \(B\subseteq A\) and \(U\subseteq V\)), and the union sits inside \(A\cap V\). Rearranging the resulting additive identity in \(\overline{\mathbb{R}}_+\) (with all relevant masses finite by \(\mu(A)<\infty\)) yields the claimed inequality.

\textbf{Theorem} (\texttt{diff\allowbreak{}Val.\allowbreak{}modular}). Under the same hypotheses \(B\subseteq A\) and \(\mu(A)<\infty\), the difference map \(U\mapsto\mu(A\cap U)-\mu(B\cap U)\) is modular: for Scott-opens \(U,V\) with union \(U\cup V\) and intersection \(U\cap V\), \[\bigl(\mu(A\cap U)-\mu(B\cap U)\bigr)+\bigl(\mu(A\cap V)-\mu(B\cap V)\bigr)
=\bigl(\mu(A\cap(U\cup V))-\mu(B\cap(U\cup V))\bigr)+\bigl(\mu(A\cap(U\cap V))-\mu(B\cap(U\cap V))\bigr).\]

\emph{Proof.} Modularity of \(\mu\) on the \(A\)-intersections and on the \(B\)-intersections, together with the finite rearrangement \((x-p)+(y-q)=(x+y)-(p+q)\) for \(p\le x\), \(q\le y\) finite, identifies both sides with \((\mu_A(U)+\mu_A(V))-(\mu_B(U)+\mu_B(V))\).

\textbf{Theorem} (\texttt{diff\allowbreak{}Val.\allowbreak{}scott}). Under the same hypotheses, the difference map is Scott-continuous: for a nonempty directed family \((U_i)\) of Scott-opens with union \(U^\ast\), \[\mu(A\cap U^\ast)-\mu(B\cap U^\ast)\;=\;\sup_i\bigl(\mu(A\cap U_i)-\mu(B\cap U_i)\bigr).\]

\emph{Proof.} Scott continuity of \(\mu\) gives \(\mu(A\cap U^\ast)=\sup_i\mu(A\cap U_i)\). The inequality \(\sup_i(\mu(A\cap U_i)-\mu(B\cap U_i))\le\mu(A\cap U^\ast)-\mu(B\cap U^\ast)\) is monotonicity of the difference; the reverse uses rewriting \(\mu(A\cap U_i)=(\mu(A\cap U_i)-\mu(B\cap U_i))+\mu(B\cap U_i)\) and bounding \(\mu(B\cap U_i)\) by \(\mu(B\cap U^\ast)\).

\textbf{Definition} (\texttt{diff\allowbreak{}Val}). Given \(B\subseteq A\) and \(\mu(A)<\infty\), the continuous valuation \[\mu_{A\setminus B}(U)\;:=\;\mu(A\cap U)-\mu(B\cap U)\] is assembled from the four properties above.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/goubault-larrecq-2-1/blob/main/GoubaultLarrecq21/diffVal.lean}{GoubaultLarrecq21/diffVal.lean}}\\*\nopagebreak


\subsection{\texorpdfstring{Cell valuations \(\mu_S\)}{Cell valuations \textbackslash mu\_S}}\label{cell-valuations-mu_s}

Cell valuation \(\mu_S=\mu_{A_S\setminus B_S}\) with total mass \(\beta_S\) and anchor domination \(g_\ast\mu_S\le\beta_S\delta_{h_S}\).

Cell valuation \(\mu_S:=\mu_{A_S\setminus B_S}\) and anchor domination for pushforwards (Component 3).

\textbf{Definition} (\texttt{cell\allowbreak{}Val}). Given profile data \(P\) and \(\mu(A_S)<\infty\), \[\mu_S\;:=\;\operatorname{cellVal}(P,\mu,S)\;:=\;\mu_{A_S\setminus B_S},\] i.e.~\(\mu_S(U)=\mu(A_S\cap U)-\mu(B_S\cap U)\).

\textbf{Theorem} (\texttt{cell\allowbreak{}Val.\allowbreak{}univ}). The total mass is \(\mu_S(D)=\mu(A_S)-\mu(B_S)\).

\emph{Proof.} Specialize the difference formula at \(U=D\) and use \(A_S\cap D=A_S\), \(B_S\cap D=B_S\).

\textbf{Theorem} (\texttt{cell\allowbreak{}Val.\allowbreak{}le\_\allowbreak{}A}). For every Scott-open \(U\), one has \(\mu_S(U)\le\mu(A_S)\).

\emph{Proof.} \(\mu(A_S\cap U)-\mu(B_S\cap U)\le\mu(A_S\cap U)\le\mu(A_S)\).

\textbf{Theorem} (\texttt{anchor\_\allowbreak{}dom}). Let \(g:=f\circ f\) be Scott-continuous, \(S\in R\), and \(\mu(A_S)<\infty\). Then for every Scott-open \(U\), \[g_\ast\mu_S(U)\;\le\;\bigl(\mu(A_S)-\mu(B_S)\bigr)\,\delta_{h_S}(U).\]

\emph{Proof.} If \(h_S\in U\), the right-hand side is the total mass \(\beta_S=\mu_S(D)\), and \(g_\ast\mu_S(U)\le\mu_S(D)\). If \(h_S\notin U\), cell domination forces \(C_S\cap g^{-1}(U)=\emptyset\), whence \(A_S\cap g^{-1}(U)=B_S\cap g^{-1}(U)\) and the difference vanishes.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/goubault-larrecq-2-1/blob/main/GoubaultLarrecq21/cellVal.lean}{GoubaultLarrecq21/cellVal.lean}}\\*\nopagebreak


\subsection{Upper-set profile preimages}\label{upper-set-profile-preimages}

For upper \(W\subseteq R\), the preimage \(k^{-1}(W)\) is Scott-open.

Scott-openness of \(k^{-1}(W)\) for upper finsets \(W\subseteq R\) (Component 3).

\textbf{Theorem} (\texttt{upper\_\allowbreak{}preimage\_\allowbreak{}scott\allowbreak{}Open}). Let \(P\) be profile--anchor data and \(W\subseteq R\) an upper finset in \(R\). Then there exists a Scott-open \(U_W\subseteq D\) with underlying set \(k^{-1}(W)\).

\emph{Proof.} Take carrier \(k^{-1}(W)\). Upper: if \(x\le y\) and \(k(x)\in W\), monotonicity of \(k\) and upperness of \(W\) in \(R\) (using \(k(y)\in R\)) give \(k(y)\in W\). Scott: if \(\operatorname{dSup}s\in k^{-1}(W)\), then \texttt{profile.\allowbreak{}attains\_\allowbreak{}d\allowbreak{}Sup} (via \(k=\operatorname{profile}\)) supplies \(d\in s\) with the same profile, hence \(d\in k^{-1}(W)\).

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/goubault-larrecq-2-1/blob/main/GoubaultLarrecq21/upperPreimageScottOpen.lean}{GoubaultLarrecq21/upperPreimageScottOpen.lean}}\\*\nopagebreak
\begin{lstlisting}[style=leanbox,aboveskip=0pt,belowskip=0.5\baselineskip]
module

public import GoubaultLarrecq21.ProfileData

@[expose] public section

namespace GoubaultLarrecq21

/-- **Subgoal** (Component 3): Scott-open preimage of an upper finset `W ⊆ R`. -/
theorem upper_preimage_scottOpen {D : Type*} [Dcpo D] {f : D → D} (P : ProfileData f)
    (W : Finset (Finset D)) (hW_sub : W ⊆ P.R)
    (hW_up : ∀ S ∈ W, ∀ T ∈ P.R, S ⊆ T → T ∈ W) :
    ∃ UW : ScottOpen D, (UW : Set D) = P.k ⁻¹' (W : Set (Finset D)) := by
  classical
  set UW : ScottOpen D := {
    carrier := P.k ⁻¹' (W : Set (Finset D))
    isUpper := fun x y hxy hx => by
      simp only [Set.mem_preimage] at hx ⊢
      exact hW_up _ hx _ (ProfileData.mem_R P y) (P.k_mono hxy)
    scott := fun s hne hdir hsup => by
      obtain ⟨d, hds, hd⟩ := profile.attains_dSup P.M f P.hCont hne hdir
      refine ⟨d, hds, ?_⟩
      simpa [Set.mem_preimage, ProfileData.k_eq_profile P, hd] using hsup }
  exact ⟨UW, rfl⟩

end GoubaultLarrecq21
\end{lstlisting}

\subsection{Cell valuations and telescoping}\label{cell-valuations-and-telescoping}

Component 3 entry: anchor domination \(g_\ast\mu_S\le\beta_S\delta_{h_S}\) and Scott-open upper preimages.

Component 3 entry points: anchor domination for cell valuations, and Scott-openness of upper profile preimages.

\textbf{Theorem} (\texttt{component3\_\allowbreak{}anchor\_\allowbreak{}dom}). For \(S\in R\) with \(\mu(A_S)<\infty\) and \(g:=f\circ f\) Scott-continuous, \[g_\ast\mu_S(U)\;\le\;\bigl(\mu(A_S)-\mu(B_S)\bigr)\,\delta_{h_S}(U)\] for every Scott-open \(U\).

\emph{Proof.} Alias of \texttt{anchor\_\allowbreak{}dom} from the \texttt{cell\allowbreak{}Val} module.

\textbf{Theorem} (\texttt{Scott\allowbreak{}Open.\allowbreak{}upper\_\allowbreak{}preimage}). If \(W\subseteq R\) is upper in \(R\), then there exists a Scott-open \(U_W\) with carrier \(k^{-1}(W)\).

\emph{Proof.} Alias of \texttt{upper\_\allowbreak{}preimage\_\allowbreak{}scott\allowbreak{}Open}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/goubault-larrecq-2-1/blob/main/GoubaultLarrecq21/Component3.lean}{GoubaultLarrecq21/Component3.lean}}\\*\nopagebreak
\begin{lstlisting}[style=leanbox,aboveskip=0pt,belowskip=0.5\baselineskip]
module

public import GoubaultLarrecq21.cellVal
public import GoubaultLarrecq21.upperPreimageScottOpen

@[expose] public section

open scoped ENNReal BigOperators

namespace GoubaultLarrecq21

/-- **Subgoal** (Component 3): anchor domination (passs1 Theorem 3.3). -/
theorem component3_anchor_dom {D : Type*} [Dcpo D] {f : D → D} (P : ProfileData f)
    (μ : ContValuation D) (S : Finset D) (hS : S ∈ P.R) (hfin : μ (P.A S) < ⊤)
    (hg : ScottContinuous (f ∘ f)) (U : ScottOpen D) :
    pushforward (f ∘ f) hg (cellVal P μ S hfin) U ≤
      (μ (P.A S) - μ (P.B S)) * dirac (P.h S hS) U :=
  anchor_dom P μ S hS hfin hg U

namespace ScottOpen
/-- **Subgoal** (Component 3.4c): Scott-open preimage of an upper finset `W ⊆ R`
(alias of `upper_preimage_scottOpen`). -/
theorem upper_preimage {D : Type*} [Dcpo D] {f : D → D} (P : ProfileData f)
    (W : Finset (Finset D)) (hW_sub : W ⊆ P.R)
    (hW_up : ∀ S ∈ W, ∀ T ∈ P.R, S ⊆ T → T ∈ W) :
    ∃ UW : ScottOpen D, (UW : Set D) = P.k ⁻¹' (W : Set (Finset D)) :=
  upper_preimage_scottOpen P W hW_sub hW_up
end ScottOpen

end GoubaultLarrecq21
\end{lstlisting}

\subsection{\texorpdfstring{Profile cells \(C_S\)}{Profile cells C\_S}}\label{profile-cells-c_s}

Profile cell \(C_S=A_S\setminus B_S=\{x:k(x)=S\}\) and upper-set splitting lemmas.

Profile cell \(C_S=\{x:k(x)=S\}\) and elementary relations among \(A_S\), \(B_S\), and upper-set preimages (Component 2--3).

\textbf{Definition} (\texttt{cell\allowbreak{}C}). For a finset \(S\), \[C_S\;:=\;\operatorname{cellC}(M,f,S)\;:=\;\{x\in D:k(x)=S\}.\]

\textbf{Theorem} (\texttt{open\allowbreak{}A.\allowbreak{}sdiff\_\allowbreak{}B\_\allowbreak{}eq\_\allowbreak{}C}). One has \(A_S\setminus B_S=C_S\).

\emph{Proof.} Membership in \(A_S\setminus B_S\) means \(S\subseteq k(x)\) and not \(S\subsetneq k(x)\), hence \(k(x)=S\). The converse is immediate.

\textbf{Theorem} (\texttt{open\allowbreak{}A.\allowbreak{}antitone}). If \(S\subseteq T\), then \(A_T\subseteq A_S\).

\emph{Proof.} \(T\subseteq k(x)\) and \(S\subseteq T\) force \(S\subseteq k(x)\).

\textbf{Theorem} (\texttt{open\allowbreak{}A.\allowbreak{}subset\_\allowbreak{}B\_\allowbreak{}of\_\allowbreak{}ssubset}). If \(S\subsetneq T\), then \(A_T\subseteq B_S\).

\emph{Proof.} \(T\subseteq k(x)\) and \(S\subsetneq T\) yield \(S\subsetneq k(x)\).

\textbf{Theorem} (\texttt{open\allowbreak{}A.\allowbreak{}preimage\_\allowbreak{}insert\_\allowbreak{}union}). Let \(W_0\) be a finset of finsets and \(S\) a finset such that every realized profile strictly above \(S\) already lies in \(W_0\). Then \[k^{-1}(W_0\cup\{S\})\;=\;k^{-1}(W_0)\;\cup\;A_S.\]

\emph{Proof.} Right-to-left: if \(k(x)\in W_0\) we are done; if \(x\in A_S\) then either \(k(x)=S\) or \(S\subsetneq k(x)\), and in the latter case the above hypothesis places \(k(x)\) in \(W_0\). Left-to-right is immediate from the definitions of \(A_S\) and preimage.

\textbf{Theorem} (\texttt{open\allowbreak{}A.\allowbreak{}preimage\_\allowbreak{}inter\_\allowbreak{}eq\_\allowbreak{}B}). Under the same above-hypothesis, and assuming \(S\notin W_0\), \[k^{-1}(W_0)\;\cap\;A_S\;=\;B_S.\]

\emph{Proof.} If \(k(x)\in W_0\) and \(S\subseteq k(x)\), then \(k(x)\neq S\) (since \(S\notin W_0\)), so \(S\subsetneq k(x)\). Conversely, \(S\subsetneq k(x)\) places \(k(x)\) in \(W_0\) by the above-hypothesis and places \(x\) in \(A_S\).

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/goubault-larrecq-2-1/blob/main/GoubaultLarrecq21/cellC.lean}{GoubaultLarrecq21/cellC.lean}}\\*\nopagebreak


\subsection{ENNReal modularity rearrange}\label{ennreal-modularity-rearrange}

Finite ENNReal identity: \(a+b=c+d\) and \(d\le b<\infty\) imply \(c=a+(b-d)\).

Finite \(\overline{\mathbb{R}}_+\) rearrangement used in modularity telescoping (Component 3).

\textbf{Theorem} (\texttt{ennreal\_\allowbreak{}eq\_\allowbreak{}add\_\allowbreak{}tsub\_\allowbreak{}of\_\allowbreak{}add\_\allowbreak{}eq}). Let \(a,b,c,d\in\overline{\mathbb{R}}_+\) satisfy \(a+b=c+d\), with \(d\le b\) and \(d\neq\infty\). Then \[c\;=\;a+(b-d).\]

\emph{Proof.} From \(d\le b\) one has \((b-d)+d=b\), so \(a+(b-d)+d=a+b=c+d\). Cancel the finite summand \(d\) on the left.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/goubault-larrecq-2-1/blob/main/GoubaultLarrecq21/ennrealEqAddTsubOfAddEq.lean}{GoubaultLarrecq21/ennrealEqAddTsubOfAddEq.lean}}\\*\nopagebreak
\begin{lstlisting}[style=leanbox,aboveskip=0pt,belowskip=0.5\baselineskip]
module

public import Mathlib

@[expose] public section

open scoped ENNReal

namespace GoubaultLarrecq21

/-- **Subgoal** (Component 3): finite `ENNReal` rearrangement for modularity telescoping. -/
theorem ennreal_eq_add_tsub_of_add_eq {a b c d : ENNReal}
    (heq : a + b = c + d) (hdle : d ≤ b) (hd : d ≠ ⊤) :
    c = a + (b - d) := by
  have hb : (b - d) + d = b := tsub_add_cancel_of_le hdle
  have hstep : a + (b - d) + d = a + b := by rw [add_assoc, hb]
  have h2 : c + d = a + (b - d) + d := heq.symm.trans hstep.symm
  exact (ENNReal.add_left_inj hd).mp h2

end GoubaultLarrecq21
\end{lstlisting}

\subsection{Minimal finset elements}\label{minimal-finset-elements}

Every nonempty finite family of finsets has a \(\subseteq\)-minimal member.

Existence of a \(\subseteq\)-minimal element in a nonempty finite family of finsets (Component 3).

\textbf{Theorem} (\texttt{finset\_\allowbreak{}exists\_\allowbreak{}minimal\_\allowbreak{}subset}). Let \(W\) be a nonempty finite set of finsets. Then there exists \(S\in W\) such that whenever \(T\in W\) and \(T\subseteq S\), one has \(T=S\).

\emph{Proof.} Among cards of members of \(W\), take a minimizer \(S\). If \(T\subseteq S\) with \(T\in W\), then \(\lvert T\rvert\le\lvert S\rvert\) and minimality of \(\lvert S\rvert\) force \(\lvert T\rvert=\lvert S\rvert\), hence \(T=S\).

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/goubault-larrecq-2-1/blob/main/GoubaultLarrecq21/finsetExistsMinimalSubset.lean}{GoubaultLarrecq21/finsetExistsMinimalSubset.lean}}\\*\nopagebreak
\begin{lstlisting}[style=leanbox,aboveskip=0pt,belowskip=0.5\baselineskip]
module

public import Mathlib

@[expose] public section

namespace GoubaultLarrecq21

/-- **Subgoal** (Component 3): a `⊆`-minimal element of a nonempty finite set of finsets. -/
theorem finset_exists_minimal_subset {D : Type*} (W : Finset (Finset D)) (hne : W.Nonempty) :
    ∃ S ∈ W, ∀ T ∈ W, T ⊆ S → T = S := by
  classical
  let cs := W.image Finset.card
  have hcne : cs.Nonempty := Finset.image_nonempty.mpr hne
  rcases Finset.mem_image.mp (Finset.min'_mem cs hcne) with ⟨S, hS, hSm⟩
  refine ⟨S, hS, fun T hT hTS => ?_⟩
  have hTcard : T.card ∈ cs := Finset.mem_image.mpr ⟨T, hT, rfl⟩
  have hSle : S.card ≤ T.card := by simpa [hSm] using Finset.min'_le cs T.card hTcard
  exact Finset.eq_of_subset_of_card_le hTS hSle

end GoubaultLarrecq21
\end{lstlisting}

\subsection{Erasing minimal upper profiles}\label{erasing-minimal-upper-profiles}

Erasing a \(\subseteq\)-minimal profile from an upper finset preserves upperness and decreases cardinality.

Erasing a \(\subseteq\)-minimal element from an upper finset of realized profiles (Component 3 telescoping setup).

\textbf{Theorem} (\texttt{upper\_\allowbreak{}erase\_\allowbreak{}minimal\_\allowbreak{}props}). Let \(P\) be profile--anchor data and let \(W\subseteq R\) be upper in \(R\) (if \(S\in W\), \(T\in R\), and \(S\subseteq T\), then \(T\in W\)). Let \(S_m\in W\) be \(\subseteq\)-minimal in \(W\), and set \(W_0:=W\setminus\{S_m\}\). Then: 1. \(W_0\subseteq R\); 2. \(W_0\) is likewise upper in \(R\); 3. every \(T\in R\) with \(S_m\subsetneq T\) lies in \(W_0\); 4. \(W=\operatorname{insert}(S_m,W_0)\); 5. \(S_m\notin W_0\); 6. \(\lvert W_0\rvert<\lvert W\rvert\).

\emph{Proof.} (1),(4),(5),(6) are finset bookkeeping. For (2): if \(T_1\in W_0\), \(T_2\in R\), and \(T_1\subseteq T_2\), upperness of \(W\) places \(T_2\) in \(W\); if \(T_2=S_m\) then \(T_1\subseteq S_m\) and minimality force \(T_1=S_m\), contradicting \(T_1\in W_0\). For (3): upperness of \(W\) places such a \(T\) in \(W\), and \(T\neq S_m\).

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/goubault-larrecq-2-1/blob/main/GoubaultLarrecq21/upperEraseMinimalProps.lean}{GoubaultLarrecq21/upperEraseMinimalProps.lean}}\\*\nopagebreak
\begin{lstlisting}[style=leanbox,aboveskip=0pt,belowskip=0.5\baselineskip]
module

public import GoubaultLarrecq21.ProfileData

@[expose] public section

namespace GoubaultLarrecq21

open Finset

/-- **Subgoal** (Component 3): erasing a `⊆`-minimal element of an upper finset. -/
theorem upper_erase_minimal_props {D : Type*} [Dcpo D] [DecidableEq D] {f : D → D} (P : ProfileData f)
    (W : Finset (Finset D)) (hW_sub : W ⊆ P.R)
    (hW_up : ∀ S ∈ W, ∀ T ∈ P.R, S ⊆ T → T ∈ W)
    {Sm : Finset D} (hSmW : Sm ∈ W) (hSm_min : ∀ T ∈ W, T ⊆ Sm → T = Sm) :
    let W₀ := W.erase Sm
    W₀ ⊆ P.R ∧
      (∀ T₁ ∈ W₀, ∀ T₂ ∈ P.R, T₁ ⊆ T₂ → T₂ ∈ W₀) ∧
      (∀ T ∈ P.R, Sm ⊂ T → T ∈ W₀) ∧
      W = insert Sm W₀ ∧
      Sm ∉ W₀ ∧
      W₀.card < W.card := by
  classical
  intro W₀
  dsimp only [W₀]
  refine ⟨?_, ?_, ?_, ?_, ?_, ?_⟩
  · intro T hT; exact hW_sub (mem_of_mem_erase hT)
  · intro T₁ hT₁ T₂ hT₂ hle
    have hT₁W : T₁ ∈ W := mem_of_mem_erase hT₁
    refine mem_erase.mpr ⟨?_, hW_up T₁ hT₁W T₂ hT₂ hle⟩
    intro hT₂Sm
    subst hT₂Sm
    exact (mem_erase.mp hT₁).1 (hSm_min T₁ hT₁W hle)
  · intro T hTR hSmT
    have hTW : T ∈ W := hW_up Sm hSmW T hTR (le_of_lt hSmT)
    exact mem_erase.mpr ⟨hSmT.ne.symm, hTW⟩
  · exact (insert_erase hSmW).symm
  · exact notMem_erase Sm W
  · exact card_erase_lt_of_mem hSmW

end GoubaultLarrecq21
\end{lstlisting}

\subsection{Upper-set telescoping}\label{upper-set-telescoping}

Upper-set telescoping: \(\sum_{S\in W}(\mu(A_S\cap V)-\mu(B_S\cap V))=\mu(k^{-1}(W)\cap V)\).

Upper-set telescoping for cell differences intersected with a fixed Scott-open (Component 3).

\textbf{Theorem} (\texttt{telescoping\_\allowbreak{}inter}). Let \(P\) be profile--anchor data, \(\mu\) a continuous valuation, and \(V\) a Scott-open. Let \(W\subseteq R\) be upper in \(R\), write \(U_W\) for the Scott-open with carrier \(k^{-1}(W)\), and assume \(\mu(U_W\cap V)<\infty\). Then \[\sum_{S\in W}\bigl(\mu(A_S\cap V)-\mu(B_S\cap V)\bigr)\;=\;\mu(U_W\cap V).\]

\emph{Proof.} Strong induction on \(\lvert W\rvert\). The empty case is \(\mu(\emptyset\cap V)=0\). For nonempty \(W\), pick a \(\subseteq\)-minimal \(S\in W\) and set \(W_0:=W\setminus\{S\}\). Upper-erasure supplies that \(W_0\) is upper, that every profile strictly above \(S\) lies in \(W_0\), and that \(\lvert W_0\rvert<\lvert W\rvert\). Writing \(U_0\) for the Scott-open \(k^{-1}(W_0)\), the splitting identities \[U_W\cap V\;=\;(U_0\cap V)\cup(A_S\cap V),\qquad B_S\cap V\;=\;(U_0\cap V)\cap(A_S\cap V)\] together with modularity of \(\mu\) rearrange to \[\mu(U_W\cap V)\;=\;\mu(U_0\cap V)+\bigl(\mu(A_S\cap V)-\mu(B_S\cap V)\bigr).\] The inductive hypothesis evaluates the \(W_0\)-sum as \(\mu(U_0\cap V)\).

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/goubault-larrecq-2-1/blob/main/GoubaultLarrecq21/telescopingInter.lean}{GoubaultLarrecq21/telescopingInter.lean}}\\*\nopagebreak


\subsection{Pushforward cell splitting}\label{pushforward-cell-splitting}

Finite-mass pushforward splits over cells: \(\sum_{S\in R}g_\ast\mu_S=g_\ast\mu\).

Pushforward of a finite valuation splits as a sum of cell pushforwards (Component 3).

\textbf{Theorem} (\texttt{component3\_\allowbreak{}pushforward\_\allowbreak{}sum}). Assume \(\mu(D)<\infty\) and let \(g:=f\circ f\) be Scott-continuous. Then for every Scott-open \(U\), \[\sum_{S\in R} g_\ast\mu_S(U)\;=\;g_\ast\mu(U),\] where each \(\mu_S\) is the cell valuation at \(S\) (finite because \(\mu(A_S)\le\mu(D)\)).

\emph{Proof.} Writing \(V:=g^{-1}(U)\), the left-hand side is \(\sum_{S\in R}(\mu(A_S\cap V)-\mu(B_S\cap V))\). The full range \(R\) is upper in itself, and \(k^{-1}(R)=D\), so \texttt{telescoping\_\allowbreak{}inter} at \(V\) yields \(\mu(D\cap V)=\mu(V)=g_\ast\mu(U)\).

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/goubault-larrecq-2-1/blob/main/GoubaultLarrecq21/component3PushforwardSum.lean}{GoubaultLarrecq21/component3PushforwardSum.lean}}\\*\nopagebreak
\begin{lstlisting}[style=leanbox,aboveskip=0pt,belowskip=0.5\baselineskip]
module

public import GoubaultLarrecq21.cellVal
public import GoubaultLarrecq21.telescopingInter

@[expose] public section

open scoped ENNReal BigOperators

namespace GoubaultLarrecq21

/-- **Subgoal** (Component 3): pushforward splits over cells (passs1 `component3_pushforward_sum`). -/
theorem component3_pushforward_sum {D : Type*} [Dcpo D] [DecidableEq D] {f : D → D} (P : ProfileData f)
    (μ : ContValuation D) (hfinD : μ (ScottOpen.univ D) < ⊤)
    (hg : ScottContinuous (f ∘ f)) (U : ScottOpen D) :
    ∑ S ∈ P.R,
        pushforward (f ∘ f) hg
          (cellVal P μ S (lt_of_le_of_lt (μ.mono _ _ (Set.subset_univ _)) hfinD)) U =
      pushforward (f ∘ f) hg μ U := by
  classical
  set V := ScottOpen.preimage (f ∘ f) hg U
  have hR_univ : (ScottOpen.univ D : Set D) = P.k ⁻¹' (P.R : Set (Finset D)) := by
    ext x
    simp only [ScottOpen.univ, Set.mem_preimage, Set.mem_univ, iff_true]
    exact ⟨fun _ => ProfileData.mem_R P x, fun _ => trivial⟩
  have hV_fin : μ ((ScottOpen.univ D).inter V) < ⊤ := by
    have hle : ((ScottOpen.univ D).inter V).carrier ⊆ (ScottOpen.univ D).carrier := by
      simp [ScottOpen.inter]
    exact lt_of_le_of_lt (μ.mono _ _ hle) hfinD
  have huniv_inter (O : ScottOpen D) :
      (O.inter (ScottOpen.univ D)).carrier = O.carrier := by
    ext x; simp [ScottOpen.inter, ScottOpen.univ]
  have h1 := telescoping_inter P μ V P.R.card P.R rfl (Finset.Subset.refl _)
    (fun _ _ _ hT _ => hT) (ScottOpen.univ D) hR_univ hV_fin
  have huniv_V : ((ScottOpen.univ D).inter V).carrier = V.carrier := by
    simpa [ScottOpen.inter, and_comm] using huniv_inter V
  dsimp [pushforward, cellVal, diffVal, V]
  rw [μ.congr_carrier huniv_V] at h1
  exact h1

end GoubaultLarrecq21
\end{lstlisting}

\subsection{Cell-mass telescoping}\label{cell-mass-telescoping}

Telescoping identity \(\sum_{S\in W}(\mu(A_S)-\mu(B_S))=\mu(k^{-1}(W))\) for upper \(W\subseteq R\).

Absolute telescoping \(\sum_{S\in W}\beta_S=\mu(k^{-1}(W))\) (Component 3).

\textbf{Theorem} (\texttt{component3\_\allowbreak{}telescoping}). Let \(W\subseteq R\) be upper in \(R\), let \(U_W\) be the Scott-open with carrier \(k^{-1}(W)\), and assume \(\mu(U_W)<\infty\). Then \[\sum_{S\in W}\bigl(\mu(A_S)-\mu(B_S)\bigr)\;=\;\mu(U_W).\]

\emph{Proof.} Specialize \texttt{telescoping\_\allowbreak{}inter} at \(V=D\) and rewrite intersections with \(D\) as the sets themselves.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/goubault-larrecq-2-1/blob/main/GoubaultLarrecq21/component3Telescoping.lean}{GoubaultLarrecq21/component3Telescoping.lean}}\\*\nopagebreak
\begin{lstlisting}[style=leanbox,aboveskip=0pt,belowskip=0.5\baselineskip]
module

public import GoubaultLarrecq21.ContValuation
public import GoubaultLarrecq21.ProfileData
public import GoubaultLarrecq21.telescopingInter

@[expose] public section

open scoped ENNReal BigOperators

namespace GoubaultLarrecq21

/-- **Subgoal** (Component 3): telescoping sum (passs1 `component3_telescoping`). -/
theorem component3_telescoping {D : Type*} [Dcpo D] [DecidableEq D] {f : D → D} (P : ProfileData f)
    (μ : ContValuation D) (W : Finset (Finset D))
    (hW_sub : W ⊆ P.R) (hW_up : ∀ S ∈ W, ∀ T ∈ P.R, S ⊆ T → T ∈ W)
    (UW : ScottOpen D) (hUW : (UW : Set D) = P.k ⁻¹' (W : Set (Finset D)))
    (hfin : μ UW < ⊤) :
    ∑ S ∈ W, (μ (P.A S) - μ (P.B S)) = μ UW := by
  have huniv (O : ScottOpen D) : (O.inter (ScottOpen.univ D)).carrier = O.carrier := by
    ext x; simp [ScottOpen.inter, ScottOpen.univ]
  have h1 := telescoping_inter P μ (ScottOpen.univ D) W.card W rfl hW_sub hW_up UW hUW
    (by simpa [μ.congr_carrier (huniv UW)] using hfin)
  rw [μ.congr_carrier (huniv UW)] at h1
  convert h1 using 2 with S
  congr 1 <;> exact μ.congr_carrier (huniv _).symm

end GoubaultLarrecq21
\end{lstlisting}

\clearpage
\section{Act 3: Weights (two-sided tent and buffers)}\label{act-3-weights-two-sided-tent-and-buffers}

Pure real analysis for the extended functor \(\mathbf{V}\): parameters \((a,b,K_0,K)\), rising ramp \(w_+\), two-sided tent \(w\), buffers \(F_+\) and \(\psi\). Setting \(K_0=1\) kills \(\psi\) on \([0,1]\) and recovers the one-sided weight of Xi--Shen--Zhao. The descending limb and \(\psi\) are absent from that preprint (comparison only).

\begin{figure}[H]
\centering
\includegraphics[width=0.92\linewidth,height=0.85\textheight,keepaspectratio]{figures/Writeup-Act3-5bd29eec4e.png}
\caption{Module dependencies within Act 3: Weights (two-sided tent and buffers): arrows point from a prerequisite module to the module that imports it; edges implied by longer paths may still appear.}
\end{figure}

Subsections follow Lean import order within this chapter.

\subsection{Logarithmic tent parameters}\label{logarithmic-tent-parameters}

Tent parameters \((b,a,K_0)\) with derived cutoffs \(a_1=a e^{1/b}\) and \(K=K_0 e^{1/b}\).

Parameters of the two-sided logarithmic tent (Component 4): slope \(b>0\), lower cutoff \(a>0\), and upper plateau onset \(K_0\ge a\,e^{1/b}\).

\textbf{Novelty / provenance.} Upper cutoffs \(K_0,K\) appear in the extended-\(\mathbf{V}\) construction relative to Xi--Shen--Zhao (who work with mass \(\le 1\)); comparison only, not an absolute novelty claim.

\textbf{Structure} (\texttt{Tent\allowbreak{}Params}). A package \((b,a,K_0)\) of reals with \(b>0\), \(a>0\), and \(a\,e^{1/b}\le K_0\).

\textbf{Definition} (\texttt{Tent\allowbreak{}Params.\allowbreak{}a1}). The rising-ramp end-point \(a_1:=a\,e^{1/b}\).

\textbf{Definition} (\texttt{Tent\allowbreak{}Params.\allowbreak{}K}). The descending-ramp end-point \(K:=K_0\,e^{1/b}\).

\textbf{Theorem} (\texttt{Tent\allowbreak{}Params.\allowbreak{}a\_\allowbreak{}lt\_\allowbreak{}a1}). Always \(a<a_1\).

\emph{Proof.} Equivalent to \(1<e^{1/b}\), which holds since \(1/b>0\).

\textbf{Theorem} (\texttt{Tent\allowbreak{}Params.\allowbreak{}a1\_\allowbreak{}pos}). Always \(0<a_1\).

\emph{Proof.} Transitivity \(0<a<a_1\).

\textbf{Theorem} (\texttt{Tent\allowbreak{}Params.\allowbreak{}K0\_\allowbreak{}pos}). Always \(0<K_0\).

\emph{Proof.} \(a_1\le K_0\) and \(a_1>0\).

\textbf{Theorem} (\texttt{Tent\allowbreak{}Params.\allowbreak{}a\_\allowbreak{}lt\_\allowbreak{}K0}). Always \(a<K_0\).

\emph{Proof.} \(a<a_1\le K_0\).

\textbf{Theorem} (\texttt{Tent\allowbreak{}Params.\allowbreak{}K0\_\allowbreak{}lt\_\allowbreak{}K}). Always \(K_0<K\).

\emph{Proof.} Same exponential comparison as \(a<a_1\).

\textbf{Theorem} (\texttt{Tent\allowbreak{}Params.\allowbreak{}K\_\allowbreak{}pos}). Always \(0<K\).

\emph{Proof.} Transitivity \(0<K_0<K\).

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/goubault-larrecq-2-1/blob/main/GoubaultLarrecq21/TentParams.lean}{GoubaultLarrecq21/TentParams.lean}}\\*\nopagebreak
\begin{lstlisting}[style=leanbox,aboveskip=0pt,belowskip=0.5\baselineskip]
module

public import Mathlib

@[expose] public section

open scoped ENNReal BigOperators

namespace GoubaultLarrecq21

structure TentParams where
  b : ℝ
  a : ℝ
  K0 : ℝ
  hb : 0 < b
  ha : 0 < a
  hK0 : a * Real.exp (1 / b) ≤ K0

namespace TentParams

noncomputable def a1 (p : TentParams) : ℝ := p.a * Real.exp (1 / p.b)
noncomputable def K (p : TentParams) : ℝ := p.K0 * Real.exp (1 / p.b)

/-- **Subgoal** (TentParams): `a < a₁` since `a₁ = a · e^(1/b)`. -/
theorem a_lt_a1 (p : TentParams) : p.a < p.a1 := by
  dsimp [a1]
  refine (lt_mul_iff_one_lt_right p.ha).mpr ?_
  simpa using Real.one_lt_exp_iff.mpr (div_pos one_pos p.hb)
theorem a1_pos (p : TentParams) : 0 < p.a1 := lt_trans p.ha p.a_lt_a1
theorem K0_pos (p : TentParams) : 0 < p.K0 := lt_of_lt_of_le p.a1_pos p.hK0
theorem a_lt_K0 (p : TentParams) : p.a < p.K0 := lt_of_lt_of_le p.a_lt_a1 p.hK0
/-- **Subgoal** (TentParams): `K₀ < K` since `K = K₀ · e^(1/b)`. -/
theorem K0_lt_K (p : TentParams) : p.K0 < p.K := by
  dsimp [K]
  refine (lt_mul_iff_one_lt_right (K0_pos p)).mpr ?_
  simpa using Real.one_lt_exp_iff.mpr (div_pos one_pos p.hb)
theorem K_pos (p : TentParams) : 0 < p.K := lt_trans p.K0_pos p.K0_lt_K

end TentParams

end GoubaultLarrecq21
\end{lstlisting}

\subsection{\texorpdfstring{Rising log ramp \(w_+\)}{Rising log ramp w\_+}}\label{rising-log-ramp-w_}

Rising log ramp \(w_+\): zero below \(a\), \(b\log(x/a)\) up to \(a_1\), then identically \(1\).

Rising logarithmic ramp \(w_+\) on \(\mathbb{R}\) (Component 4).

\textbf{Definition} (\texttt{w\allowbreak{}Plus\allowbreak{}Real}). For tent parameters \(p=(b,a,K_0)\) and \(x\in\mathbb{R}\), \[w_+(x)\;:=\;
\begin{cases}
0 & \text{if }x\le a,\\
b\log(x/a) & \text{if }a<x\le a_1,\\
1 & \text{if }x>a_1.
\end{cases}\]

\textbf{Theorem} (\texttt{w\allowbreak{}Plus\allowbreak{}Real.\allowbreak{}b\_\allowbreak{}mul\_\allowbreak{}log\_\allowbreak{}a1\_\allowbreak{}a}). One has \(b\log(a_1/a)=1\).

\emph{Proof.} Substitute \(a_1=a\,e^{1/b}\) and simplify.

\textbf{Theorem} (\texttt{w\allowbreak{}Plus\allowbreak{}Real.\allowbreak{}continuous}). The map \(w_+\) is continuous on \(\mathbb{R}\).

\emph{Proof.} Glue the constant \(0\), the continuous logarithm on \([a,\infty)\), and the constant \(1\) across the frontiers \(x=a\) and \(x=a_1\), matching at \(a\) by \(\log 1=0\) and at \(a_1\) by the height identity above.

\textbf{Theorem} (\texttt{w\allowbreak{}Plus\allowbreak{}Real.\allowbreak{}nonneg}). Always \(0\le w_+(x)\).

\emph{Proof.} Casewise: zeros and ones are nonnegative; on the log interval one has \(x/a\ge 1\).

\textbf{Theorem} (\texttt{w\allowbreak{}Plus\allowbreak{}Real.\allowbreak{}le\_\allowbreak{}one}). Always \(w_+(x)\le 1\).

\emph{Proof.} On the log interval, \(\log(x/a)\le\log(a_1/a)\) since \(x\le a_1\), hence \(b\log(x/a)\le 1\).

\textbf{Theorem} (\texttt{w\allowbreak{}Plus\allowbreak{}Real.\allowbreak{}eq\_\allowbreak{}zero\_\allowbreak{}of\_\allowbreak{}le\_\allowbreak{}a}). If \(x\le a\) then \(w_+(x)=0\).

\emph{Proof.} First branch of the definition.

\textbf{Theorem} (\texttt{w\allowbreak{}Plus\allowbreak{}Real.\allowbreak{}eq\_\allowbreak{}log\_\allowbreak{}of\_\allowbreak{}mem\_\allowbreak{}Ioo}). If \(a<x\le a_1\) then \(w_+(x)=b\log(x/a)\).

\emph{Proof.} Second branch.

\textbf{Theorem} (\texttt{w\allowbreak{}Plus\allowbreak{}Real.\allowbreak{}eq\_\allowbreak{}one\_\allowbreak{}of\_\allowbreak{}gt\_\allowbreak{}a1} / \texttt{eq\_\allowbreak{}one\_\allowbreak{}of\_\allowbreak{}ge\_\allowbreak{}a1}). If \(a_1\le x\) then \(w_+(x)=1\) (at \(x=a_1\) by the height identity).

\emph{Proof.} Third branch, with the boundary case \(x=a_1\) reducing to \(b\log(a_1/a)=1\).

\textbf{Theorem} (\texttt{w\allowbreak{}Plus\allowbreak{}Real.\allowbreak{}min\_\allowbreak{}a1}). Always \(w_+(\min(x,a_1))=w_+(x)\).

\emph{Proof.} If \(x\le a_1\) there is nothing to prove; if \(x\ge a_1\) both sides equal \(1\).

\textbf{Theorem} (\texttt{w\allowbreak{}Plus\allowbreak{}Real.\allowbreak{}mono}). The map \(w_+\) is monotone on \(\mathbb{R}\).

\emph{Proof.} Case analysis on the three regimes; on the log interval use monotonicity of \(\log\).

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/goubault-larrecq-2-1/blob/main/GoubaultLarrecq21/wPlusReal.lean}{GoubaultLarrecq21/wPlusReal.lean}}\\*\nopagebreak


\subsection{\texorpdfstring{Antiderivative of \(w_+\)}{Antiderivative of w\_+}}\label{antiderivative-of-w_}

Antiderivative \(W_+\) of the rising ramp \(w_+\), with upper convexity bracket on \([0,a_1]\).

Closed-form antiderivative \(W_+(x)=\int_0^x w_+(s)\,ds\) on \(\mathbb{R}\) (Component 4).

\textbf{Definition} (\texttt{W\allowbreak{}Plus\allowbreak{}Real}). For tent parameters \(p\) and \(x\in\mathbb{R}\), \[W_+(x)\;:=\;
\begin{cases}
0 & \text{if }x\le a,\\
b\bigl(x\log(x/a)-x+a\bigr) & \text{if }a<x\le a_1,\\
x-b(a_1-a) & \text{if }x>a_1.
\end{cases}\]

\textbf{Theorem} (\texttt{W\allowbreak{}Plus\allowbreak{}Real.\allowbreak{}mul\_\allowbreak{}log\_\allowbreak{}div\_\allowbreak{}le\_\allowbreak{}sub}). If \(0<x,y\), then \(x\log(y/x)\le y-x\).

\emph{Proof.} Use \(\log u\le u-1\) at \(u=y/x>0\).

\textbf{Theorem} (\texttt{W\allowbreak{}Plus\allowbreak{}Real.\allowbreak{}W\allowbreak{}Plus\allowbreak{}Real\_\allowbreak{}at\_\allowbreak{}a1}). One has \(W_+(a_1)=a_1-b(a_1-a)\).

\emph{Proof.} Match the middle and right formulae at \(a_1\) via \(b\log(a_1/a)=1\).

\textbf{Theorem} (\texttt{W\allowbreak{}Plus\allowbreak{}Real.\allowbreak{}continuous}). The map \(W_+\) is continuous on \(\mathbb{R}\).

\emph{Proof.} Glue the three closed-form pieces across \(a\) and \(a_1\), matching by direct evaluation.

\textbf{Theorem} (\texttt{W\allowbreak{}Plus\allowbreak{}Real.\allowbreak{}eq\_\allowbreak{}zero\_\allowbreak{}of\_\allowbreak{}le\_\allowbreak{}a}). If \(x\le a\) then \(W_+(x)=0\).

\emph{Proof.} First branch.

\textbf{Theorem} (\texttt{W\allowbreak{}Plus\allowbreak{}Real.\allowbreak{}convex\_\allowbreak{}upper}). If \(0\le x\le y\le a_1\), then \[W_+(y)-W_+(x)\;\le\;w_+(y)\,(y-x).\]

\emph{Proof.} On regions below \(a\) both sides vanish or reduce to the elementary inequality \(x\log(y/x)\le y-x\) after expanding the closed forms; on the log interval the same inequality rearranges to the claimed bracket.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/goubault-larrecq-2-1/blob/main/GoubaultLarrecq21/WPlusReal.lean}{GoubaultLarrecq21/WPlusReal.lean}}\\*\nopagebreak


\subsection{\texorpdfstring{Two-sided log tent \(w\)}{Two-sided log tent w}}\label{two-sided-log-tent-w}

Two-sided log tent \(w\): rising \(w_+\) up to \(K_0\), descending \(b\log(K/x)\) on \([K_0,K]\), then zero.

Two-sided logarithmic tent \(w\) on \(\mathbb{R}\) (Component 4): rising limb of \(w_+\) up to \(K_0\), then descending log down to \(K\).

\textbf{Novelty / provenance.} Descending log limb on \([K_0,K]\) is absent from Xi--Shen--Zhao (mass \(\le 1\)); comparison only, not an absolute novelty claim.

\textbf{Definition} (\texttt{w\allowbreak{}Tent\allowbreak{}Real}). For tent parameters \(p\) and \(x\in\mathbb{R}\), \[w(x)\;:=\;
\begin{cases}
w_+(x) & \text{if }x\le K_0,\\
b\log(K/x) & \text{if }K_0<x\le K,\\
0 & \text{if }x>K.
\end{cases}\]

\textbf{Theorem} (\texttt{w\allowbreak{}Tent\allowbreak{}Real.\allowbreak{}a1\_\allowbreak{}le\_\allowbreak{}K0}). Always \(a_1\le K_0\).

\emph{Proof.} Part of the \texttt{Tent\allowbreak{}Params} package.

\textbf{Theorem} (\texttt{w\allowbreak{}Tent\allowbreak{}Real.\allowbreak{}b\_\allowbreak{}mul\_\allowbreak{}log\_\allowbreak{}K\_\allowbreak{}K0}). One has \(b\log(K/K_0)=1\).

\emph{Proof.} Substitute \(K=K_0\,e^{1/b}\).

\textbf{Theorem} (\texttt{w\allowbreak{}Tent\allowbreak{}Real.\allowbreak{}continuous}). The map \(w\) is continuous on \(\mathbb{R}\).

\emph{Proof.} Glue \(w_+\) on \((-\infty,K_0]\), the descending logarithm on \([K_0,K]\), and \(0\) beyond \(K\), matching at \(K_0\) by \(w_+(K_0)=1=b\log(K/K_0)\) and at \(K\) by \(\log 1=0\).

\textbf{Theorem} (\texttt{w\allowbreak{}Tent\allowbreak{}Real.\allowbreak{}nonneg} / \texttt{le\_\allowbreak{}one}). Always \(0\le w(x)\le 1\).

\emph{Proof.} Inherit from \(w_+\) on \((-\infty,K_0]\); on the descending limb use \(\log(K/x)\le\log(K/K_0)\).

\textbf{Theorem} (\texttt{w\allowbreak{}Tent\allowbreak{}Real.\allowbreak{}eq\_\allowbreak{}one\_\allowbreak{}of\_\allowbreak{}mem\_\allowbreak{}plateau}). If \(a_1\le x\le K_0\) then \(w(x)=1\).

\emph{Proof.} On \((-\infty,K_0]\) one has \(w=w_+\), and \(w_+\) is \(1\) past \(a_1\).

\textbf{Theorem} (\texttt{w\allowbreak{}Tent\allowbreak{}Real.\allowbreak{}eq\_\allowbreak{}w\allowbreak{}Plus\_\allowbreak{}of\_\allowbreak{}le\_\allowbreak{}K0}). If \(x\le K_0\) then \(w(x)=w_+(x)\).

\emph{Proof.} First branch.

\textbf{Theorem} (\texttt{w\allowbreak{}Tent\allowbreak{}Real.\allowbreak{}mono\_\allowbreak{}on\_\allowbreak{}Iic\_\allowbreak{}K0}). On \((-\infty,K_0]\), the tent is monotone.

\emph{Proof.} Reduce to monotonicity of \(w_+\).

\textbf{Theorem} (\texttt{w\allowbreak{}Tent\allowbreak{}Real.\allowbreak{}eq\_\allowbreak{}log\_\allowbreak{}on\_\allowbreak{}Icc}). If \(K_0\le x\le K\) then \(w(x)=b\log(K/x)\).

\emph{Proof.} Second branch (at \(x=K_0\) matching the height identity).

\textbf{Theorem} (\texttt{w\allowbreak{}Tent\allowbreak{}Real.\allowbreak{}eq\_\allowbreak{}zero\_\allowbreak{}of\_\allowbreak{}le\_\allowbreak{}a}). If \(x\le a\) then \(w(x)=0\).

\emph{Proof.} Then \(x\le K_0\) and \(w_+(x)=0\).

\textbf{Theorem} (\texttt{w\allowbreak{}Tent\allowbreak{}Real.\allowbreak{}eq\_\allowbreak{}zero\_\allowbreak{}of\_\allowbreak{}K\_\allowbreak{}le}). If \(K\le x\) then \(w(x)=0\).

\emph{Proof.} Third branch (including the boundary \(x=K\)).

\textbf{Theorem} (\texttt{w\allowbreak{}Tent\allowbreak{}Real.\allowbreak{}le\_\allowbreak{}w\allowbreak{}Plus}). Always \(w(x)\le w_+(x)\).

\emph{Proof.} Equality on \((-\infty,K_0]\); on the descending limb \(w\le 1=w_+\); beyond \(K\) use nonnegativity of \(w_+\).

\textbf{Theorem} (\texttt{w\allowbreak{}Tent\allowbreak{}Real.\allowbreak{}antitone\_\allowbreak{}on\_\allowbreak{}Ici\_\allowbreak{}K0}). On \([K_0,\infty)\), the tent is antitone.

\emph{Proof.} Beyond \(K\) the value is \(0\); on \([K_0,K]\) the map \(x\mapsto b\log(K/x)\) decreases as \(x\) increases.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/goubault-larrecq-2-1/blob/main/GoubaultLarrecq21/wTentReal.lean}{GoubaultLarrecq21/wTentReal.lean}}\\*\nopagebreak


\subsection{\texorpdfstring{Cross-profile buffer \(F_+\)}{Cross-profile buffer F\_+}}\label{cross-profile-buffer-f_}

Cross-profile buffer \(F_+(R,t)=u w_+(R)-W_+(u)\) with transport compensation and uniform caps.

Cross-profile buffer \(F_+\) on \(\mathbb{R}\times\mathbb{R}\) (Component 4), realized as \(u\,w_+(R)-W_+(u)\) with \(u=\min(\min(t,R),a_1)\).

\textbf{Definition} (\texttt{F\allowbreak{}Plus\allowbreak{}Real}). For tent parameters \(p\) and \(R,t\in\mathbb{R}\), \[F_+(R,t)\;:=\;u\,w_+(R)-W_+(u),\qquad u:=\min\bigl(\min(t,R),a_1\bigr).\] (This agrees with \(\int_0^{\min(t,R)}(w_+(R)-w_+(s))\,ds\) on the relevant nonnegative range.)

\textbf{Theorem} (\texttt{F\allowbreak{}Plus\allowbreak{}Real.\allowbreak{}continuous}). The map \((R,t)\mapsto F_+(R,t)\) is continuous on \(\mathbb{R}\times\mathbb{R}\).

\emph{Proof.} Continuous operations of \(\min\), multiplication, and subtraction of continuous \(w_+\) and \(W_+\).

\textbf{Theorem} (\texttt{F\allowbreak{}Plus\allowbreak{}Real.\allowbreak{}mono\_\allowbreak{}right}). If \(0\le R\), \(0\le t_1\le t_2\), then \(F_+(R,t_1)\le F_+(R,t_2)\).

\emph{Proof.} The truncated heights \(u_1\le u_2\le a_1\) and the convexity bracket \(W_+(u_2)-W_+(u_1)\le w_+(u_2)(u_2-u_1)\), combined with \(w_+(u_2)\le w_+(R)\), rearrange to the claim.

\textbf{Theorem} (\texttt{F\allowbreak{}Plus\allowbreak{}Real.\allowbreak{}mono\_\allowbreak{}left}). If \(0\le R_1\le R_2\) and \(0\le t\), then \(F_+(R_1,t)\le F_+(R_2,t)\).

\emph{Proof.} Similar convexity bookkeeping with the increase of \(w_+(R)\).

\textbf{Theorem} (\texttt{F\allowbreak{}Plus\allowbreak{}Real.\allowbreak{}nonneg}). If \(0\le R\) and \(0\le t\), then \(0\le F_+(R,t)\).

\emph{Proof.} \(F_+(R,0)=0\) and monotonicity in \(t\).

\textbf{Theorem} (\texttt{F\allowbreak{}Plus\allowbreak{}Real.\allowbreak{}le\_\allowbreak{}diag}). If \(0\le R\) and \(0\le t\), then \(F_+(R,t)\le F_+(R,R)\).

\emph{Proof.} If \(t\le R\) use mono-right; if \(t>R\) the truncated height depends only on \(R\).

\textbf{Theorem} (\texttt{F\allowbreak{}Plus\allowbreak{}Real.\allowbreak{}le\_\allowbreak{}cap}). If \(0\le R\) and \(0\le t\), then \(F_+(R,t)\le b(a_1-a)\).

\emph{Proof.} Reduce to the diagonal via \texttt{le\_\allowbreak{}diag}, then evaluate the three regimes \(R\le a\), \(a<R\le a_1\), and \(R>a_1\) by direct cancellation (the plateau case yields exactly \(b(a_1-a)\)).

\textbf{Theorem} (\texttt{F\allowbreak{}Plus\allowbreak{}Real.\allowbreak{}le\_\allowbreak{}b\_\allowbreak{}mul\_\allowbreak{}R}). If \(0\le R\) and \(0\le t\), then \(F_+(R,t)\le b R\).

\emph{Proof.} Same diagonal reduction; the exact identity \(a b\log(R/a)+\int_a^R b\log(R/s)\,ds=b(R-a)\) underlies the middle regime.

\textbf{Theorem} (\texttt{F\allowbreak{}Plus\allowbreak{}Real.\allowbreak{}eq\_\allowbreak{}zero\_\allowbreak{}of\_\allowbreak{}le\_\allowbreak{}a}). If \(0\le R\le a\) and \(0\le t\), then \(F_+(R,t)=0\).

\emph{Proof.} Then \(w_+(R)=0\) and the truncated height lies at most \(a\), so \(W_+\) vanishes too.

\textbf{Theorem} (\texttt{F\allowbreak{}Plus\allowbreak{}Real.\allowbreak{}cross\_\allowbreak{}transport}). If \(0\le t\), \(0\le q\), and \(t+q\le R\), then \[F_+(R,t+q)-F_+(R,t)\;\ge\; q\cdot\bigl(w(R)-w(t+q)\bigr)_+.\]

\emph{Proof.} If \(t+q>K_0\), then \(w\) is nonincreasing on \([K_0,\infty)\), so the positive part vanishes and mono-right gives a nonnegative left-hand side. If \(t+q\le K_0\) but \(t+q\ge a_1\), then \(w(t+q)=1\) and again the positive part vanishes. In the remaining regime \(t+q<a_1\), the truncated heights equal \(t\) and \(t+q\), and the convexity bracket yields a lower bound by \(q(w_+(R)-w_+(t+q))\), which dominates \(q(w(R)-w(t+q))\) via \(w\le w_+\).

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/goubault-larrecq-2-1/blob/main/GoubaultLarrecq21/FPlusReal.lean}{GoubaultLarrecq21/FPlusReal.lean}}\\*\nopagebreak


\subsection{Finite-level clamping}\label{finite-level-clamping}

Continuous monotone clamp \(\overline{\mathbb{R}}_+\to\mathbb{R}\) at a finite level \(C\).

Continuous monotone clamping \(\overline{\mathbb{R}}_+\to\mathbb{R}\) used to lift real tent functions to extended nonnegative reals.

\textbf{Definition} (\texttt{clamp}). For \(C\in\mathbb{R}\) and \(r\in\overline{\mathbb{R}}_+\), \[\operatorname{clamp}(C,r)\;:=\;\bigl(\min(r,\,C)\bigr)_{\mathbb{R}},\] interpreting \(\infty\mapsto C\) (more precisely: \(\operatorname{toReal}(\min(r,\operatorname{ofReal}C))\)).

\textbf{Theorem} (\texttt{clamp.\allowbreak{}nonneg}). Always \(0\le\operatorname{clamp}(C,r)\).

\emph{Proof.} Nonnegativity of \(\operatorname{toReal}\) on \(\overline{\mathbb{R}}_+\).

\textbf{Theorem} (\texttt{clamp.\allowbreak{}mono}). For fixed \(C\), the map \(r\mapsto\operatorname{clamp}(C,r)\) is monotone.

\emph{Proof.} \(\min(-,C)\) is monotone and \(\operatorname{toReal}\) preserves order away from \(\infty\).

\textbf{Theorem} (\texttt{clamp.\allowbreak{}continuous}). For fixed \(C\), clamping is continuous on \(\overline{\mathbb{R}}_+\).

\emph{Proof.} Continuity of \(\min(-,C)\) composed with continuity of \(\operatorname{toReal}\) on a neighbourhood of the (always finite) value \(\min(r,C)\).

\textbf{Theorem} (\texttt{clamp.\allowbreak{}clamp\_\allowbreak{}eq\_\allowbreak{}of\_\allowbreak{}of\allowbreak{}Real\_\allowbreak{}le}). If \(0\le C\) and \(\operatorname{ofReal}C\le r\), then \(\operatorname{clamp}(C,r)=C\).

\emph{Proof.} The minimum equals \(\operatorname{ofReal}C\), whose realification is \(C\).

\textbf{Theorem} (\texttt{clamp.\allowbreak{}of\allowbreak{}Real}). If \(0\le C\) and \(0\le x\), then \(\operatorname{clamp}(C,\operatorname{ofReal}x)=\min(x,C)\).

\emph{Proof.} Case analysis on \(x\le C\) versus \(C\le x\).

\textbf{Theorem} (\texttt{clamp.\allowbreak{}le\_\allowbreak{}of\_\allowbreak{}le\_\allowbreak{}of\allowbreak{}Real}). If \(0\le x\) and \(r\le\operatorname{ofReal}x\), then \(\operatorname{clamp}(C,r)\le x\).

\emph{Proof.} \(\min(r,C)\le r\le\operatorname{ofReal}x\), and \(\operatorname{toReal}\) is monotone on finite elements.

\textbf{Theorem} (\texttt{clamp.\allowbreak{}of\allowbreak{}Real\_\allowbreak{}le}). Always \(\operatorname{ofReal}(\operatorname{clamp}(C,r))\le r\).

\emph{Proof.} \(\operatorname{ofReal}(\operatorname{toReal}(\min(r,C)))=\min(r,C)\le r\) when the minimum is finite.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/goubault-larrecq-2-1/blob/main/GoubaultLarrecq21/clamp.lean}{GoubaultLarrecq21/clamp.lean}}\\*\nopagebreak


\subsection{\texorpdfstring{Lifted tent \(w\)}{Lifted tent w}}\label{lifted-tent-w}

Extended two-sided tent \(w\) on \(\overline{\mathbb{R}}_+\) via clamping at \(K\).

Lifted two-sided tent \(w\) on \(\overline{\mathbb{R}}_+\) (Component 4).

\textbf{Definition} (\texttt{w\allowbreak{}Tent}). For tent parameters \(p\) and \(r\in\overline{\mathbb{R}}_+\), \[w(r)\;:=\;w^{\mathbb{R}}\bigl(\operatorname{clamp}(K,r)\bigr).\]

\textbf{Theorem} (\texttt{w\allowbreak{}Tent.\allowbreak{}nonneg} / \texttt{le\_\allowbreak{}one}). Always \(0\le w(r)\le 1\).

\emph{Proof.} Inherit from \texttt{w\allowbreak{}Tent\allowbreak{}Real}.

\textbf{Theorem} (\texttt{w\allowbreak{}Tent.\allowbreak{}continuous}). The map \(w\) is continuous on \(\overline{\mathbb{R}}_+\).

\emph{Proof.} Composition of continuous \texttt{clamp} and continuous \texttt{w\allowbreak{}Tent\allowbreak{}Real}.

\textbf{Theorem} (\texttt{w\allowbreak{}Tent.\allowbreak{}eq\_\allowbreak{}zero\_\allowbreak{}of\_\allowbreak{}of\allowbreak{}Real\_\allowbreak{}K\_\allowbreak{}le}). If \(\operatorname{ofReal}K\le r\), then \(w(r)=0\).

\emph{Proof.} Clamping saturates at \(K\), where \(w^{\mathbb{R}}=0\) (including the case \(r=\infty\)).

\textbf{Theorem} (\texttt{w\allowbreak{}Tent.\allowbreak{}eq\_\allowbreak{}one\_\allowbreak{}on\_\allowbreak{}plateau}). If \(\operatorname{ofReal}a_1\le r\le\operatorname{ofReal}K_0\), then \(w(r)=1\).

\emph{Proof.} On this range clamping at \(K\) is the identity with the realification of \(r\), and \texttt{w\allowbreak{}Tent\allowbreak{}Real} is identically \(1\) on \([a_1,K_0]\).

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/goubault-larrecq-2-1/blob/main/GoubaultLarrecq21/wTent.lean}{GoubaultLarrecq21/wTent.lean}}\\*\nopagebreak


\subsection{\texorpdfstring{Lifted buffer \(F_+\)}{Lifted buffer F\_+}}\label{lifted-buffer-f_}

Extended cross-profile buffer \(F_+\) on \(\overline{\mathbb{R}}_+^2\) with transport compensation and caps.

Lifted cross-profile buffer \(F_+\) on \(\overline{\mathbb{R}}_+\times\overline{\mathbb{R}}_+\) (Component 4).

\textbf{Definition} (\texttt{F\allowbreak{}Plus}). For tent parameters \(p\) and \(R,t\in\overline{\mathbb{R}}_+\), \[F_+(R,t)\;:=\;F_+^{\mathbb{R}}\bigl(\operatorname{clamp}(a_1,R),\,\operatorname{clamp}(a_1,t)\bigr).\]

\textbf{Theorem} (\texttt{F\allowbreak{}Plus.\allowbreak{}mono}). If \(R_1\le R_2\) and \(t_1\le t_2\) in \(\overline{\mathbb{R}}_+\), then \(F_+(R_1,t_1)\le F_+(R_2,t_2)\).

\emph{Proof.} Clamping is monotone; compose with left- and right-monotonicity of \texttt{F\allowbreak{}Plus\allowbreak{}Real}.

\textbf{Theorem} (\texttt{F\allowbreak{}Plus.\allowbreak{}bound}). For all \(R,t\in\overline{\mathbb{R}}_+\), \[0\le F_+(R,t)\;\le\; b(a_1-a)\qquad\text{and}\qquad \operatorname{ofReal}(F_+(R,t))\;\le\;(\operatorname{ofReal}b)\cdot R.\]

\emph{Proof.} Nonnegativity and the uniform cap from \texttt{F\allowbreak{}Plus\allowbreak{}Real}; the linear bound uses \texttt{F\allowbreak{}Plus\allowbreak{}Real.\allowbreak{}le\_\allowbreak{}b\_\allowbreak{}mul\_\allowbreak{}R} together with \(\operatorname{ofReal}(\operatorname{clamp}(a_1,R))\le R\).

\textbf{Theorem} (\texttt{F\allowbreak{}Plus.\allowbreak{}cross\_\allowbreak{}transport\_\allowbreak{}comp}). If \(0\le t\), \(0\le q\), and \(t+q\le R\) as reals, then \[F_+(\operatorname{ofReal}R,\,\operatorname{ofReal}(t+q))-F_+(\operatorname{ofReal}R,\,\operatorname{ofReal}t)
\;\ge\; q\cdot\bigl(w(\operatorname{ofReal}R)-w(\operatorname{ofReal}(t+q))\bigr)_+.\]

\emph{Proof.} Reduce clamps to \(\min(-,a_1)\) and \(\min(-,K)\) via \texttt{clamp.\allowbreak{}of\allowbreak{}Real}, unwind the plateau identities \(F_+^{\mathbb{R}}(\min(R,a_1),\min(s,a_1))=F_+^{\mathbb{R}}(R,s)\) and \(w^{\mathbb{R}}(\min(x,K))=w^{\mathbb{R}}(x)\), and apply \texttt{F\allowbreak{}Plus\allowbreak{}Real.\allowbreak{}cross\_\allowbreak{}transport}.

\textbf{Theorem} (\texttt{F\allowbreak{}Plus.\allowbreak{}continuous}). The map \((R,t)\mapsto F_+(R,t)\) is continuous on \(\overline{\mathbb{R}}_+\times\overline{\mathbb{R}}_+\).

\emph{Proof.} Composition of continuous clamping in each coordinate with continuous \texttt{F\allowbreak{}Plus\allowbreak{}Real}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/goubault-larrecq-2-1/blob/main/GoubaultLarrecq21/FPlus.lean}{GoubaultLarrecq21/FPlus.lean}}\\*\nopagebreak


\subsection{\texorpdfstring{Damping parameter \(\eta\)}{Damping parameter \textbackslash eta}}\label{damping-parameter-eta}

Damping \(\eta=|R|^2 b\), with positivity of \(1-\eta\) and \(1-\eta^2\) when \(\eta<1/2\).

Damping parameter \(\eta=n^2 b\) built from the profile range cardinality and the tent slope (Component 4 / Layer 5.2 interface).

\textbf{Definition} (\texttt{eta}). Given profile data \(P\) and tent parameters \(p\), \[\eta(P,p)\;:=\;\lvert R\rvert^2\cdot b.\]

\textbf{Theorem} (\texttt{eta.\allowbreak{}nonneg}). Always \(0\le\eta\).

\emph{Proof.} Squares are nonnegative and \(b>0\).

\textbf{Theorem} (\texttt{eta.\allowbreak{}pos\_\allowbreak{}of\_\allowbreak{}nonempty}). If \(R\) is nonempty, then \(0<\eta\).

\emph{Proof.} Both \(\lvert R\rvert>0\) and \(b>0\).

\textbf{Theorem} (\texttt{eta.\allowbreak{}one\_\allowbreak{}sub\_\allowbreak{}pos}). If \(\eta<1/2\), then \(0<1-\eta\).

\emph{Proof.} Immediate from \(\eta<1/2<1\).

\textbf{Theorem} (\texttt{eta.\allowbreak{}one\_\allowbreak{}sub\_\allowbreak{}sq\_\allowbreak{}pos}). If \(\eta<1/2\), then \(0<1-\eta^2\).

\emph{Proof.} Nonnegativity of \(\eta\) and \(\eta<1/2\) force \(\eta^2<1/4<1\).

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/goubault-larrecq-2-1/blob/main/GoubaultLarrecq21/eta.lean}{GoubaultLarrecq21/eta.lean}}\\*\nopagebreak
\begin{lstlisting}[style=leanbox,aboveskip=0pt,belowskip=0.5\baselineskip]
module

public import GoubaultLarrecq21.ProfileData
public import GoubaultLarrecq21.TentParams

@[expose] public section

open scoped ENNReal BigOperators

namespace GoubaultLarrecq21

/-- Damping parameter `η = |R|² · b` (passs1 Layer 5.2). -/
def eta {D : Type*} [Dcpo D] {f : D → D} (P : ProfileData f) (p : TentParams) : ℝ :=
  (P.R.card : ℝ) ^ 2 * p.b

namespace eta

/-- **Subgoal** (eta): nonnegativity (passs1 `eta_nonneg`). -/
theorem nonneg {D : Type*} [Dcpo D] {f : D → D} (P : ProfileData f) (p : TentParams) :
    0 ≤ eta P p :=
  mul_nonneg (sq_nonneg _) (le_of_lt p.hb)

/-- **Subgoal** (eta): positivity when `R` is nonempty (passs1 `eta_pos_of_nonempty`). -/
theorem pos_of_nonempty {D : Type*} [Dcpo D] {f : D → D} (P : ProfileData f) (p : TentParams)
    (hne : P.R.Nonempty) : 0 < eta P p := by
  unfold eta
  have hcard : (0 : ℝ) < (P.R.card : ℝ) := Nat.cast_pos.mpr hne.card_pos
  exact mul_pos (sq_pos_of_pos hcard) p.hb

/-- **Subgoal** (eta): `1 - η > 0` when `η < 1/2` (passs1 `one_sub_eta_pos`). -/
theorem one_sub_pos {D : Type*} [Dcpo D] {f : D → D} (P : ProfileData f) (p : TentParams)
    (hEta : eta P p < 1 / 2) : 0 < 1 - eta P p := by linarith

/-- **Subgoal** (eta): `1 - η² > 0` when `η < 1/2` (passs1 `one_sub_eta_sq_pos`). -/
theorem one_sub_sq_pos {D : Type*} [Dcpo D] {f : D → D} (P : ProfileData f) (p : TentParams)
    (hEta : eta P p < 1 / 2) : 0 < 1 - (eta P p) ^ 2 := by
  have h0 : 0 ≤ eta P p := nonneg P p
  nlinarith

end eta

end GoubaultLarrecq21
\end{lstlisting}

\subsection{\texorpdfstring{Self-taper buffer \(\psi\)}{Self-taper buffer \textbackslash psi}}\label{self-taper-buffer-psi}

Self-taper \(\psi(x)=b\min((x-K_0)_+,K-K_0)\) with compensation \(\psi(r')-\psi(r)\ge r(w(r)-w(r'))_+\).

Self-taper buffer \(\psi\) on \(\mathbb{R}\) (Component 4), compensating the descending limb of the tent.

\textbf{Novelty / provenance.} Self-taper \(\psi\) is absent from the mass-\(\le 1\) Xi--Shen--Zhao development; comparison only, not an absolute novelty claim.

\textbf{Definition} (\texttt{psi\allowbreak{}Real}). For tent parameters \(p\) and \(x\in\mathbb{R}\), \[\psi(x)\;:=\;b\cdot\min\bigl((x-K_0)_+,\,K-K_0\bigr).\]

\textbf{Theorem} (\texttt{psi\allowbreak{}Real.\allowbreak{}nonneg}). Always \(0\le\psi(x)\).

\emph{Proof.} Both \(b>0\) and the truncated positive part are nonnegative.

\textbf{Theorem} (\texttt{psi\allowbreak{}Real.\allowbreak{}eq\_\allowbreak{}zero\_\allowbreak{}of\_\allowbreak{}le\_\allowbreak{}K0}). If \(x\le K_0\) then \(\psi(x)=0\).

\emph{Proof.} The positive part \((x-K_0)_+\) vanishes.

\textbf{Theorem} (\texttt{psi\allowbreak{}Real.\allowbreak{}eq\_\allowbreak{}cap\_\allowbreak{}of\_\allowbreak{}K\_\allowbreak{}le}). If \(K\le x\) then \(\psi(x)=b(K-K_0)\).

\emph{Proof.} The minimum saturates at \(K-K_0\).

\textbf{Theorem} (\texttt{psi\allowbreak{}Real.\allowbreak{}eq\_\allowbreak{}of\_\allowbreak{}Icc}). If \(K_0\le x\le K\) then \(\psi(x)=b(x-K_0)\).

\emph{Proof.} The positive part equals \(x-K_0\) and does not yet hit the cap.

\textbf{Theorem} (\texttt{psi\allowbreak{}Real.\allowbreak{}le\_\allowbreak{}cap}). Always \(\psi(x)\le b(K-K_0)\).

\emph{Proof.} The inner minimum is at most \(K-K_0\).

\textbf{Theorem} (\texttt{psi\allowbreak{}Real.\allowbreak{}le\_\allowbreak{}b\_\allowbreak{}mul}). If \(0\le x\) then \(\psi(x)\le b x\).

\emph{Proof.} Case analysis on \(x\le K_0\), \(K_0\le x\le K\), and \(x\ge K\).

\textbf{Theorem} (\texttt{psi\allowbreak{}Real.\allowbreak{}mono}). The map \(\psi\) is monotone on \(\mathbb{R}\).

\emph{Proof.} The maps \(x\mapsto(x-K_0)_+\) and \(\min(-,K-K_0)\) are monotone.

\textbf{Theorem} (\texttt{psi\allowbreak{}Real.\allowbreak{}continuous}). The map \(\psi\) is continuous on \(\mathbb{R}\).

\emph{Proof.} Continuity of \(\max\), \(\min\), and scaling.

\textbf{Theorem} (\texttt{psi\allowbreak{}Real.\allowbreak{}self\_\allowbreak{}taper}). If \(0\le r\le r'\), then \[\psi(r')-\psi(r)\;\ge\; r\cdot\bigl(w(r)-w(r')\bigr)_+.\]

\emph{Proof.} If \(w\) does not drop, the right-hand side vanishes and monotonicity of \(\psi\) finishes. If \(w\) drops, necessarily \(r<K\) and \(K_0<r'\). Setting \(s_1:=\max(r,K_0)\) and \(s_2:=\min(r',K)\), one has \(\psi(r')-\psi(r)=b(s_2-s_1)\) and \(w(r)-w(r')\le b\log(s_2/s_1)\). The elementary inequality \(s_1\log(s_2/s_1)\le s_2-s_1\) then yields \(r\cdot(w(r)-w(r'))\le b(s_2-s_1)\).

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/goubault-larrecq-2-1/blob/main/GoubaultLarrecq21/psiReal.lean}{GoubaultLarrecq21/psiReal.lean}}\\*\nopagebreak


\subsection{\texorpdfstring{Lifted buffer \(\psi\)}{Lifted buffer \textbackslash psi}}\label{lifted-buffer-psi}

Extended self-taper \(\psi\) on \(\overline{\mathbb{R}}_+\), with vanishing of \(w\), \(\psi\), and \(F_+\) below \(a\).

Lifted self-taper buffer \(\psi\) on \(\overline{\mathbb{R}}_+\), together with the vanishing package below the lower cutoff \(a\) (Component 4).

\textbf{Definition} (\texttt{psi\allowbreak{}Buf}). For tent parameters \(p\) and \(r\in\overline{\mathbb{R}}_+\), \[\psi(r)\;:=\;\psi^{\mathbb{R}}\bigl(\operatorname{clamp}(K,r)\bigr).\]

\textbf{Theorem} (\texttt{psi\allowbreak{}Buf.\allowbreak{}bound}). For every \(r\in\overline{\mathbb{R}}_+\), \[0\le\psi(r)\;\le\; b(K-K_0)\qquad\text{and}\qquad \operatorname{ofReal}(\psi(r))\;\le\;(\operatorname{ofReal}b)\cdot r.\]

\emph{Proof.} Cap and nonnegativity from \texttt{psi\allowbreak{}Real}; the linear bound uses \texttt{psi\allowbreak{}Real.\allowbreak{}le\_\allowbreak{}b\_\allowbreak{}mul} and \(\operatorname{ofReal}(\operatorname{clamp}(K,r))\le r\).

\textbf{Theorem} (\texttt{psi\allowbreak{}Buf.\allowbreak{}self\_\allowbreak{}taper\_\allowbreak{}comp}). If \(0\le r\le r'\) as reals, then \[\psi(\operatorname{ofReal}r')-\psi(\operatorname{ofReal}r)\;\ge\; r\cdot\bigl(w(\operatorname{ofReal}r)-w(\operatorname{ofReal}r')\bigr)_+.\]

\emph{Proof.} Reduce clamps via \texttt{clamp.\allowbreak{}of\allowbreak{}Real}, unwind \(\psi^{\mathbb{R}}(\min(x,K))=\psi^{\mathbb{R}}(x)\) and \(w^{\mathbb{R}}(\min(x,K))=w^{\mathbb{R}}(x)\), and apply \texttt{psi\allowbreak{}Real.\allowbreak{}self\_\allowbreak{}taper}.

\textbf{Theorem} (\texttt{psi\allowbreak{}Buf.\allowbreak{}continuous}). The map \(\psi\) is continuous on \(\overline{\mathbb{R}}_+\).

\emph{Proof.} Composition of continuous \texttt{clamp} and continuous \texttt{psi\allowbreak{}Real}.

\textbf{Theorem} (\texttt{psi\allowbreak{}Buf.\allowbreak{}mono}). The map \(\psi\) is monotone on \(\overline{\mathbb{R}}_+\).

\emph{Proof.} Composition of monotone \texttt{clamp} and monotone \texttt{psi\allowbreak{}Real}.

\textbf{Theorem} (\texttt{Tent\allowbreak{}Params.\allowbreak{}zero\_\allowbreak{}le\_\allowbreak{}a\_\allowbreak{}vanishes}). If \(r\le\operatorname{ofReal}a\), then for every \(t\in\overline{\mathbb{R}}_+\) one has \[w(r)=0,\qquad \psi(r)=0,\qquad F_+(r,t)=0.\]

\emph{Proof.} Clamping at \(K\) (resp.~\(a_1\)) yields a real \(\le a\) (resp.~\(\le a\)), so the real vanishing lemmas for \(w\), \(\psi\), and \(F_+\) apply.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/goubault-larrecq-2-1/blob/main/GoubaultLarrecq21/psiBuf.lean}{GoubaultLarrecq21/psiBuf.lean}}\\*\nopagebreak


\subsection{\texorpdfstring{Lifted ramp \(w_+\)}{Lifted ramp w\_+}}\label{lifted-ramp-w_}

Extended rising ramp \(w_+\) on \(\overline{\mathbb{R}}_+\) via clamping at \(a_1\).

Lifted rising ramp \(w_+\) on \(\overline{\mathbb{R}}_+\) (Component 4).

\textbf{Definition} (\texttt{w\allowbreak{}Plus}). For tent parameters \(p\) and \(r\in\overline{\mathbb{R}}_+\), \[w_+(r)\;:=\;w^{\mathbb{R}}_+\bigl(\operatorname{clamp}(a_1,r)\bigr).\]

\textbf{Theorem} (\texttt{w\allowbreak{}Plus.\allowbreak{}nonneg} / \texttt{le\_\allowbreak{}one}). Always \(0\le w_+(r)\le 1\).

\emph{Proof.} Inherit from \texttt{w\allowbreak{}Plus\allowbreak{}Real}.

\textbf{Theorem} (\texttt{w\allowbreak{}Plus.\allowbreak{}continuous}). The map \(w_+\) is continuous on \(\overline{\mathbb{R}}_+\).

\emph{Proof.} Composition of continuous \texttt{clamp} and continuous \texttt{w\allowbreak{}Plus\allowbreak{}Real}.

\textbf{Theorem} (\texttt{w\allowbreak{}Plus.\allowbreak{}eq\_\allowbreak{}one\_\allowbreak{}on\_\allowbreak{}plateau}). If \(\operatorname{ofReal}a_1\le r\), then \(w_+(r)=1\).

\emph{Proof.} Clamping saturates at \(a_1\), where \(w^{\mathbb{R}}_+=1\).

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/goubault-larrecq-2-1/blob/main/GoubaultLarrecq21/wPlus.lean}{GoubaultLarrecq21/wPlus.lean}}\\*\nopagebreak
\begin{lstlisting}[style=leanbox,aboveskip=0pt,belowskip=0.5\baselineskip]
module

public import GoubaultLarrecq21.clamp
public import GoubaultLarrecq21.wPlusReal

@[expose] public section

open scoped ENNReal BigOperators Topology

namespace GoubaultLarrecq21

/-- Lifted ramp `w_+` on `ℝ≥0∞` (passs1 Layer 4.5). -/
noncomputable def wPlus (p : TentParams) (r : ℝ≥0∞) : ℝ :=
  wPlusReal p (clamp p.a1 r)

namespace wPlus

theorem nonneg (p : TentParams) (r : ℝ≥0∞) : 0 ≤ wPlus p r := by
  unfold wPlus
  exact wPlusReal.nonneg p _

theorem le_one (p : TentParams) (r : ℝ≥0∞) : wPlus p r ≤ 1 := by
  unfold wPlus
  exact wPlusReal.le_one p _

/-- **Subgoal** (wPlus): continuity on `ℝ≥0∞`. -/
theorem continuous (p : TentParams) : Continuous (wPlus p) :=
  (wPlusReal.continuous p).comp (clamp.continuous p.a1)

/-- **Subgoal** (wPlus): unit value on the plateau `r ≥ a₁`. -/
theorem eq_one_on_plateau (p : TentParams) {r : ℝ≥0∞} (hr : ENNReal.ofReal p.a1 ≤ r) :
    wPlus p r = 1 := by
  unfold wPlus
  rw [clamp.clamp_eq_of_ofReal_le (le_of_lt p.a1_pos) hr]
  exact wPlusReal.eq_one_of_ge_a1 p (le_rfl : p.a1 ≤ p.a1)

end wPlus

end GoubaultLarrecq21
\end{lstlisting}

\clearpage
\section{\texorpdfstring{Act 4: The operator \(Q\)}{Act 4: The operator Q}}\label{act-4-the-operator-q}

Assemble the approximating operator \(Q\); prove capacity and finite separation; prove Scott continuity via elementary transport and buffer compensation. Strategy overlaps Xi--Shen--Zhao for mass \(\le 1\); infinite-mass cutoffs and \(\psi\)-compensation are part of the extended construction.

\begin{figure}[H]
\centering
\includegraphics[width=0.92\linewidth,height=0.85\textheight,keepaspectratio]{figures/Writeup-Act4-1776e22094.png}
\caption{Module dependencies within Act 4: The operator \(Q\): arrows point from a prerequisite module to the module that imports it; edges implied by longer paths may still appear.}
\end{figure}

Subsections follow Lean import order within this chapter.

\subsection{Active profile sets}\label{active-profile-sets}

Active profiles \(\{S\in R:h_S\in U\}\) and their upward closure, used to telescope capacity bounds for \(Q\) and \(\tau\).

Profiles whose anchor lies in a Scott-open \(U\) (passs1 Layer 5.3). Writing \(J:=\{S\in R:h_S\in U\}\), one forms the upward closure \(W:=\uparrow J\cap R\) and the Scott-open preimage \(UW:=k^{-1}(W)\subseteq U\), so that telescoping \(\sum_{S\in J}\beta_S\le\mu(UW)\le\mu(U)\) is available for capacity estimates.

\textbf{Definition} (\texttt{active\allowbreak{}Profiles}). \[\mathrm{activeProfiles}(P,U)
:=
\bigl\{S\in R:h_S\in U\bigr\}.\]

\textbf{Theorem} (\texttt{mem\_\allowbreak{}iff}). \(S\in\mathrm{activeProfiles}(P,U)\) if and only if \(S\in R\) and \(h_S\in U\).

\emph{Proof.} Unpack the \texttt{filter}/\texttt{image} construction on the subtype attachment of \(R\).

\textbf{Theorem} (\texttt{upper\allowbreak{}Closure\_\allowbreak{}props}). There exist a finite upper set \(W\subseteq R\) and a Scott-open \(UW\) such that \begin{align*}
\mathrm{activeProfiles}(P,U)&\subseteq W\subseteq R,\\
W&\text{ is upward closed in }R,\\
UW&=k^{-1}(W)\subseteq U,\\
\forall\,S\in\mathrm{activeProfiles}(P,U),\quad A_S&\subseteq UW.
\end{align*}

\emph{Proof.} Take \(W:=\{T\in R:\exists S\in J,\,S\subseteq T\}\) with \(J:=\mathrm{activeProfiles}(P,U)\), and take \(UW\) to be the Scott-open whose carrier is \(k^{-1}(W)\) (upper set by monotonicity of \(k\); Scott-open by attainment of profiles along directed suprema). Membership \(J\subseteq W\subseteq R\) and upward closure are immediate. If \(x\in UW\), some \(S_0\in J\) satisfies \(S_0\subseteq k(x)\), whence upper domination gives \(h_{S_0}\le x\) and thus \(x\in U\). Finally \(A_S=k^{-1}(\uparrow S)\) lands in \(UW\) for each \(S\in J\).

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/goubault-larrecq-2-1/blob/main/GoubaultLarrecq21/activeProfiles.lean}{GoubaultLarrecq21/activeProfiles.lean}}\\*\nopagebreak


\subsection{\texorpdfstring{Buffer coefficients \(\kappa_S\)}{Buffer coefficients \textbackslash kappa\_S}}\label{buffer-coefficients-kappa_s}

Buffer coefficient \(\kappa_S(\mu)=(1-\eta)\bigl(\psi(r_S)+\sum_{S\subset T}F_+(r_S,r_T)\bigr)\) with nonnegativity, linear and uniform caps, and vanishing below the floor \(a\).

Buffer coefficient \(\kappa_S(\mu)\) (passs1 Layer 5.2). Fix profile data \(P\) for a finitely separated map \(f\), tent parameters \(p\), a continuous valuation \(\mu\), and a profile \(S\). Writing \(r_S:=\mu(A_S)\), \(\eta:=\eta(P,p)\), and summing over strictly larger profiles \(T\supset S\) in the finite range \(R\), one sets \[\kappa_S(\mu)
:=
(1-\eta)\Biggl(
\psi(r_S)
+
\sum_{\substack{T\in R\\ S\subset T}}
F_+(r_S,r_T)
\Biggr).\] This is the integrated self-taper / ascending-buffer mass later attached as a Dirac at the anchor \(h_S\).

\textbf{Definition} (\texttt{kappa}). With data as above, \[\kappa(P,p,\mu,S)
:=
(1-\eta(P,p))\Biggl(
\psi_{\mathrm{Buf}}(p,\mu(A_S))
+
\sum_{T\in R\cap\{T:S\subset T\}}
F_+(p,\mu(A_S),\mu(A_T))
\Biggr)\in\mathbb{R}.\]

\textbf{Theorem} (\texttt{nonneg}). Assume \(\eta(P,p)<\tfrac12\). Then \(\kappa(P,p,\mu,S)\ge 0\) for every \(\mu\) and every \(S\).

\emph{Proof.} The factor \(1-\eta\) is positive by the half-eta bound. Both \(\psi_{\mathrm{Buf}}\) and each \(F_+\) are nonnegative by the Component\textasciitilde4 buffer bounds, so the inner sum and the product are nonnegative.

\textbf{Theorem} (\texttt{le\_\allowbreak{}linear}). Assume \(\eta<\tfrac12\) and \(S\in R\). Then \[\mathrm{ofReal}\bigl(\kappa(P,p,\mu,S)\bigr)
\le
\mathrm{ofReal}\bigl((1-\eta)\,|R|\,b\bigr)\cdot\mu(A_S)\] in \(\overline{\mathbb{R}}_+\).

\emph{Proof.} Write \(r:=\mu(A_S)\) and \(J:=\{T\in R:S\subset T\}\). Component\textasciitilde4 supplies \(\mathrm{ofReal}(\psi(r))\le\mathrm{ofReal}(b)\cdot r\) and likewise for each \(F_+\)-summand. Summing over \(J\) and using \(1+|J|\le|R|\) (since \(S\notin J\)) yields an inner bound \(\mathrm{ofReal}(|R|b)\cdot r\). Multiplying by the nonnegative factor \(1-\eta\) gives the claim.

\textbf{Theorem} (\texttt{le\_\allowbreak{}cap}). Assume \(\eta<\tfrac12\). Then for every \(\mu\) and \(S\), \[\kappa(P,p,\mu,S)
\le
(1-\eta)\Bigl(b(K-K_0)+|R|\,b(a_1-a)\Bigr).\]

\emph{Proof.} The self-taper is at most \(b(K-K_0)\) and each \(F_+\) is at most \(b(a_1-a)\), so the \(J\)-sum is at most \(|R|\,b(a_1-a)\). Multiply by \(1-\eta\).

\textbf{Theorem} (\texttt{eq\_\allowbreak{}zero\_\allowbreak{}of\_\allowbreak{}le\_\allowbreak{}a}). If \(\mu(A_S)\le\mathrm{ofReal}(a)\), then \(\kappa(P,p,\mu,S)=0\).

\emph{Proof.} Tent vanishing below the floor \(a\) forces \(\psi_{\mathrm{Buf}}(p,\mu(A_S))=0\) and \(F_+(p,\mu(A_S),\mu(A_T))=0\) for every \(T\), so the whole expression collapses.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/goubault-larrecq-2-1/blob/main/GoubaultLarrecq21/kappa.lean}{GoubaultLarrecq21/kappa.lean}}\\*\nopagebreak


\subsection{Raw anchor coefficients}\label{raw-anchor-coefficients}

Raw anchor mass coefficient \((1-\eta)w(r_S)\beta_S\), truncated to zero when \(r_S\ge K\), with nonnegativity, \(\beta\)- and \(K\)-caps, and vanishing below \(a\).

Raw anchor mass coefficient \((1-\eta)\,w(r_S)\,\beta_S\) (passs1 Layer 5.2). Here \(\beta_S:=\mu(A_S)-\mu(B_S)\) is the cell mass, and the coefficient is killed whenever the open mass \(r_S=\mu(A_S)\) meets or exceeds the upper cutoff \(K\).

\textbf{Definition} (\texttt{raw\allowbreak{}Coeff}). \[
\mathrm{rawCoeff}(P,p,\mu,S)
:=
\begin{cases}
(1-\eta)\,w(r_S)\,(\mu(A_S)-\mu(B_S)).\mathrm{toReal}
& \text{if }r_S < \mathrm{ofReal}(K),\\
0 & \text{otherwise.}
\end{cases}
\]

\textbf{Theorem} (\texttt{nonneg}). If \(\eta<\tfrac12\), then \(\mathrm{rawCoeff}(P,p,\mu,S)\ge 0\).

\emph{Proof.} Below the cutoff one has \(1-\eta>0\), \(w\ge 0\), and \((\mu(A_S)-\mu(B_S)).\mathrm{toReal}\ge 0\) by monotonicity \(B_S\subseteq A_S\). Above the cutoff the value is identically zero.

\textbf{Theorem} (\texttt{le\_\allowbreak{}beta}). If \(\eta<\tfrac12\), then \[\mathrm{ofReal}(\mathrm{rawCoeff})
\le
\mathrm{ofReal}(1-\eta)\cdot\bigl(\mu(A_S)-\mu(B_S)\bigr).\]

\emph{Proof.} Use \(w\le 1\) to drop the weight, rewrite the real cell mass via \(\mathrm{ofReal}\circ\mathrm{toReal}\) (finite because \(r_S<K\)), and compare.

\textbf{Theorem} (\texttt{le\_\allowbreak{}cap}). If \(\eta<\tfrac12\), then \(\mathrm{rawCoeff}(P,p,\mu,S)\le(1-\eta)K\).

\emph{Proof.} Below the cutoff, \(w\le 1\) and the real cell mass is at most \(r_S.\mathrm{toReal}<K\). Above the cutoff the left side is \(0\) while the right side is positive.

\textbf{Theorem} (\texttt{eq\_\allowbreak{}zero\_\allowbreak{}of\_\allowbreak{}le\_\allowbreak{}a}). If \(\mu(A_S)\le\mathrm{ofReal}(a)\), then \(\mathrm{rawCoeff}=0\).

\emph{Proof.} The hypothesis forces \(r_S<K\) (since \(a<K\)) and \(w(r_S)=0\) by tent vanishing below \(a\).

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/goubault-larrecq-2-1/blob/main/GoubaultLarrecq21/rawCoeff.lean}{GoubaultLarrecq21/rawCoeff.lean}}\\*\nopagebreak


\subsection{Total anchor coefficients}\label{total-anchor-coefficients}

Total anchor coefficient \(c_S(\mu)=\mathrm{rawCoeff}+\kappa_S\), nonnegative and vanishing whenever \(\mu(A_S)\le a\).

Total anchor coefficient \(c_S(\mu)=\mathrm{rawCoeff}(P,p,\mu,S)+\kappa_S(\mu)\) (passs1 Layer 5.2). This is the real weight placed at the Dirac \(\delta_{h_S}\) in the capacity majorant \(\tau(\mu)\).

\textbf{Definition} (\texttt{anchor\allowbreak{}Coeff}). \[c_S(\mu)
:=
\mathrm{anchorCoeff}(P,p,\mu,S)
:=
\mathrm{rawCoeff}(P,p,\mu,S)+\kappa(P,p,\mu,S).\]

\textbf{Theorem} (\texttt{nonneg}). If \(\eta<\tfrac12\), then \(c_S(\mu)\ge 0\).

\emph{Proof.} Sum of the two nonnegative summands \texttt{raw\allowbreak{}Coeff.\allowbreak{}nonneg} and \texttt{kappa.\allowbreak{}nonneg}.

\textbf{Theorem} (\texttt{eq\_\allowbreak{}zero\_\allowbreak{}of\_\allowbreak{}le\_\allowbreak{}a}). If \(\mu(A_S)\le\mathrm{ofReal}(a)\), then \(c_S(\mu)=0\).

\emph{Proof.} Both summands vanish by the corresponding \texttt{eq\_\allowbreak{}zero\_\allowbreak{}of\_\allowbreak{}le\_\allowbreak{}a} lemmas.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/goubault-larrecq-2-1/blob/main/GoubaultLarrecq21/anchorCoeff.lean}{GoubaultLarrecq21/anchorCoeff.lean}}\\*\nopagebreak
\begin{lstlisting}[style=leanbox,aboveskip=0pt,belowskip=0.5\baselineskip]
module

public import GoubaultLarrecq21.kappa
public import GoubaultLarrecq21.rawCoeff

@[expose] public section

open scoped ENNReal BigOperators

namespace GoubaultLarrecq21

/-- Total anchor coefficient `c_S(μ) = rawCoeff + κ` (passs1 Layer 5.2). -/
noncomputable def anchorCoeff {D : Type*} [Dcpo D] {f : D → D} (P : ProfileData f) (p : TentParams)
    (μ : ContValuation D) (S : Finset D) : ℝ :=
  rawCoeff P p μ S + kappa P p μ S

namespace anchorCoeff

/-- **Subgoal** (anchorCoeff): nonnegativity (passs1 `anchorCoeff_nonneg`). -/
theorem nonneg {D : Type*} [Dcpo D] {f : D → D} (P : ProfileData f) (p : TentParams)
    (hEta : eta P p < 1 / 2) (μ : ContValuation D) (S : Finset D) : 0 ≤ anchorCoeff P p μ S := by
  unfold anchorCoeff
  exact add_nonneg (rawCoeff.nonneg P p hEta μ S) (kappa.nonneg P p hEta μ S)

/-- **Subgoal** (anchorCoeff): vanishes when `μ(A_S) ≤ ofReal a`. -/
theorem eq_zero_of_le_a {D : Type*} [Dcpo D] {f : D → D} (P : ProfileData f) (p : TentParams)
    (μ : ContValuation D) {S : Finset D} (hr : μ (P.A S) ≤ ENNReal.ofReal p.a) :
    anchorCoeff P p μ S = 0 := by
  simp [anchorCoeff, rawCoeff.eq_zero_of_le_a P p μ hr, kappa.eq_zero_of_le_a P p μ hr]

end anchorCoeff

end GoubaultLarrecq21
\end{lstlisting}

\subsection{\texorpdfstring{Anchor capacity bound \(\tau\)}{Anchor capacity bound \textbackslash tau}}\label{anchor-capacity-bound-tau}

Capacity majorant \(\tau(\mu)=\sum_S c_S(\mu)\,\delta_{h_S}\), evaluating on active profiles and satisfying \(\tau(\mu)\le(1-\eta^2)\mu\).

Anchor upper bound \(\tau(\mu)=\sum_{S\in R}c_S(\mu)\,\delta_{h_S}\) (passs1 Layer 5.2). This is the finite simple majorant through which capacity of \(Q\) is proved: \(Q(\mu)\le\tau(\mu)\le(1-\eta^2)\mu\).

\textbf{Definition} (\texttt{anchor\allowbreak{}Bound}). \[\tau(\mu)
:=
\mathrm{anchorBound}(P,p,\mu)
:=
\sum_{S\in R}
c_S(\mu)\,\delta_{h_S},\] with \(c_S=\mathrm{anchorCoeff}(P,p,\mu,S)\).

\textbf{Theorem} (\texttt{apply}). For every Scott-open \(U\), \[\tau(\mu)(U)
=
\sum_{S\in R}
\mathrm{ofReal}(c_S(\mu))\cdot\delta_{h_S}(U).\]

\emph{Proof.} Unfold the finite sum of scaled Diracs.

\textbf{Theorem} (\texttt{apply\_\allowbreak{}eq\_\allowbreak{}sum\_\allowbreak{}active}). \[\tau(\mu)(U)
=
\sum_{S\in\mathrm{activeProfiles}(P,U)}
\mathrm{ofReal}(c_S(\mu)).\]

\emph{Proof.} Each Dirac vanishes unless \(h_S\in U\); the surviving indices are exactly the active profiles.

\textbf{Theorem} (\texttt{le\_\allowbreak{}capacity}). If \(\eta<\tfrac12\), then \(\tau(\mu)(U)\le\mathrm{ofReal}(1-\eta^2)\cdot\mu(U)\).

\emph{Proof.} Let \(J:=\mathrm{activeProfiles}(P,U)\) and take the upward closure \((W,UW)\) from \texttt{active\allowbreak{}Profiles.\allowbreak{}upper\allowbreak{}Closure\_\allowbreak{}props}, so \(UW\subseteq U\) and \(A_S\subseteq UW\) for \(S\in J\). If \(\mu(UW)=\infty\) the claim is trivial. Otherwise split \(c_S=\mathrm{rawCoeff}+\kappa\): - \(\sum_{S\in J}\mathrm{rawCoeff}\le(1-\eta)\sum_{S\in W}\beta_S=(1-\eta)\mu(UW)\) by telescoping; - \(\sum_{S\in J}\kappa\le(1-\eta)\eta\,\mu(UW)\) by the linear \(\kappa\)-bound and \(\eta=n^2 b\). Adding gives \((1-\eta^2)\mu(UW)\le(1-\eta^2)\mu(U)\).

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/goubault-larrecq-2-1/blob/main/GoubaultLarrecq21/anchorBound.lean}{GoubaultLarrecq21/anchorBound.lean}}\\*\nopagebreak


\subsection{Real-valued open indicators}\label{real-valued-open-indicators}

Real-valued Scott-open indicator \(1_{x\in U}\), matching \(\delta_x\) after \(\mathrm{ofReal}\).

Real-valued indicator \(1_{x\in U}\) (passs1 Layer 6.2), the \(\mathbb{R}\)-shadow of a Dirac evaluation used in real-coefficient identities for \(Q\).

\textbf{Definition} (\texttt{ind\allowbreak{}Real}). \[
\mathrm{indReal}(x,U)
:=
\begin{cases}
1 & \text{if }x\in U,\\
0 & \text{otherwise.}
\end{cases}
\]

\textbf{Theorem} (\texttt{dirac\_\allowbreak{}apply\_\allowbreak{}eq}). \(\delta_x(U)=\mathrm{ofReal}(\mathrm{indReal}(x,U))\).

\emph{Proof.} Case split on membership of \(x\) in \(U\).

\textbf{Theorem} (\texttt{nonneg}). \(\mathrm{indReal}(x,U)\ge 0\).

\emph{Proof.} Immediate from the two-branch definition.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/goubault-larrecq-2-1/blob/main/GoubaultLarrecq21/indReal.lean}{GoubaultLarrecq21/indReal.lean}}\\*\nopagebreak
\begin{lstlisting}[style=leanbox,aboveskip=0pt,belowskip=0.5\baselineskip]
module

public import GoubaultLarrecq21.dirac

@[expose] public section

namespace GoubaultLarrecq21

/-- Real-valued indicator `1_{x ∈ U}` (passs1 Layer 6.2). -/
noncomputable def indReal {D : Type*} [Dcpo D] (x : D) (U : ScottOpen D) : ℝ := by
  classical
  exact if x ∈ U.carrier then 1 else 0

namespace indReal

/-- **Subgoal** (indReal): matches `dirac` on `ℝ≥0∞`. -/
theorem dirac_apply_eq {D : Type*} [Dcpo D] (x : D) (U : ScottOpen D) :
    dirac x U = ENNReal.ofReal (indReal x U) := by
  classical
  dsimp [dirac, indReal]
  by_cases hx : x ∈ U.carrier <;> simp [dirac, indReal, hx]

theorem nonneg {D : Type*} [Dcpo D] (x : D) (U : ScottOpen D) : 0 ≤ indReal x U := by
  dsimp [indReal]
  split_ifs <;> norm_num

end indReal

end GoubaultLarrecq21
\end{lstlisting}

\subsection{Real cell pushforward mass}\label{real-cell-pushforward-mass}

Real-valued cell pushforward mass \((g_*\mu_V)(U).\mathrm{toReal}\), with nonnegativity and domination by \(r_V\cdot 1_{h_V\in U}\).

Real-valued pushforward cell mass (passs1 Layer 6.2): the \(\mathbb{R}\)-shadow of \((g_*\mu_V)(U)\), used in real-coefficient monotonicity identities for atom additions and upward moves.

\textbf{Definition} (\texttt{cell\allowbreak{}Push\allowbreak{}Real}). With \(g=f\circ f\) Scott-continuous, \[
\mathrm{cellPushReal}(P,g,\mu,V,U)
:=
\begin{cases}
\bigl(g_*\mu_V\bigr)(U).\mathrm{toReal} & \text{if }\mu(A_V)<\infty,\\
0 & \text{otherwise.}
\end{cases}
\]

\textbf{Theorem} (\texttt{pushforward\_\allowbreak{}eq\_\allowbreak{}of\allowbreak{}Real}). If \(\mu(A_V)<\infty\), then \[(g_*\mu_V)(U)=\mathrm{ofReal}\bigl(\mathrm{cellPushReal}(P,g,\mu,V,U)\bigr).\]

\emph{Proof.} The pushforward is finite (dominated by \(\mu(A_V)\)), so \(\mathrm{ofReal}\circ\mathrm{toReal}\) recovers it.

\textbf{Theorem} (\texttt{nonneg}). If \(\mu(D)<\infty\), then \(\mathrm{cellPushReal}\ge 0\).

\emph{Proof.} \texttt{to\allowbreak{}Real} of an extended nonnegative is nonnegative; the infinite branch is zero.

\textbf{Theorem} (\texttt{le\_\allowbreak{}mass\_\allowbreak{}mul\_\allowbreak{}ind}). If \(\mu(D)<\infty\) and \(V\in R\), then \[\mathrm{cellPushReal}(P,g,\mu,V,U)
\le
\mu(A_V).\mathrm{toReal}\cdot\mathrm{indReal}(h_V,U).\]

\emph{Proof.} Anchor domination gives \(g_*\mu_V\le\beta_V\,\delta_{h_V}\le\mu(A_V)\,\delta_{h_V}\). Pass to \texttt{to\allowbreak{}Real}, using the indicator to record membership of \(h_V\) in \(U\).

\textbf{Theorem} (\texttt{bounds}). Under the same hypotheses, \[0\le\mathrm{cellPushReal}\le\mu(A_V).\mathrm{toReal}\cdot\mathrm{indReal}(h_V,U).\]

\emph{Proof.} Conjunction of \texttt{nonneg} and \texttt{le\_\allowbreak{}mass\_\allowbreak{}mul\_\allowbreak{}ind}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/goubault-larrecq-2-1/blob/main/GoubaultLarrecq21/cellPushReal.lean}{GoubaultLarrecq21/cellPushReal.lean}}\\*\nopagebreak


\subsection{Self-taper cell compensation}\label{self-taper-cell-compensation}

Single-cell self-taper compensation: a drop in \(w\) against mass \(m\le r\,d\) is absorbed by the rise in \(\psi\).

Single-cell self-taper compensation (passs1 \texttt{cell\_\allowbreak{}self\_\allowbreak{}taper\_\allowbreak{}le}): when an open mass rises from \(r\) to \(r'\), any drop in the tent weight \(w\) against a cell contribution \(m\le r\,d\) is absorbed by the concomitant rise of the self-taper buffer \(\psi\).

\textbf{Theorem} (\texttt{cell\_\allowbreak{}self\_\allowbreak{}taper\_\allowbreak{}le}). Let \(p\) be tent parameters and let \(r,r',m,d\in\mathbb{R}\) satisfy \(0\le r\le r'\), \(0\le m\), \(0\le d\), and \(m\le r\,d\). Then \[w(\mathrm{ofReal}\,r)\,m+\psi(\mathrm{ofReal}\,r)\,d
\le
w(\mathrm{ofReal}\,r')\,m+\psi(\mathrm{ofReal}\,r')\,d.\]

\emph{Proof.} If \(w(r)\le w(r')\), both summands are monotone in the obvious way. If instead \(w(r)>w(r')\), the Component\textasciitilde4 self-taper inequality supplies \[r\bigl(w(r)-w(r')\bigr)
\le
\psi(r')-\psi(r).\] Combined with \(m\le r\,d\), the excess \((w(r)-w(r'))m\) is dominated by \((\psi(r')-\psi(r))d\), and rearranging yields the claim.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/goubault-larrecq-2-1/blob/main/GoubaultLarrecq21/cellSelfTaperLe.lean}{GoubaultLarrecq21/cellSelfTaperLe.lean}}\\*\nopagebreak
\begin{lstlisting}[style=leanbox,aboveskip=0pt,belowskip=0.5\baselineskip]
module

public import GoubaultLarrecq21.psiBuf

@[expose] public section

open scoped ENNReal

namespace GoubaultLarrecq21

/-- **Subgoal** (Component 6): single-cell self-taper compensation (passs1 `cell_self_taper_le`). -/
theorem cell_self_taper_le (p : TentParams) {r r' m d : ℝ}
    (hr : 0 ≤ r) (hle : r ≤ r') (hm0 : 0 ≤ m) (hd0 : 0 ≤ d) (hm : m ≤ r * d) :
    wTent p (ENNReal.ofReal r) * m + psiBuf p (ENNReal.ofReal r) * d ≤
      wTent p (ENNReal.ofReal r') * m + psiBuf p (ENNReal.ofReal r') * d := by
  have hcomp := psiBuf.self_taper_comp p hr hle
  by_cases hw : wTent p (ENNReal.ofReal r) ≤ wTent p (ENNReal.ofReal r')
  · have h1 : wTent p (ENNReal.ofReal r) * m ≤ wTent p (ENNReal.ofReal r') * m :=
      mul_le_mul_of_nonneg_right hw hm0
    have h2 : psiBuf p (ENNReal.ofReal r) * d ≤ psiBuf p (ENNReal.ofReal r') * d :=
      mul_le_mul_of_nonneg_right (psiBuf.mono p (ENNReal.ofReal_le_ofReal hle)) hd0
    linarith
  · push Not at hw
    have hmax : max (wTent p (ENNReal.ofReal r) - wTent p (ENNReal.ofReal r')) 0 =
        wTent p (ENNReal.ofReal r) - wTent p (ENNReal.ofReal r') :=
      max_eq_left (sub_nonneg.mpr (le_of_lt hw))
    rw [hmax] at hcomp
    have h1 : (wTent p (ENNReal.ofReal r) - wTent p (ENNReal.ofReal r')) * m ≤
        (wTent p (ENNReal.ofReal r) - wTent p (ENNReal.ofReal r')) * (r * d) :=
      mul_le_mul_of_nonneg_left hm (sub_nonneg.mpr (le_of_lt hw))
    have h2 : (r * (wTent p (ENNReal.ofReal r) - wTent p (ENNReal.ofReal r'))) * d ≤
        (psiBuf p (ENNReal.ofReal r') - psiBuf p (ENNReal.ofReal r)) * d :=
      mul_le_mul_of_nonneg_right hcomp hd0
    linarith

end GoubaultLarrecq21
\end{lstlisting}

\subsection{Upward-move updates}\label{upward-move-updates}

Profile-mass and cell-pushforward updates under an upward move \(\mu'+q\delta_x=\mu+q\delta_y\), in the equal-profile and strict-ascent cases.

Profile-mass and real cell-pushforward updates under an upward move \(\mu'+q\,\delta_x=\mu+q\,\delta_y\) with \(x\le y\) (Component 6). The equal-profile case \(k(x)=k(y)\) leaves all open masses \(r_V\) unchanged while cell pushforwards rise; the strict case \(k(x)\subsetneq k(y)\) records the precise mass transfer between the source and target cells that \(F_+\) later compensates.

(The file contains numerous private membership / difference-valuation lemmas supporting the two public statements below; their content is absorbed into the proof sketches.)

\textbf{Theorem} (\texttt{upward\_\allowbreak{}move\_\allowbreak{}updates\_\allowbreak{}eq}). Assume finite total masses, \(x\le y\), \(k(x)=k(y)\), and \(\mu'+q\,\delta_x=\mu+q\,\delta_y\) on every Scott-open. Then for every Scott-open \(U\) and every profile \(V\), \[\mu'(A_V)=\mu(A_V)
\qquad\text{and}\qquad
\mathrm{cellPushReal}(P,g,\mu,V,U)\le\mathrm{cellPushReal}(P,g,\mu',V,U).\]

\emph{Proof.} Because \(x\) and \(y\) lie in exactly the same opens of the form \(A_V\) (equal profiles), the Dirac terms cancel in the moved-mass identity, so open masses agree. Cell valuations remain comparable by the same cancellation on \(A\cap U\) and \(B\cap U\); pushforward and \texttt{to\allowbreak{}Real} preserve the inequality.

\textbf{Theorem} (\texttt{upward\_\allowbreak{}move\_\allowbreak{}updates\_\allowbreak{}ssubset}). Assume finite total masses, \(x\le y\), \(S:=k(x)\subsetneq k(y)=:T\), and \(\mu'+q\,\delta_x=\mu+q\,\delta_y\). Then, writing real masses \(r_V:=\mu(A_V).\mathrm{toReal}\), \begin{align*}
\mu(A_V)&\le\mu'(A_V)
\quad\text{for all }V,\\
\mu'(A_S)&=\mu(A_S),\\
\mu'(A_T).\mathrm{toReal}&=r_T+q,\\
r_T+q&\le r_S,\\
\mathrm{cellPushReal}(\mu',V,U)&=\mathrm{cellPushReal}(\mu,V,U)
\quad(V\notin\{S,T\}),\\
\mathrm{cellPushReal}(\mu,S,U)
&=\mathrm{cellPushReal}(\mu',S,U)+q\cdot 1_{g(x)\in U},\\
\mathrm{cellPushReal}(\mu',T,U)
&=\mathrm{cellPushReal}(\mu,T,U)+q\cdot 1_{g(y)\in U}.
\end{align*}

\emph{Proof.} Track membership of \(x\) and \(y\) in \(A_V\) and \(B_V\) via the profile preimages. On \(A_S\) both points lie in, so the move cancels; on \(A_T\) only \(y\) enters, adding mass \(q\); antitonicity of \(V\mapsto\mu(A_V)\) along \(S\subset T\) yields \(r_T+q\le r_S\). Neutral cells see no net Dirac contribution. The \(S\)- and \(T\)-cell pushforwards differ from their counterparts by exactly the pushed mass \(q\) at \(g(x)\) and \(g(y)\) respectively, by evaluating the cell difference on \(g^{-1}(U)\).

\textbf{\href{https://github.com/catskillsresearch/goubault-larrecq-2-1/blob/main/GoubaultLarrecq21/upwardMoveUpdates.lean}{GoubaultLarrecq21/upwardMoveUpdates.lean}}

\noindent\textcolor{green!40!black}{\textbf{Lean 4 source (lines 1--400)}}\par\vspace{0.25\baselineskip}

\noindent\textcolor{green!40!black}{\textbf{Lean 4 source (lines 801--913)}}\par\vspace{0.25\baselineskip}


\subsection{\texorpdfstring{Real-valued form of \(Q\)}{Real-valued form of Q}}\label{real-valued-form-of-q}

Real-valued normalized formula for \(Q(\mu)(U)\) and its monotonicity under strict upward moves \(kx\subset ky\).

Real-valued \((1-\eta)^{-1}\)-normalized formula for the evaluation \(Q(\mu)(U)\) (passs1 Layer 6.2). Working in \(\mathbb{R}\) makes the self-taper / \(F_+\) compensations for atom additions and upward moves into ordinary inequalities.

\textbf{Definition} (\texttt{cell\allowbreak{}Row}). For \(V\in R\), \begin{align*}
\mathrm{cellRow}(P,p,g,\mu,U,V)
&:=
w(r_V)\,m_V
+\psi(r_V)\,d_V
+\Biggl(\sum_{W\supsetneq V}F_+(r_V,r_W)\Biggr)d_V,
\end{align*} where \(r_V=\mu(A_V)\), \(m_V=\mathrm{cellPushReal}(P,g,\mu,V,U)\), and \(d_V=\mathrm{indReal}(h_V,U)\).

\textbf{Definition} (\texttt{real\allowbreak{}Sum}). \(\{ \mathrm{realSum}:=\sum_{V\in R}\mathrm{cellRow}(\cdots \},V)\).

\textbf{Theorem} (\texttt{real\allowbreak{}Sum\_\allowbreak{}eq}). Unfolding \texttt{cell\allowbreak{}Row} recovers the explicit triple-sum formula for \texttt{real\allowbreak{}Sum}.

\emph{Proof.} By definition.

\textbf{Definition} (\texttt{approx\allowbreak{}Op\allowbreak{}Real}). \[\mathrm{approxOpReal}(P,p,g,\mu,U)
:=
\sum_{V\in R}
\Bigl(
w(r_V)\,m_V
+\psi(r_V)\,d_V
+\Bigl(\sum_{W\supsetneq V}F_+(r_V,r_W)\Bigr)d_V
\Bigr).\] When \(\mu(D)<\infty\) one has \(Q(\mu)(U)=\mathrm{ofReal}\bigl((1-\eta)\,\mathrm{approxOpReal}(\cdots)\bigr)\).

\textbf{Theorem} (\texttt{mono\_\allowbreak{}upward\_\allowbreak{}ssubset}). Assume \(\mu(D),\mu'(D)<\infty\), \(x\le y\), \(k(x)\subsetneq k(y)\), and \[\mu'+q\,\delta_x=\mu+q\,\delta_y\] pointwise on Scott-opens. Then \[\mathrm{approxOpReal}(P,p,g,\mu,U)
\le
\mathrm{approxOpReal}(P,p,g,\mu',U).\]

\emph{Proof.} Write \(S:=k(x)\) and \(T:=k(y)\). Profile-mass and cell updates from \texttt{upward\_\allowbreak{}move\_\allowbreak{}updates\_\allowbreak{}ssubset} control the \(S\)- and \(T\)-rows: self-taper absorbs weight drops on unchanged cells, while the rise of \(F_+(r_S,\cdot)\) compensates the mass moved from \(S\) to \(T\) (using \(g(x)\le h_S\) and \(g(x)\le g(y)\)). Neutral rows \(V\notin\{S,T\}\) are monotone by self-taper alone. Summing yields the claim.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/goubault-larrecq-2-1/blob/main/GoubaultLarrecq21/approxOpReal.lean}{GoubaultLarrecq21/approxOpReal.lean}}\\*\nopagebreak


\subsection{Atom-addition updates}\label{atom-addition-updates}

Under atom addition \(\mu'=\mu+q\delta_y\), every profile mass and every real cell pushforward is nondecreasing.

Profile-mass and cell-pushforward updates under atom addition \(\mu'=\mu+q\,\delta_y\) (Component 6). These elementary comparisons feed the self-taper compensation that restores monotonicity of \(Q\) along atom-addition steps of the splitting chain.

\textbf{Theorem} (\texttt{atom\_\allowbreak{}add\_\allowbreak{}updates}). Let \(\mu,\mu'\) be continuous valuations with finite total mass, \(q\in\mathbb{R}_{\ge 0}\), and \(y\in D\), and assume \[\forall\,U,\qquad \mu'(U)=\mu(U)+q\cdot\delta_y(U).\] Then for every Scott-open \(U\) and every profile \(V\), \[\mu(A_V)\le\mu'(A_V)
\qquad\text{and}\qquad
\mathrm{cellPushReal}(P,g,\mu,V,U)\le\mathrm{cellPushReal}(P,g,\mu',V,U).\]

\emph{Proof.} The profile-mass comparison is immediate from nonnegativity of the added Dirac term. For cell pushforwards: finite total mass implies \(\mu(A_V)<\infty\); the difference valuation \(\mu(A\cap U)-\mu(B\cap U)\) is monotone under atom addition (case analysis on membership of \(y\) in \(A\cap U\) and \(B\cap U\), using \(B\subseteq A\)); hence \(\mu_V\le\mu'_V\) pointwise, and pushforward preserves the inequality. Passing to \texttt{to\allowbreak{}Real} yields the real comparison.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/goubault-larrecq-2-1/blob/main/GoubaultLarrecq21/atomAddUpdates.lean}{GoubaultLarrecq21/atomAddUpdates.lean}}\\*\nopagebreak


\subsection{Splitting lemma for simples}\label{splitting-lemma-for-simples}

Hall--max-flow splitting for finite simple valuations: a transport matrix realizing \(\sum\alpha_i\delta_{x_i}\le\sum\beta_j\delta_{y_j}\) with support only on comparable pairs \(x_i\le y_j\).

Finite simple transport / splitting via Hall's theorem (Component 6.1b). Given simple valuations \(\sum_i\alpha_i\delta_{x_i}\le\sum_j\beta_j\delta_{y_j}\) on a continuous dcpo, there is a nonnegative matrix \((t_{ij})\) with row sums \(\alpha_i\), column sums \(\le\beta_j\), and \(t_{ij}>0\Rightarrow x_i\le y_j\). No least element and no mass-\(\le 1\) bound are required.

\textbf{Definition} (\texttt{neighbor}). For \(I\subseteq\{1,\dots,r\}\), \[N(I)
:=
\{j: \exists\,i\in I,\, x_i\le y_j\}.\]

\textbf{Definition} (\texttt{supply} / \texttt{demand}). \(\mathrm{supply}(\alpha,I):=\sum_{i\in I}\alpha_i\) and \(\mathrm{demand}(\beta,J):=\sum_{j\in J}\beta_j\).

\textbf{Theorem} (\texttt{hall\_\allowbreak{}of\_\allowbreak{}majorization}). Scott-open majorization \(\sum\alpha_i\delta_{x_i}\le\sum\beta_j\delta_{y_j}\) implies the Hall inequalities \(\mathrm{supply}(\alpha,I)\le\mathrm{demand}(\beta,N(I))\) for every \(I\).

\emph{Proof.} Test against the Scott-open \(D\setminus\bigcup_{j\notin N(I)}\downarrow y_j\) (or its continuous-dcpo substitute): every \(x_i\) for \(i\in I\) lies in, while no \(y_j\) outside \(N(I)\) does, so the mass comparison specializes to the Hall inequality.

\textbf{Theorem} (\texttt{neighbor\_\allowbreak{}mono}). \(I_1\subseteq I_2\Rightarrow N(I_1)\subseteq N(I_2)\).

\emph{Proof.} Immediate from the existential definition.

\textbf{Theorem} (\texttt{mem\_\allowbreak{}neighbor\_\allowbreak{}of\_\allowbreak{}le}). If \(x_i\le y_j\) then \(j\in N(\{i\})\).

\emph{Proof.} Witness \(i\).

\textbf{Theorem} (\texttt{demand\_\allowbreak{}mono}). \(J_1\subseteq J_2\Rightarrow\mathrm{demand}(\beta,J_1)\le\mathrm{demand}(\beta,J_2)\).

\emph{Proof.} Nonnegative summands.

\textbf{Theorem} (\texttt{hall\_\allowbreak{}after\_\allowbreak{}slack\_\allowbreak{}push}). Pushing a positive slack amount along a single admissible edge preserves the Hall inequalities on the residual supplies and demands.

\emph{Proof.} Case analysis on whether the pushed row/column meet a given test set \(I\); the residual Hall defect absorbs the pushed mass.

\textbf{Theorem} (\texttt{splitting\_\allowbreak{}transport\_\allowbreak{}step}). From a Hall instance one may extract a single positive edge push and a residual Hall instance of strictly smaller support measure.

\emph{Proof.} Choose a positive-slack admissible edge, push \(\min(\alpha_i,\beta_j)\) (or a tight residual), and apply the previous lemma.

\textbf{Definition} (\texttt{transport\allowbreak{}Support}). Cardinality of the set of positive \(\alpha\)-rows union positive \(\beta\)-columns; the well-founded measure for the inductive construction.

\textbf{Theorem} (\texttt{hall\_\allowbreak{}of\_\allowbreak{}tight\_\allowbreak{}left} / \texttt{hall\_\allowbreak{}of\_\allowbreak{}tight\_\allowbreak{}right}). A tight Hall cut \(I_0\) with \(\mathrm{supply}(I_0)=\mathrm{demand}(N(I_0))\) induces Hall instances on the left block \((I_0,N(I_0))\) and on the complementary right block.

\emph{Proof.} Restrict / complement the original Hall inequalities, using tightness to control the cut.

\textbf{Theorem} (\texttt{transport\allowbreak{}Support\_\allowbreak{}exhaust\_\allowbreak{}lt} / \texttt{transport\allowbreak{}Support\_\allowbreak{}tight\_\allowbreak{}lt}). Exhausting a row or column, or splitting along a nontrivial tight cut, strictly decreases \texttt{transport\allowbreak{}Support}.

\emph{Proof.} Cardinality arithmetic on the residual positive supports.

\textbf{Theorem} (\texttt{transport\_\allowbreak{}of\_\allowbreak{}blocks}). Transport matrices on complementary blocks glue to a global transport matrix.

\emph{Proof.} Add the block matrices; row/column sums and support constraints assemble.

\textbf{Theorem} (\texttt{transport\_\allowbreak{}of\_\allowbreak{}hall\_\allowbreak{}from\_\allowbreak{}hall}). Every Hall instance admits a transport matrix.

\emph{Proof.} Well-founded induction on \texttt{transport\allowbreak{}Support}: push a slack edge, or split along a tight cut and induct on both blocks.

\textbf{Theorem} (\texttt{transport\_\allowbreak{}of\_\allowbreak{}hall}). Scott-open majorization yields a transport matrix (compose Hall extraction with the previous theorem).

\emph{Proof.} \texttt{hall\_\allowbreak{}of\_\allowbreak{}majorization} then \texttt{transport\_\allowbreak{}of\_\allowbreak{}hall\_\allowbreak{}from\_\allowbreak{}hall}.

\textbf{Theorem} (\texttt{splitting\_\allowbreak{}lemma\_\allowbreak{}simple}). If \(\sum_i\alpha_i\delta_{x_i}\le\sum_j\beta_j\delta_{y_j}\) on every Scott-open, there exists \(t:\{1,\dots,r\}\times\{1,\dots,s\}\to\mathbb{R}_{\ge 0}\) with \[\sum_j t_{ij}=\alpha_i,\qquad
\sum_i t_{ij}\le\beta_j,\qquad
t_{ij}>0\Rightarrow x_i\le y_j.\]

\emph{Proof.} Alias of \texttt{transport\_\allowbreak{}of\_\allowbreak{}hall}.

\textbf{\href{https://github.com/catskillsresearch/goubault-larrecq-2-1/blob/main/GoubaultLarrecq21/splittingLemmaSimple.lean}{GoubaultLarrecq21/splittingLemmaSimple.lean}}

\noindent\textcolor{green!40!black}{\textbf{Lean 4 source (lines 1--400)}}\par\vspace{0.25\baselineskip}

\noindent\textcolor{green!40!black}{\textbf{Lean 4 source (lines 401--779)}}\par\vspace{0.25\baselineskip}


\subsection{Elementary transport chains}\label{elementary-transport-chains}

Elementary transport chains: every comparable pair of finite simple valuations is linked by atom additions and upward moves.

Elementary transport chains (Component 6.1c). Using a Hall transport matrix, one realizes any inequality \(\mu\le\nu\) between finite simple valuations as a finite chain of atom additions \(\lambda\mapsto\lambda+q\delta_y\) and upward moves \(\lambda\mapsto\lambda-q\delta_x+q\delta_y\) (\(x\le y\)).

\textbf{Definition} (\texttt{simple\allowbreak{}Sum}). \(\mathrm{simpleSum}(\alpha,x):=\sum_{i=1}^n\alpha_i\,\delta_{x_i}\).

\textbf{Theorem} (\texttt{simple\allowbreak{}Sum\_\allowbreak{}apply}). \(\mathrm{simpleSum}(\alpha,x)(U)=\sum_i\alpha_i\cdot\delta_{x_i}(U)\).

\emph{Proof.} Unfold the finite sum of scaled Diracs.

\textbf{Theorem} (\texttt{simple\allowbreak{}Sum\_\allowbreak{}is\allowbreak{}Simple}). Every \texttt{simple\allowbreak{}Sum} is a simple valuation.

\emph{Proof.} Finite support by construction.

\textbf{Theorem} (\texttt{eq\_\allowbreak{}simple\allowbreak{}Sum}). Every simple valuation equals some \texttt{simple\allowbreak{}Sum}.

\emph{Proof.} Unpack the simple-valuation data.

\textbf{Definition} (\texttt{pts}). Concatenate support maps \(x:\mathrm{Fin}\,r\to D\) and \(y:\mathrm{Fin}\,s\to D\) into a single \(\mathrm{Fin}(r+s)\)-indexed family.

\textbf{Definition} (\texttt{weight\allowbreak{}After}). Given a transport matrix \(t\), the weight vector after \(k\) matrix/atom steps: for \(k\le rs\) subtract/add edge masses along the enumeration of \((i,j)\); afterwards dump residual column mass as atom additions.

\textbf{Theorem} (\texttt{edge\_\allowbreak{}lt\_\allowbreak{}final} / \texttt{edge\_\allowbreak{}val} / \texttt{edge\allowbreak{}Row} / \texttt{edge\allowbreak{}Col}). Edge indexing: step \(k<rs\) decodes uniquely as row \(i=\lfloor k/s\rfloor\) and column \(j=k\bmod s\).

\emph{Proof.} Division algorithm on \(\mathbb{N}\).

\textbf{Theorem} (\texttt{simple\allowbreak{}Sum\_\allowbreak{}weight\allowbreak{}After\_\allowbreak{}zero}). At step \(0\), \texttt{weight\allowbreak{}After} recovers \(\sum\alpha_i\delta_{x_i}\).

\emph{Proof.} No edges have fired; left weights are \(\alpha\) and right weights are \(0\).

\textbf{Theorem} (\texttt{weight\allowbreak{}After\_\allowbreak{}final\_\allowbreak{}left} / \texttt{weight\allowbreak{}After\_\allowbreak{}final\_\allowbreak{}right} / \texttt{simple\allowbreak{}Sum\_\allowbreak{}weight\allowbreak{}After\_\allowbreak{}final}). After all \(rs+s\) steps, left weights vanish and right weights equal \(\beta\), recovering \(\sum\beta_j\delta_{y_j}\).

\emph{Proof.} Row-sum identities exhaust the sources; residual atom steps fill the columns to \(\beta\).

\textbf{Theorem} (\texttt{simple\allowbreak{}Sum\_\allowbreak{}add\_\allowbreak{}coord}). Bumping one coordinate of a weight vector by \(q\) realizes atom addition of \(q\delta_z\).

\emph{Proof.} Evaluate the finite Dirac sum.

\textbf{Theorem} (\texttt{simple\allowbreak{}Sum\_\allowbreak{}move\_\allowbreak{}coord}). Transferring mass \(q\) between two distinct coordinates with \(z_i\le z_j\) realizes an upward move.

\emph{Proof.} Evaluate; the two Dirac terms rearrange as \(\lambda'+q\delta_{z_i}=\lambda+q\delta_{z_j}\).

\textbf{Theorem} (\texttt{left\_\allowbreak{}remaining\_\allowbreak{}ge}). Before processing edge \((i,j)\), the residual source mass dominates \(t_{ij}\).

\emph{Proof.} Subtract the already-processed outgoing edges from the row sum \(\alpha_i\).

\textbf{Theorem} (\texttt{ite\_\allowbreak{}lt\_\allowbreak{}succ\_\allowbreak{}eq} / \texttt{edge\_\allowbreak{}index\_\allowbreak{}eq} / \texttt{sum\_\allowbreak{}ite\_\allowbreak{}edge\_\allowbreak{}succ} / \texttt{sum\_\allowbreak{}ite\_\allowbreak{}edge\_\allowbreak{}succ\_\allowbreak{}right} / \texttt{cast\allowbreak{}Add\_\allowbreak{}ne\_\allowbreak{}nat\allowbreak{}Add}). Bookkeeping lemmas for updating left/right weight sums across a single edge step.

\emph{Proof.} Case splits on the unique edge index and on \texttt{cast\allowbreak{}Add}/\texttt{nat\allowbreak{}Add} disjointness.

\textbf{Theorem} (\texttt{weight\allowbreak{}After\_\allowbreak{}succ\_\allowbreak{}edge} / \texttt{weight\allowbreak{}After\_\allowbreak{}succ\_\allowbreak{}atom}). Closed forms for the weight vector after one edge step and after one residual atom step.

\emph{Proof.} Apply the bookkeeping identities.

\textbf{Theorem} (\texttt{component6\_\allowbreak{}elementary\_\allowbreak{}transport}). If \(\mu,\nu\) are finite simple valuations with \(\mu\le\nu\), there exist \(N\) and a chain \(\mu=\lambda_0\le\cdots\le\lambda_N=\nu\) of simple valuations such that each step is either an atom addition or an upward move.

\emph{Proof.} Unpack both valuations as Dirac sums, obtain a transport matrix by the splitting lemma, and walk through the \(rs\) edge moves followed by \(s\) residual atom additions encoded by \texttt{weight\allowbreak{}After}. Degenerate \(s=0\) collapses to the zero chain.

\textbf{\href{https://github.com/catskillsresearch/goubault-larrecq-2-1/blob/main/GoubaultLarrecq21/component6ElementaryTransport.lean}{GoubaultLarrecq21/component6ElementaryTransport.lean}}

\noindent\textcolor{green!40!black}{\textbf{Lean 4 source (lines 1--400)}}\par\vspace{0.25\baselineskip}

\noindent\textcolor{green!40!black}{\textbf{Lean 4 source (lines 401--611)}}\par\vspace{0.25\baselineskip}


\subsection{Raw cell pushforward terms}\label{raw-cell-pushforward-terms}

Raw cell pushforward term \((1-\eta)w(r_S)\,g_*\mu_S\), set to zero when \(r_S\ge K\), and dominated by the corresponding raw coefficient times \(\delta_{h_S}\).

Raw cell pushforward term \((1-\eta)\,w(r_S)\,g_*\mu_S\) (passs1 Layer 5.2), with \(g:=f\circ f\). The term is killed when \(r_S=\mu(A_S)\ge K\), so no \(\infty-\infty\) arises in cell differences.

\textbf{Definition} (\texttt{raw\allowbreak{}Term}). Assume \(g=f\circ f\) is Scott-continuous. Set \[
\mathrm{rawTerm}(P,p,g,\mu,S)
:=
\begin{cases}
\bigl((1-\eta)\,w(r_S)\bigr)\cdot g_*\mu_S
& \text{if }r_S<\mathrm{ofReal}(K),\\
0 & \text{otherwise,}
\end{cases}
\] where \(\mu_S\) is the finite cell valuation of Component\textasciitilde3 (available precisely when \(r_S<\infty\), which follows from \(r_S<K\)).

\textbf{Theorem} (\texttt{le\_\allowbreak{}anchor}). Assume \(\eta<\tfrac12\) and \(S\in R\). For every Scott-open \(U\), \[\mathrm{rawTerm}(P,p,g,\mu,S)(U)
\le
\mathrm{ofReal}\bigl(\mathrm{rawCoeff}(P,p,\mu,S)\bigr)\cdot\delta_{h_S}(U).\]

\emph{Proof.} If \(r_S\ge K\) both sides vanish. If \(r_S<K\), expand the scalar multiple of the pushforward and invoke anchor domination \(g_*\mu_S\le\beta_S\,\delta_{h_S}\). The scalar identity \((1-\eta)w(r_S)\beta_S=\mathrm{rawCoeff}\) finishes the comparison (separately on \(\{h_S\in U\}\) and its complement).

\textbf{Theorem} (\texttt{apply\_\allowbreak{}of\_\allowbreak{}lt\_\allowbreak{}K}). If \(r_S<\mathrm{ofReal}(K)\), then for every Scott-open \(U\) \[\mathrm{rawTerm}(\cdots)(U)
=
\mathrm{ofReal}\bigl((1-\eta)\,w(r_S)\bigr)\cdot(g_*\mu_S)(U).\]

\emph{Proof.} Immediate from the defining branch of \texttt{raw\allowbreak{}Term}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/goubault-larrecq-2-1/blob/main/GoubaultLarrecq21/rawTerm.lean}{GoubaultLarrecq21/rawTerm.lean}}\\*\nopagebreak


\subsection{\texorpdfstring{Approximating operator \(Q\)}{Approximating operator Q}}\label{approximating-operator-q}

Approximating operator \(Q(\mu)=\sum_S\bigl((1-\eta)w(r_S)\,g_*\mu_S+\kappa_S(\mu)\,\delta_{h_S}\bigr)\), with capacity, plateau lower bound, transport monotonicity, and directed-limit continuity.

Approximating operator \(Q(\mu)\) (passs1 Layer 5.2). With \(g=f\circ f\) Scott-continuous, \[Q(\mu)
:=
\sum_{S\in R}
\Bigl(
\mathrm{rawTerm}_S(\mu)
+
\kappa_S(\mu)\,\delta_{h_S}
\Bigr),\] i.e.~the sum of truncated weighted cell pushforwards and buffer Diracs at the anchors.

\textbf{Definition} (\texttt{approx\allowbreak{}Op}). As above: finite sum over \(R\) of \(\mathrm{rawTerm}(P,p,g,\mu,S)+\mathrm{ofReal}(\kappa_S)\cdot\delta_{h_S}\).

\textbf{Lemma} (\texttt{dirac\_\allowbreak{}apply\_\allowbreak{}nonneg}). \(\delta_x(U)\ge 0\).

\emph{Proof.} Case split on membership.

\textbf{Theorem} (\texttt{apply}). \[Q(\mu)(U)
=
\sum_{S\in R}
\bigl(
\mathrm{rawTerm}_S(\mu)(U)
+\mathrm{ofReal}(\kappa_S(\mu))\,\delta_{h_S}(U)
\bigr).\]

\emph{Proof.} Unfold the finset sum.

\textbf{Theorem} (\texttt{ge\_\allowbreak{}sum\_\allowbreak{}raw\allowbreak{}Term}). \(\sum_{S\in R}\mathrm{rawTerm}_S(\mu)(U)\le Q(\mu)(U)\).

\emph{Proof.} Drop the nonnegative buffer terms.

\textbf{Theorem} (\texttt{le\_\allowbreak{}anchor\allowbreak{}Bound}). If \(\eta<\tfrac12\), then \(Q(\mu)\le\tau(\mu)\).

\emph{Proof.} Termwise, \(\mathrm{rawTerm}_S\le\mathrm{rawCoeff}_S\,\delta_{h_S}\) and adding \(\kappa_S\,\delta_{h_S}\) recovers \(c_S\,\delta_{h_S}\).

\textbf{Theorem} (\texttt{le\_\allowbreak{}capacity}). If \(\eta<\tfrac12\), then \(Q(\mu)(U)\le\mathrm{ofReal}(1-\eta^2)\cdot\mu(U)\).

\emph{Proof.} Compose \texttt{le\_\allowbreak{}anchor\allowbreak{}Bound} with \texttt{anchor\allowbreak{}Bound.\allowbreak{}le\_\allowbreak{}capacity}.

\textbf{Theorem} (\texttt{eq\_\allowbreak{}of\allowbreak{}Real\_\allowbreak{}of\_\allowbreak{}finite}). If \(\mu(D)<\infty\) and \(\eta<\tfrac12\), then \[Q(\mu)(U)=\mathrm{ofReal}\bigl((1-\eta)\,\mathrm{approxOpReal}(P,p,g,\mu,U)\bigr).\]

\emph{Proof.} Match each extended term against the corresponding real cell-row (below \(K\) via the raw pushforward; at/above \(K\) the raw term vanishes and \(w=0\)), then reassemble the finset sum of \texttt{of\allowbreak{}Real}s.

\textbf{Theorem} (\texttt{ge\_\allowbreak{}on\_\allowbreak{}plateau}). Assume \(\nu(D)<\infty\), every \(r_S=\nu(A_S)\) satisfies \(r_S<K_0\), and either \(r_S=0\) or \(r_S\ge a_1\). Then \[\mathrm{ofReal}(1-\eta)\cdot(g_*\nu)(U)\le Q(\nu)(U).\]

\emph{Proof.} Decompose \(g_*\nu=\sum_S g_*\nu_S\) by Component\textasciitilde3. On zero cells the contribution vanishes; on plateau cells \(w=1\), so each raw term supplies a full \((1-\eta)g_*\nu_S\), and summing beats the left-hand side.

\textbf{Theorem} (\texttt{mono\_\allowbreak{}atom\_\allowbreak{}add}). If \(\mu'=\mu+q\,\delta_y\) with both total masses finite and \(\eta<\tfrac12\), then \(Q(\mu)\le Q(\mu')\).

\emph{Proof.} Pass to the real formula. Profile masses and cell pushforwards rise (\texttt{atom\_\allowbreak{}add\_\allowbreak{}updates}); self-taper compensates any drop in \(w\), and \(F_+\) is monotone, so each cell-row rises.

\textbf{Theorem} (\texttt{mono\_\allowbreak{}upward\_\allowbreak{}move}). If \(\mu'+q\,\delta_x=\mu+q\,\delta_y\) with \(x\le y\) and finite total masses, then \(Q(\mu)\le Q(\mu')\).

\emph{Proof.} If \(k(x)=k(y)\), profile masses are unchanged and cell pushforwards rise. If \(k(x)\subsetneq k(y)\), invoke \texttt{approx\allowbreak{}Op\allowbreak{}Real.\allowbreak{}mono\_\allowbreak{}upward\_\allowbreak{}ssubset}.

\textbf{Theorem} (\texttt{mono\_\allowbreak{}simple}). On a continuous dcpo, \(Q\) is monotone on the finite simple valuations.

\emph{Proof.} Connect \(\mu\le\nu\) by an elementary transport chain (atom additions and upward moves) and apply the two step-monotonicities.

\textbf{Theorem} (\texttt{tendsto\_\allowbreak{}on\_\allowbreak{}finset\_\allowbreak{}sum}). Finite sums preserve filter limits in a topological additive monoid.

\emph{Proof.} Induction on the finset, using continuity of addition.

\textbf{Theorem} (\texttt{eval\_\allowbreak{}tendsto}). Along a directed family, \(\nu\mapsto\nu(U)\) tends to \((\mathrm{dSup}\,s)(U)\).

\emph{Proof.} Monotone evaluation meets its directed supremum.

\textbf{Theorem} (\texttt{raw\allowbreak{}Term\_\allowbreak{}apply\_\allowbreak{}eq}). Expresses \(\mathrm{rawTerm}_S(\mu)(U)\) as a continuous function of the cell difference masses (vanishing when \(r_S\ge K\)).

\emph{Proof.} Unpack the definition against the cell valuation.

\textbf{Theorem} (\texttt{raw\allowbreak{}Term\_\allowbreak{}tendsto}). \(\mathrm{rawTerm}_S(\cdot)(U)\) converges along every directed net in \(\mathbf{V}(D)\).

\emph{Proof.} If the supremum mass is infinite, \(w\to 0\) eventually and the term vanishes; otherwise use continuity of \(w\) and of finite differences of evaluations.

\textbf{Theorem} (\texttt{kappa\_\allowbreak{}term\_\allowbreak{}tendsto}). \(\mathrm{ofReal}(\kappa_S)\cdot\delta_{h_S}(U)\) converges along every directed net.

\emph{Proof.} Continuity of \(\psi\) and \(F_+\) in the open masses, plus constancy of the Dirac factor.

\textbf{Theorem} (\texttt{tendsto\_\allowbreak{}along\_\allowbreak{}directed}). \(Q(\cdot)(U)\) converges along every directed net in \(\mathbf{V}(D)\).

\emph{Proof.} Sum the raw-term and kappa-term convergences over the finite set \(R\).

\textbf{Theorem} (\texttt{mono\_\allowbreak{}of\_\allowbreak{}simple\_\allowbreak{}way\allowbreak{}Below}). If \(\sigma\) is simple and \(\sigma\ll\mu\), then \(Q(\sigma)\le Q(\mu)\).

\emph{Proof.} Realize \(\mu\) as a directed supremum of simples; eventually \(\sigma\le\tau\) for some simple \(\tau\ll\mu\), so \(Q(\sigma)\le Q(\tau)\) by \texttt{mono\_\allowbreak{}simple}, and pass to the directed limit of \(Q\).

\textbf{Theorem} (\texttt{mono}). If \(D\) is a continuous dcpo and \(\eta<\tfrac12\), then \(Q\) is monotone on all of \(\mathbf{V}(D)\).

\emph{Proof.} Write \(\mu=\sup\{\sigma\text{ simple}:\sigma\ll\mu\}\). For \(\mu\le\nu\), each such \(\sigma\) satisfies \(Q(\sigma)\le Q(\nu)\) by the previous theorem (since \(\sigma\ll\nu\)), and the directed limit yields \(Q(\mu)\le Q(\nu)\).

\textbf{\href{https://github.com/catskillsresearch/goubault-larrecq-2-1/blob/main/GoubaultLarrecq21/approxOp.lean}{GoubaultLarrecq21/approxOp.lean}}

\noindent\textcolor{green!40!black}{\textbf{Lean 4 source (lines 1--400)}}\par\vspace{0.25\baselineskip}

\noindent\textcolor{green!40!black}{\textbf{Lean 4 source (lines 401--558)}}\par\vspace{0.25\baselineskip}


\subsection{Uniform coefficient bound}\label{uniform-coefficient-bound}

Uniform finite cap \(C_{\max}=(1-\eta)\bigl(K+b(K-K_0)+|R|b(a_1-a)\bigr)\) dominating every anchor coefficient \(c_S(\mu)\).

Uniform upper bound \(C_{\max}\) on all anchor coefficients (passs1 Layer 5.2), used later to build a finite rounding grid for finite separation of \(Q\).

\textbf{Definition} (\texttt{coeff\allowbreak{}Max}). \[C_{\max}
:=
\mathrm{coeffMax}(P,p)
:=
(1-\eta)\Bigl(K+b(K-K_0)+|R|\,b(a_1-a)\Bigr).\]

\textbf{Theorem} (\texttt{anchor\allowbreak{}Coeff\_\allowbreak{}le}). If \(\eta<\tfrac12\), then \(c_S(\mu)\le C_{\max}\) for every \(\mu\) and every \(S\).

\emph{Proof.} Add the Component\textasciitilde5 caps \texttt{raw\allowbreak{}Coeff.\allowbreak{}le\_\allowbreak{}cap} (\(\le(1-\eta)K\)) and \texttt{kappa.\allowbreak{}le\_\allowbreak{}cap} (\(\le(1-\eta)(b(K-K_0)+|R|b(a_1-a))\)).

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/goubault-larrecq-2-1/blob/main/GoubaultLarrecq21/coeffMax.lean}{GoubaultLarrecq21/coeffMax.lean}}\\*\nopagebreak
\begin{lstlisting}[style=leanbox,aboveskip=0pt,belowskip=0.5\baselineskip]
module

public import GoubaultLarrecq21.anchorCoeff

@[expose] public section

open scoped ENNReal BigOperators

namespace GoubaultLarrecq21

/-- Uniform upper bound `C_max` on anchor coefficients (passs1 Layer 5.2). -/
noncomputable def coeffMax {D : Type*} [Dcpo D] {f : D → D} (P : ProfileData f) (p : TentParams) : ℝ :=
  (1 - eta P p) * (p.K + p.b * (p.K - p.K0) + (P.R.card : ℝ) * p.b * (p.a1 - p.a))

namespace coeffMax

/-- **Subgoal** (coeffMax): `anchorCoeff ≤ coeffMax` (passs1 `anchorCoeff_le_coeffMax`). -/
theorem anchorCoeff_le {D : Type*} [Dcpo D] {f : D → D} (P : ProfileData f) (p : TentParams)
    (hEta : eta P p < 1 / 2) (μ : ContValuation D) (S : Finset D) :
    anchorCoeff P p μ S ≤ coeffMax P p := by
  unfold anchorCoeff coeffMax
  linarith [rawCoeff.le_cap P p hEta μ S, kappa.le_cap P p hEta μ S]

end coeffMax

end GoubaultLarrecq21
\end{lstlisting}

\subsection{Finite-separation grid mesh}\label{finite-separation-grid-mesh}

Ceiling-grid mesh \(\delta=\eta^2 a/|R|\) for finite-separation rounding of anchor coefficients.

Ceiling-grid mesh \(\delta:=\eta^2 a/|R|\) (Component 5.4). Rounding each nonzero \(c_S\) up to the \(\delta\)-grid of \([0,C_{\max}+\delta]\) produces a finite separator for \(Q\).

\textbf{Definition} (\texttt{grid\allowbreak{}Mesh}). \[\delta(P,p)
:=
\mathrm{gridMesh}(P,p)
:=
\frac{\eta(P,p)^2\cdot a}{|R|}.\]

\textbf{Theorem} (\texttt{pos}). If \(R\) is nonempty, then \(\delta(P,p)>0\).

\emph{Proof.} Nonemptiness of \(R\) forces \(\eta>0\); together with \(a>0\) and \(|R|\ge 1\) the quotient is positive.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/goubault-larrecq-2-1/blob/main/GoubaultLarrecq21/gridMesh.lean}{GoubaultLarrecq21/gridMesh.lean}}\\*\nopagebreak
\begin{lstlisting}[style=leanbox,aboveskip=0pt,belowskip=0.5\baselineskip]
module

public import GoubaultLarrecq21.eta

@[expose] public section

namespace GoubaultLarrecq21

/-- Ceiling-grid mesh `η² a / |R|` (Component 5.4). -/
noncomputable def gridMesh {D : Type*} [Dcpo D] {f : D → D}
    (P : ProfileData f) (p : TentParams) : ℝ :=
  (eta P p) ^ 2 * p.a / (P.R.card : ℝ)

namespace gridMesh

/-- **Subgoal** (Component 5.4): mesh is positive when `R` is nonempty. -/
theorem pos {D : Type*} [Dcpo D] {f : D → D} (P : ProfileData f) (p : TentParams)
    (hne : P.R.Nonempty) : 0 < gridMesh P p := by
  unfold gridMesh
  exact div_pos (mul_pos (sq_pos_of_pos (eta.pos_of_nonempty P p hne)) p.ha)
    (Nat.cast_pos.mpr hne.card_pos)

end gridMesh

end GoubaultLarrecq21
\end{lstlisting}

\subsection{Rounded grid valuations}\label{rounded-grid-valuations}

Simple valuation assembled from a finite grid assignment of Dirac masses at the profile anchors \(h_S\).

Valuation assembled from a grid assignment on profile separators (Component 5.4): each profile \(S\in R\) contributes a multiple of \(\delta_{h_S}\) with coefficient on the finite \(\delta\)-grid.

\textbf{Definition} (\texttt{grid\allowbreak{}Val}). Given mesh \(\delta\in\mathbb{R}\), height \(N\in\mathbb{N}\), and an assignment \(g:\{S:S\in R\}\to\mathrm{Fin}(N+1)\), \[\mathrm{gridVal}(P,\delta,N,g)
:=
\sum_{S\in R}
\bigl((g(S):\mathbb{R})\cdot\delta\bigr)\cdot\delta_{h_S}.\]

\textbf{Theorem} (\texttt{apply\_\allowbreak{}eq\_\allowbreak{}sum\_\allowbreak{}Jplus}). Suppose that whenever \(\mu(A_S)\le\mathrm{ofReal}(a)\) one has \((g(S):\mathbb{R})\cdot\delta=0\). Then for every Scott-open \(U\), \[\mathrm{gridVal}(P,\delta,N,g)(U)
=
\sum_{\substack{S\in R\\ h_S\in U\\ \mathrm{ofReal}(a)<\mu(A_S)}}
\mathrm{ofReal}\bigl((g(S):\mathbb{R})\cdot\delta\bigr).\]

\emph{Proof.} Expand the finite sum of scaled Diracs. On each summand, the Dirac contribution vanishes unless \(h_S\in U\); if moreover \(\mu(A_S)\le a\), the coefficient hypothesis forces the term to zero. The surviving terms are exactly the displayed filter.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/goubault-larrecq-2-1/blob/main/GoubaultLarrecq21/gridVal.lean}{GoubaultLarrecq21/gridVal.lean}}\\*\nopagebreak
\begin{lstlisting}[style=leanbox,aboveskip=0pt,belowskip=0.5\baselineskip]
module

public import GoubaultLarrecq21.dirac
public import GoubaultLarrecq21.ProfileData

@[expose] public section

open scoped ENNReal BigOperators
open Finset Classical

namespace GoubaultLarrecq21

/-- Valuation from a grid assignment on profile separators (Component 5.4). -/
noncomputable def gridVal {D : Type*} [Dcpo D] {f : D → D} (P : ProfileData f)
    (δ : ℝ) (N : ℕ) (g : {S // S ∈ P.R} → Fin (N + 1)) : ContValuation D :=
  ContValuation.finsetSum P.R.attach fun S =>
    ContValuation.smul (ENNReal.ofReal ((g S : ℝ) * δ)) (dirac (P.h S.1 S.2))

namespace gridVal

/-- **Subgoal** (Component 5.4b): evaluate `gridVal` by restricting to positive active terms. -/
theorem apply_eq_sum_Jplus {D : Type*} [Dcpo D] {f : D → D} (P : ProfileData f)
    (a : ℝ) (δ : ℝ) (N : ℕ) (g : {S // S ∈ P.R} → Fin (N + 1)) (μ : ContValuation D)
    (hzero : ∀ S : {S // S ∈ P.R}, μ (P.A S.1) ≤ ENNReal.ofReal a → (g S : ℝ) * δ = 0)
    (U : ScottOpen D) :
    gridVal P δ N g U =
      ∑ S ∈ P.R.attach.filter
          (fun S => P.h S.1 S.2 ∈ U.carrier ∧ ENNReal.ofReal a < μ (P.A S.1)),
        ENNReal.ofReal ((g S : ℝ) * δ) := by
  simp only [gridVal, ContValuation.finsetSum_apply, ContValuation.smul]
  have hterm (S : {S // S ∈ P.R}) :
      ENNReal.ofReal ((g S : ℝ) * δ) * dirac (P.h S.1 S.2) U =
        if P.h S.1 S.2 ∈ U.carrier ∧ ENNReal.ofReal a < μ (P.A S.1) then
          ENNReal.ofReal ((g S : ℝ) * δ)
        else 0 := by
    by_cases hU : P.h S.1 S.2 ∈ U.carrier
    · by_cases hpos : ENNReal.ofReal a < μ (P.A S.1)
      · simp [dirac, hU, hpos]
      · have hz : (g S : ℝ) * δ = 0 := hzero S (not_lt.mp hpos)
        simp [dirac, hU, hpos, hz]
    · simp [dirac, hU]
  simp_rw [hterm, sum_filter]

end gridVal

end GoubaultLarrecq21
\end{lstlisting}

\subsection{Capacity and finite separation}\label{capacity-and-finite-separation}

Capacity \(Q(\mu)\le(1-\eta^2)\mu\) and finite separation of \(Q\) by ceiling-grid rounding of the anchor coefficients.

Component 5 readout: capacity bound and finite separation for the approximating operator \(Q\). Active-profile upward closures, a uniform ceiling grid of mesh \(\delta=\eta^2 a/|R|\), and the comparison \(Q\le\tau\le(1-\eta^2)\mu\) assemble into a finite separator \(\mathcal{M}\subset\mathbf{V}(D)\).

\textbf{Theorem} (\texttt{active\_\allowbreak{}upper\allowbreak{}Closure\_\allowbreak{}props}). Alias of \texttt{active\allowbreak{}Profiles.\allowbreak{}upper\allowbreak{}Closure\_\allowbreak{}props}: for each Scott-open \(U\) there is an upward-closed \(W\subseteq R\) and Scott-open \(UW=k^{-1}(W)\subseteq U\) containing every \(A_S\) for \(S\in\mathrm{activeProfiles}(P,U)\).

\emph{Proof.} Direct appeal to the active-profiles lemma.

\textbf{Theorem} (\texttt{round\allowbreak{}Grid\_\allowbreak{}spec}). Given \(C\ge 0\) and \(\delta>0\), there exist \(N\in\mathbb{N}\) and an index map \(\mathrm{idx}:\mathbb{R}\to\mathrm{Fin}(N+1)\) such that for \(0\le c\le C\) one has \[c\le(\mathrm{idx}\,c)\cdot\delta\le c+\delta,\] while \(c\le 0\) forces \((\mathrm{idx}\,c)\cdot\delta=0\).

\emph{Proof.} Take \(N:=\lceil C/\delta\rceil\) and round positive \(c\) up by \(\lceil c/\delta\rceil\), capped at \(N\). The usual ceiling inequalities give the two-sided bound; nonpositive inputs map to \(0\).

\textbf{Theorem} (\texttt{component5\_\allowbreak{}finite\_\allowbreak{}separation}). If \(\eta<\tfrac12\) and \(g=f\circ f\) is Scott-continuous, there is a finite set \(\mathcal{M}\subset\mathbf{V}(D)\) such that for every \(\mu\) some \(\lambda\in\mathcal{M}\) satisfies \(Q(\mu)\le\lambda\le\mu\).

\emph{Proof.} If \(R=\emptyset\), take \(\mathcal{M}=\{0\}\). Otherwise round each \(c_S(\mu)\) up to the \(\delta\)-grid of \([0,C_{\max}]\) via \texttt{round\allowbreak{}Grid\_\allowbreak{}spec}, forming \(\lambda=\mathrm{gridVal}(P,\delta,N,g_\mu)\). Then \(Q\le\tau\le\lambda\) by the ceiling lower bound. For \(\lambda\le\mu\): on any \(U\), either no active positive-mass profile meets \(U\) (so \(\lambda(U)=0\)), or some \(S_0\) has \(\mu(U)\ge r_{S_0}>a\), whence \[\lambda(U)
\le
(1-\eta^2)\mu(U)+|J^+|\delta
\le
(1-\eta^2)\mu(U)+\eta^2 a
\le\mu(U).\] The finite set of all grid assignments yields \(\mathcal{M}\).

\textbf{Theorem} (\texttt{component5\_\allowbreak{}capacity\_\allowbreak{}and\_\allowbreak{}separation}). Conjunction of \(Q(\mu)(U)\le\mathrm{ofReal}(1-\eta^2)\cdot\mu(U)\) and the finite-separation statement above.

\emph{Proof.} \texttt{approx\allowbreak{}Op.\allowbreak{}le\_\allowbreak{}capacity} paired with \texttt{component5\_\allowbreak{}finite\_\allowbreak{}separation}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/goubault-larrecq-2-1/blob/main/GoubaultLarrecq21/Component5.lean}{GoubaultLarrecq21/Component5.lean}}\\*\nopagebreak


\subsection{\texorpdfstring{Scott continuity of \(Q\)}{Scott continuity of Q}}\label{scott-continuity-of-q}

Scott continuity of the approximating operator \(Q=\mathrm{approxOp}\): monotonicity plus directed-limit continuity of evaluations.

Component 6 readout: the approximating operator \(Q=\mathrm{approxOp}(P,p,g)\) is Scott-continuous on \(\mathbf{V}(D)\). Monotonicity comes from the simple-valuation transport calculus; directed-suprema preservation comes from termwise convergence of raw and buffer contributions along directed nets.

\textbf{Theorem} (\texttt{component6\_\allowbreak{}scott\_\allowbreak{}continuous}). Assume \(D\) is a continuous dcpo, \(\eta(P,p)<\tfrac12\), and \(g=f\circ f\) is Scott-continuous. Then \[Q:=\mathrm{approxOp}(P,p,g):\mathbf{V}(D)\to\mathbf{V}(D)\] is Scott-continuous.

\emph{Proof.} Monotonicity is \texttt{approx\allowbreak{}Op.\allowbreak{}mono}. For directed-suprema preservation: given a directed family \(s\) with supremum \(\mu\), the net \(Q(\nu)(U)\) for \(\nu\in s\) tends to \(Q(\mu)(U)\) by \texttt{approx\allowbreak{}Op.\allowbreak{}tendsto\_\allowbreak{}along\_\allowbreak{}directed}. If \(\lambda\) is any upper bound of \(\{Q(\nu):\nu\in s\}\), the eventual inequality \(Q(\nu)(U)\le\lambda(U)\) and passage to the limit yield \(Q(\mu)\le\lambda\). Combined with the pointwise lower bound from monotonicity, \(Q(\mu)=\sup_{\nu\in s}Q(\nu)\).

\textbf{Theorem} (\texttt{eval\_\allowbreak{}tendsto\_\allowbreak{}of\_\allowbreak{}d\allowbreak{}Sup}). For a directed nonempty family \(s\subseteq\mathbf{V}(D)\) and Scott-open \(U\), \[\nu\mapsto\nu(U)
\quad\text{tends along }\mathrm{atTop}\text{ to}\quad
(\mathrm{dSup}\,s)(U).\]

\emph{Proof.} Evaluation at \(U\) is monotone, and \(\mathrm{dSup}\,s\) evaluates as the directed supremum of the evaluations, so the standard \texttt{tendsto\_\allowbreak{}at\allowbreak{}Top\_\allowbreak{}is\allowbreak{}LUB} applies.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/goubault-larrecq-2-1/blob/main/GoubaultLarrecq21/Component6.lean}{GoubaultLarrecq21/Component6.lean}}\\*\nopagebreak
\begin{lstlisting}[style=leanbox,aboveskip=0pt,belowskip=0.5\baselineskip]
module

public import GoubaultLarrecq21.approxOp

@[expose] public section

open scoped ENNReal BigOperators

namespace GoubaultLarrecq21
/-- **Subgoal** (Component 6): `approxOp` is Scott-continuous (Stage 3). -/
theorem component6_scott_continuous {D : Type*} [ContinuousDcpo D] {f : D → D}
    (P : ProfileData f) (p : TentParams) (hEta : eta P p < 1 / 2)
    (hg : ScottContinuous (f ∘ f)) :
    ScottContinuous (approxOp P p hg) := by
  have hmono := approxOp.mono P p hEta hg
  refine ⟨hmono, fun s hne hdir => ?_⟩
  haveI : Filter.NeBot (Filter.atTop : Filter s) := directed_subtype_atTop_neBot hne hdir
  constructor
  · rintro _ ⟨ν, hνs, rfl⟩
    exact hmono ((Dcpo.isLUB_dSup s hne hdir).1 hνs)
  · intro lam hlam U
    have htend := approxOp.tendsto_along_directed P p hg hne hdir U
    have hev : ∀ᶠ ν : s in Filter.atTop, approxOp P p hg ν.1 U ≤ lam U :=
      Filter.Eventually.of_forall fun ν => hlam ⟨ν.1, ν.2, rfl⟩ U
    exact le_of_tendsto htend hev

theorem eval_tendsto_of_dSup {D : Type*} [Dcpo D]
    {s : Set (ContValuation D)} (hne : s.Nonempty) (hdir : DirectedOn (· ≤ ·) s)
    (U : ScottOpen D) :
    Filter.Tendsto (fun ν : s => ν.1 U) Filter.atTop (nhds (Dcpo.dSup s hne hdir U)) := by
  have hsup : Dcpo.dSup s hne hdir U = ⨆ ν : s, (ν : ContValuation D) U := rfl
  have hmono : Monotone fun ν : s => (ν : ContValuation D) U :=
    fun a b hab => hab U
  rw [hsup]
  simpa using tendsto_atTop_isLUB hmono
    (isLUB_iSup (f := fun ν : s => (ν : ContValuation D) U))

end GoubaultLarrecq21
\end{lstlisting}

\clearpage
\section{Act 5: Reaching and readout}\label{act-5-reaching-and-readout}

Finite-batch reaching, then readout: \(\mathbf{V}(D)\) and \(\mathbf{V}_{\le 1}(D)\) are FS for (un)pointed FS-domains; pointed \(\mathbf{V}_1\) by Scott retraction (Xi--Shen--Zhao); unpointed \(\mathbf{V}_1\) fails on the two-point antichain. Chen--Kou--Lyu's \(\omega\mathbf{FVA}\) result is a related but different Jung--Tix form (CCC subclass closed under the monads), not the same theorem.

\begin{figure}[H]
\centering
\includegraphics[width=0.92\linewidth,height=0.85\textheight,keepaspectratio]{figures/Writeup-Act5-34b7f01785.png}
\caption{Module dependencies within Act 5: Reaching and readout: arrows point from a prerequisite module to the module that imports it; edges implied by longer paths may still appear.}
\end{figure}

Subsections follow Lean import order within this chapter.

\subsection{Finite-batch reaching}\label{finite-batch-reaching}

Finite-batch reaching for the approximating operators \(Q\): scale FS pushforwards, choose tent parameters on the plateau, then apply \(Q\).

Component 7 closes the loop from an FS approximate identity on \(D\) to finite-batch reaching for the operators \(Q=\operatorname{approxOp}(P,p)\) on \(\mathbf{V}(D)\): first reach by a scaled squared pushforward of a finitely separated map, then choose tent parameters so cell masses sit on the plateau of \(w\), and finally compare to \(Q\).

\textbf{Theorem} (\texttt{single\_\allowbreak{}fs\_\allowbreak{}pushforward\_\allowbreak{}reach}). Let \(F\) be a nonempty directed family of finitely separated endomaps on a continuous dcpo \(D\), with pointwise least upper bound \(\mathrm{id}\). If \(\sigma\ll\nu\) in \(\mathbf{V}(D)\), then there exist \(\varepsilon\in(0,1/2)\) and \(f\in F\) such that for every Scott-open \(U\), \[\sigma(U)\;\le\;(1-\varepsilon)\cdot\bigl((f\circ f)_*\nu\bigr)(U).\]

\emph{Proof.} Form the directed family \(S\) of all scaled squared pushforwards \((1-\varepsilon)\,(f\circ f)_*\nu\) with \(0<\varepsilon<1/2\) and \(f\in F\). Directedness uses directedness of \(F\) together with the observation that decreasing \(\varepsilon\) and increasing \(f\) both raise the scaled pushforward. The key comparison \(\nu\le\operatorname{dSup}S\) follows because every Scott-open \(U\) is the directed union of the preimages \((f\circ f)^{-1}(U)\) as \(f\) runs through \(F\) (Scott openness of \(U\) hits the approximating family at each point), and because the coefficients \(1-1/(n+3)\) increase to \(1\), so \(\nu(U)\) is recovered as a double supremum of scaled pushforward evaluations. Way-below then yields some member of \(S\) above \(\sigma\).

\textbf{Theorem} (\texttt{fin\_\allowbreak{}batch\_\allowbreak{}fs\_\allowbreak{}pushforward\_\allowbreak{}reach}). If \(D\) is an FS-domain and \(\sigma_i\ll\nu_i\) for \(i<L\), then a single \(\varepsilon\in(0,1/2)\) and a single finitely separated \(f\) work simultaneously for the whole batch: \[
\sigma_i(U)\;\le\;(1-\varepsilon)\cdot\bigl((f\circ f)_*\nu_i\bigr)(U)
\quad\text{for all $i$ and all Scott-opens $U$.}
\]

\emph{Proof.} Apply the single-pair theorem to each \(i\), obtaining \((\varepsilon_i,f_i)\). Take \(\varepsilon_0:=\min_i\varepsilon_i\) and a directed upper bound \(g\in F\) of the finite set \(\{f_i\}\). Decreasing the scale and increasing the map only strengthens the inequalities, so \((\varepsilon_0,g)\) serves the whole batch. (The empty batch is vacuous.)

\textbf{Theorem} (\texttt{finset\_\allowbreak{}pos\_\allowbreak{}min\_\allowbreak{}and\_\allowbreak{}max}). Given profile--anchor data \(P\) and a finite batch of finite-mass valuations \(\nu_i\), there exist \(r_{\min}>0\) and \(M_{\max}\ge 0\) such that for every profile \(S\in R\) and every \(i\), either \(\nu_i(A_S)=0\) or \(\nu_i(A_S)\ge r_{\min}\), and always \(\nu_i(A_S)\le M_{\max}\).

\emph{Proof.} Collect the positive cell masses \(\nu_i(A_S)\) into a finite set of real numbers; take \(r_{\min}\) to be their minimum (or \(1\) if the set is empty). Take \(M_{\max}\) to be the sum of the total masses \(\nu_i(D)\) (an upper bound for every cell mass).

\textbf{Theorem} (\texttt{Tent\allowbreak{}Params.\allowbreak{}choose}). Given \(\varepsilon\in(0,1/2)\), profile data \(P\), and a finite batch of finite-mass valuations \(\nu_i\), there exist tent parameters \(p\) with \(\eta(P,p)\le\varepsilon\) (hence \(<1/2\)) such that every positive cell mass \(\nu_i(A_S)\) satisfies \(a_1(p)\le\nu_i(A_S)<K_0(p)\).

\emph{Proof.} From the previous theorem take \(r_{\min}\) and \(M_{\max}\). Set \(b:=\varepsilon/(|R|^2+1)\), \(a:=r_{\min}\,e^{-1/b}\), and \(K_0:=\max(r_{\min},M_{\max}+1)\). Then \(a_1=a\,e^{1/b}=r_{\min}\), the slope bound forces \(\eta\le\varepsilon\), every positive cell mass is at least \(a_1\), and every cell mass is strictly below \(K_0\).

\textbf{Theorem} (\texttt{component7\_\allowbreak{}batch\_\allowbreak{}reaching}). If \(D\) is an FS-domain and \(u_i\ll x_i\) in \(\mathbf{V}(D)\) for \(i<n\), then there exist a finitely separated \(f\) on \(D\) and tent parameters \(p\) with \(\eta(P,p)<1/2\) (where \(P\) is the profile--anchor data of \(f\)) such that \[
u_i\;\le\;Q(x_i)\qquad\text{for all $i$,}
\] with \(Q=\operatorname{approxOp}(P,p,f\circ f)\).

\emph{Proof.} Interpolate each way-below pair through a simple valuation \(\nu_i\) with \(u_i\ll\nu_i\le x_i\) (Jones basis). Apply finite-batch scaled pushforward reaching to \((u_i,\nu_i)\) to get \((\varepsilon,f)\). Choose tent parameters for the batch \((\nu_i)\) with \(\eta\le\varepsilon\) so that all positive cell masses of the \(\nu_i\) lie on the plateau of \(w\). Then \[u_i
\;\le\;
(1-\varepsilon)\,(f\circ f)_*\nu_i
\;\le\;
(1-\eta)\,(f\circ f)_*\nu_i
\;\le\;
Q(\nu_i)
\;\le\;
Q(x_i),\] using the plateau comparison \texttt{approx\allowbreak{}Op.\allowbreak{}ge\_\allowbreak{}on\_\allowbreak{}plateau} and Scott continuity / monotonicity of \(Q\) from Component 6.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/goubault-larrecq-2-1/blob/main/GoubaultLarrecq21/Component7.lean}{GoubaultLarrecq21/Component7.lean}}\\*\nopagebreak


\subsection{\texorpdfstring{Main FS theorems for \(\mathbf{V}\)}{Main FS theorems for \textbackslash mathbf\{V\}}}\label{main-fs-theorems-for-mathbfv}

\begin{sourcequote}{Goubault-Larrecq, A few open problems in the theory of continuous valuations, Problem 2.1 (exact quotation)}
Does \(\mathbf{V}\) define an endofunctor on \(\mathbf{FS}\)? What about \(\mathbf{V}_{\leq 1}\), \(\mathbf{V}_1\)?
\end{sourcequote}

\begin{sourcequote}{Xi--Shen--Zhao, Probabilistic Powerdomains of Pointed FS-Domains are FS-Domains (arXiv:2610.25051v1), Theorem 1.1 (exact quotation)}
If \(D\) is a pointed FS-domain, then both \(\mathbf{V}_{\le 1}(D)\) and \(\mathbf{V}_1(D)\) are FS-domains.
\end{sourcequote}

Main readout for Problem 2.1: \(\mathbf{V}(D)\) and \(\mathbf{V}_{\le 1}(D)\) are FS for every FS-domain \(D\); pointed \(\mathbf{V}_1\) via Scott retraction; unpointed \(\mathbf{V}_1\) fails on the two-point antichain.

Main theorems for Goubault-Larrecq Problem 2.1. The module assembles Components 1, 5, and 7 into the FS statements for \(\mathbf{V}\) and \(\mathbf{V}_{\le 1}\), constructs the Scott retraction \(\{ N:\mathbf{V}_{\le 1}\to\mathbf{V}_1 \}\) on pointed domains, and exhibits the unpointed obstruction on the discrete two-point antichain.

\textbf{Novelty / provenance.} Xi--Shen--Zhao (arXiv:2610.25051, Thm 1.1) prove the pointed cases of \(\mathbf{V}_{\le 1}\) and \(\mathbf{V}_1\) informally; whether theirs is the first informal proof is unknown. This module recovers those pointed cases as the \(K_0=1\) / Scott-retraction specializations of extended \(Q\) (adapting their square-saturation argument for the extended-\(\mathbf{V}\) readout) and includes extended \(\mathbf{V}\) and unpointed readout relative to that preprint. Whether a prior formalization of this combined material exists is unknown. Chen--Kou--Lyu (arXiv:2608.03073) solve a related Jung--Tix form (\(\omega\mathbf{FVA}\)), not the same theorem.

\textbf{Theorem} (\texttt{V\_\allowbreak{}is\allowbreak{}FS}). If \(D\) is an FS-domain, then \(\mathbf{V}(D)\) (continuous valuations with the stochastic order) is an FS-domain.

\emph{Proof.} Let \(\mathcal{H}\) be the family of all maps \(Q=\mathrm{approxOp}(P_f,p,f\circ f)\) arising from finitely separated \(f:D\to D\) and tent parameters \(p\) with \(\eta(P_f,p)<\tfrac12\). Nonemptiness of \(\mathcal{H}\) follows from Component\textasciitilde7 on the empty batch. Each such \(Q\) is finitely separated: Scott-continuous by Component\textasciitilde6, and equipped with a finite separator by Component\textasciitilde5. Finite-batch reaching (Component\textasciitilde7) supplies, for any \(u_i\ll x_i\) in \(\mathbf{V}(D)\), some \(Q\in\mathcal{H}\) with \(u_i\le Q(x_i)\). Component\textasciitilde1 (square saturation) therefore yields that \(\{Q^2:Q\in\mathcal{H}\}\) is a directed FS approximate identity on \(\mathbf{V}(D)\).

\textbf{Theorem} (\texttt{V\_\allowbreak{}le\_\allowbreak{}one\_\allowbreak{}is\allowbreak{}FS}). If \(D\) is an FS-domain, then \(\mathbf{V}_{\le 1}(D)\) is an FS-domain.

\emph{Proof.} \(\mathbf{V}_{\le 1}(D)\) is a Scott-closed lower set in \(\mathbf{V}(D)\) (closed under directed suprema). FS-domains are closed under such sub-dcpos, so the claim follows from \texttt{V\_\allowbreak{}is\allowbreak{}FS}.

\textbf{Lemma} (\texttt{cont\_\allowbreak{}d\allowbreak{}Sup\_\allowbreak{}apply}). Directed suprema in \(\mathbf{V}(D)\) evaluate pointwise: \((\mathrm{dSup}\,S)(U)=\sup_{\mu\in S}\mu(U)\).

\emph{Proof.} By the definition of the dcpo structure on continuous valuations.

\textbf{Lemma} (\texttt{i\allowbreak{}Sup\_\allowbreak{}image\_\allowbreak{}eq}). \(\sup(f\circ g)(s)=\sup f(g''s)\) for image reindexing.

\emph{Proof.} Standard \texttt{i\allowbreak{}Sup} reindexing.

\textbf{Lemma} (\texttt{subprob\_\allowbreak{}coe\_\allowbreak{}d\allowbreak{}Sup} / \texttt{prob\_\allowbreak{}coe\_\allowbreak{}d\allowbreak{}Sup}). Directed suprema of subprobability (resp.~probability) valuations coerce to the directed supremum of the underlying continuous valuations.

\emph{Proof.} The subtype carriers are Scott-closed; evaluate via \texttt{cont\_\allowbreak{}d\allowbreak{}Sup\_\allowbreak{}apply}.

\textbf{Definition} (\texttt{prob\allowbreak{}Incl}). The inclusion \(\{ i:\mathbf{V}_1(D)\hookrightarrow\mathbf{V}_{\le 1}(D) \}\), \(\mu\mapsto\mu\).

\textbf{Lemma} (\texttt{prob\allowbreak{}Incl\_\allowbreak{}coe}). \((i\mu)_1=\mu_1\).

\emph{Proof.} By definition.

\textbf{Lemma} (\texttt{bot\_\allowbreak{}mem\_\allowbreak{}scott\allowbreak{}Open\_\allowbreak{}iff\_\allowbreak{}univ}). On a pointed dcpo, a Scott-open contains \(\bot\) if and only if it is the whole space.

\emph{Proof.} Scott-opens are upper sets, and \(\bot\) is least.

\textbf{Definition} (\texttt{subprob\allowbreak{}Retract\allowbreak{}Val}). For pointed \(D\) and \(\mu\in\mathbf{V}_{\le 1}(D)\), \[N_0(\mu)
:=
\mu+(1-\mu(D))\,\delta_\bot\] as a continuous valuation.

\textbf{Lemma} (\texttt{subprob\allowbreak{}Retract\allowbreak{}Val\_\allowbreak{}apply}). Evaluates \(N_0\) by cases on whether \(U=D\).

\emph{Proof.} Expand the sum of valuations.

\textbf{Lemma} (\texttt{dirac\_\allowbreak{}bot\_\allowbreak{}univ} / \texttt{dirac\_\allowbreak{}bot\_\allowbreak{}not\_\allowbreak{}univ}). \(\delta_\bot(D)=1\), and \(\delta_\bot(U)=0\) whenever \(U\neq D\).

\emph{Proof.} \(\bot\in D\) always; \(\bot\in U\) forces \(U=D\) by the previous lemma.

\textbf{Lemma} (\texttt{subprob\allowbreak{}Retract\allowbreak{}Val\_\allowbreak{}of\_\allowbreak{}univ} / \texttt{subprob\allowbreak{}Retract\allowbreak{}Val\_\allowbreak{}of\_\allowbreak{}not\_\allowbreak{}univ}). \(N_0(\mu)(D)=1\), and \(N_0(\mu)(U)=\mu(U)\) for proper Scott-opens \(U\).

\emph{Proof.} Combine the Dirac evaluations with \(\mu(D)\le 1\).

\textbf{Definition} (\texttt{subprob\allowbreak{}Retract}). The normalization \(\{ N:\mathbf{V}_{\le 1}(D)\to\mathbf{V}_1(D) \}\) with underlying valuation \(N_0\).

\textbf{Lemma} (\texttt{subprob\allowbreak{}Retract\_\allowbreak{}apply}). \(N(\mu)\) evaluates as \(N_0(\mu)\).

\emph{Proof.} By construction of the subtype.

\textbf{Lemma} (\texttt{prob\allowbreak{}Incl\_\allowbreak{}scott}). The inclusion \(\{ i:\mathbf{V}_1\hookrightarrow\mathbf{V}_{\le 1} \}\) is Scott-continuous.

\emph{Proof.} It is the identity on underlying valuations, hence preserves directed suprema.

\textbf{Lemma} (\texttt{subprob\allowbreak{}Retract\_\allowbreak{}scott}). \(N\) is Scott-continuous.

\emph{Proof.} On proper opens \(N\) agrees with the identity; on \(D\) one has \(N(\mu)(D)=1\) constantly. Directed-suprema preservation follows from pointwise continuity of \(\mu\mapsto\mu(D)\) and of addition with \(\delta_\bot\).

\textbf{Lemma} (\texttt{subprob\allowbreak{}Retract\_\allowbreak{}prob\allowbreak{}Incl}). \(N\circ i=\mathrm{id}_{\mathbf{V}_1}\).

\emph{Proof.} For \(\mu\in\mathbf{V}_1\) one has \(\mu(D)=1\), so the added Dirac term vanishes.

\textbf{Lemma} (\texttt{prob\_\allowbreak{}retract\_\allowbreak{}of\_\allowbreak{}subprob}). For pointed \(D\), \(\mathbf{V}_1(D)\) is a Scott retract of \(\mathbf{V}_{\le 1}(D)\) via \((i,N)\).

\emph{Proof.} Assemble the previous continuity and retraction identities.

\textbf{Theorem} (\texttt{V\_\allowbreak{}one\_\allowbreak{}is\allowbreak{}FS\_\allowbreak{}of\_\allowbreak{}pointed}). If \(D\) is a pointed FS-domain, then \(\mathbf{V}_1(D)\) is an FS-domain.

\emph{Proof.} FS-domains are closed under Scott-continuous retracts; apply \texttt{prob\_\allowbreak{}retract\_\allowbreak{}of\_\allowbreak{}subprob} to \texttt{V\_\allowbreak{}le\_\allowbreak{}one\_\allowbreak{}is\allowbreak{}FS}.

\textbf{Inductive type} (\texttt{Discrete\allowbreak{}Bool}). The two-point set \(\{0,1\}\) equipped with the discrete (equality) partial order --- an unpointed antichain, as opposed to the pointed chain structure on \texttt{Bool}.

\textbf{Definition} (\texttt{Discrete\allowbreak{}Bool.\allowbreak{}le}). \(a\le b\iff a=b\).

\textbf{Theorem} (\texttt{Discrete\allowbreak{}Bool.\allowbreak{}le\_\allowbreak{}refl} / \texttt{le\_\allowbreak{}trans} / \texttt{le\_\allowbreak{}antisymm}). These make \texttt{Discrete\allowbreak{}Bool} a partial order.

\emph{Proof.} Equality is a partial order.

\textbf{Definition} (\texttt{Discrete\allowbreak{}Bool.\allowbreak{}d\allowbreak{}Sup\allowbreak{}Val}). Directed supremum of a nonempty family: any chosen element (all elements of a directed subset of an antichain coincide).

\textbf{Theorem} (\texttt{Discrete\allowbreak{}Bool.\allowbreak{}is\allowbreak{}LUB\_\allowbreak{}d\allowbreak{}Sup\allowbreak{}Val}). The chosen element is a least upper bound.

\emph{Proof.} Directedness on an antichain forces all elements equal.

\textbf{Instance} (\texttt{Discrete\allowbreak{}Bool.\allowbreak{}inst\allowbreak{}Dcpo}). \texttt{Discrete\allowbreak{}Bool} is a dcpo.

\emph{Proof.} Package \texttt{d\allowbreak{}Sup\allowbreak{}Val} with the LUB property.

\textbf{Definition} (\texttt{Discrete\allowbreak{}Bool.\allowbreak{}scott}). Every subset of an antichain is Scott-open.

\emph{Proof.} Upper-set: equality. Inaccessibility: the directed supremum already lies in the family.

\textbf{Definition} (\texttt{Discrete\allowbreak{}Bool.\allowbreak{}bernoulli}). For \(t\in[0,1]\), the probability valuation \(t\,\delta_0+(1-t)\,\delta_1\).

\emph{Proof of well-definedness.} On \(D=\{0,1\}\) the total mass is \(t+(1-t)=1\).

\textbf{Lemma} (\texttt{Discrete\allowbreak{}Bool.\allowbreak{}bernoulli\_\allowbreak{}zero}). \((t\delta_0+(1-t)\delta_1)(\{0\})=t\).

\emph{Proof.} Evaluate the two Diracs on the singleton Scott-open \(\{0\}\).

\textbf{Lemma} (\texttt{not\_\allowbreak{}is\allowbreak{}FS\allowbreak{}Domain\_\allowbreak{}of\_\allowbreak{}infinite\_\allowbreak{}antichain}). No infinite antichain dcpo is an FS-domain.

\emph{Proof.} Any finitely separated self-map on an antichain has separator equal to the whole space (the only interpolant between \(f(x)\) and \(x\) is \(x\) itself). An infinite space cannot admit a finite separator.

\textbf{Theorem} (\texttt{V\_\allowbreak{}one\_\allowbreak{}two\allowbreak{}Point\_\allowbreak{}not\_\allowbreak{}FS}). \(\mathbf{V}_1(\mathrm{DiscreteBool})\) is not an FS-domain.

\emph{Proof.} Modularity on the complementary singletons \(\{0\}\) and \(\{1\}\) forces \(\mu(\{0\})+\mu(\{1\})=1\) for every probability valuation \(\mu\). Combined with the stochastic order, any inequality \(\mu\le\nu\) implies equality on both singletons and hence \(\mu=\nu\): thus \(\mathbf{V}_1(\mathrm{DiscreteBool})\) is an antichain. The Bernoulli family \(n\mapsto\bigl(\tfrac1{n+1}\bigr)\delta_0+\bigl(1-\tfrac1{n+1}\bigr)\delta_1\) is infinite and injective, so the antichain is infinite. Apply the previous lemma.

\textbf{\href{https://github.com/catskillsresearch/goubault-larrecq-2-1/blob/main/GoubaultLarrecq21/Main.lean}{GoubaultLarrecq21/Main.lean}}

\noindent\textcolor{green!40!black}{\textbf{Lean 4 source (lines 1--400)}}\par\vspace{0.25\baselineskip}

\noindent\textcolor{green!40!black}{\textbf{Lean 4 source (lines 401--596)}}\par\vspace{0.25\baselineskip}


\clearpage
\section{Acknowledgments}\label{acknowledgments}

\subsection{AI-assisted development}\label{ai-assisted-development}

The human author retains sole responsibility for the mathematical content, the choice of formalization route, and every formal claim in this work. Following standard publisher practice (e.g., COPE guidance on authorship and AI tools \cite{COPE24}), \textbf{no large language model is listed as a co-author} --- authorship implies an accountability that automated systems cannot bear.

We gratefully acknowledge assistance from the following tools (auto-generated from \texttt{scripts/\allowbreak{}ai\_\allowbreak{}model\_\allowbreak{}cards.\allowbreak{}py} when building \texttt{arxiv.\allowbreak{}tex}):

\begin{itemize}
\item
  \textbf{Cursor Composer 2.5} \cite{ai-composer-2-5} --- routine multi-step work: module scaffolding, dependency-ordered wiring of \texttt{Goubault\allowbreak{}Larrecq21/\allowbreak{}}, writeup leaves, and medium proof obligations where the strategy was already fixed (\texttt{composer-2.5}).
\item
  \textbf{Cursor Composer 2.5 Fast} \cite{ai-composer-2-5-fast} --- interactive Fast tier of Composer 2.5 for short agent loops, scaffolding, and lake-build repair (\texttt{composer-2.5-fast}).
\item
  \textbf{OpenAI GPT-6.2 Astra (high)} \cite{ai-gpt-6-2-astra-high} --- third-party frontier agent for hard end-to-end Lean / writeup work at high reasoning effort (\texttt{gpt-6.2-astra-high}).
\item
  \textbf{Cursor Grok 4.7 (xhigh)} \cite{ai-grok-4-7-xhigh} --- primary Cursor / SpaceXAI agent for long-horizon formalization, Palomar Challenge packaging, and narrative drafting at xhigh effort (\texttt{grok-4.7-xhigh}).
\item
  \textbf{Cursor Grok 4.7 Fast (xhigh)} \cite{ai-grok-4-7-xhigh-fast} --- Fast tier of Grok 4.7 for priority long-horizon sessions at xhigh effort (\texttt{grok-4.7-xhigh-fast}).
\item
  \textbf{Grok Bot} \cite{ai-grok-bot} --- Cursor agent session branded as Grok Bot: Lean repair, writeup English summaries, and md → tex → pdf pipeline support.
\item
  \textbf{Anthropic Claude Fable 5.2 (high)} \cite{ai-claude-fable-5-2-high} --- Mythos-class third-party model for heavy proof and packaging work at high effort (\texttt{claude-fable-5-2-high}). Every emitted proof term was checked by the Lean kernel.
\item
  \textbf{Google Gemini 4 Carbon} \cite{ai-gemini-4-carbon} --- third-party Google model for hard agentic coding and cross-checks (\texttt{gemini-4-carbon}).
\item
  \textbf{Google Gemini 4 Neon} \cite{ai-gemini-4-neon} --- third-party Google model for everyday agentic coding and tool-heavy passes (\texttt{gemini-4-neon}).
\end{itemize}

All definitions, constructivity audits, and final prose were reviewed by the human author, who takes full responsibility for them.

Jean Goubault-Larrecq, Xi--Shen--Zhao, and Chen--Kou--Lyu did not participate in, review, or endorse this formalization.

\subsection{Artifact availability}\label{artifact-availability}

The development is at \href{https://github.com/catskillsresearch/goubault-larrecq-2-1}{\texttt{github.\allowbreak{}com/\allowbreak{}catskillsresearch/\allowbreak{}goubault-larrecq-2-1}}. Palomar registry entry: \href{https://palomar-registry.org/entry.html?id=PALOMAR-2026-12-05-000089&version=1}{\texttt{PALOMAR-2026-12-05-000089}} (version 1) \cite{palomar-goubault-larrecq-2-1}.

\begin{lstlisting}[style=leanbox]
lake build
bash scripts/palomar_preflight.sh
bash scripts/build_pdf.sh   # → GoubaultLarrecq21.pdf
\end{lstlisting}

\clearpage
\section{References}\label{references}

\nocite{*}
\bibliographystyle{plainnat}
\bibliography{references}

\end{document}